\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,aliascnt}
\usepackage{longtable,booktabs,array,url}
\usepackage[pdftex]{xcolor}
\definecolor{linkblue}{RGB}{28,66,105}
\usepackage[colorlinks=true,allcolors=linkblue]{hyperref}
\hypersetup{
  pdftitle={The Extended Riemann Hypothesis for Dedekind zeta functions of totally real fields},
  pdfsubject={Number theory}
}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\mathscr}[1]{\mathcal{#1}}
\let\cal\mathcal

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\OO}{\mathcal O}
\newcommand{\N}{\mathrm N}

\newcommand{\frakp}{\mathfrak p}
\newcommand{\frakq}{\mathfrak q}
\newcommand{\fraka}{\mathfrak a}
\newcommand{\frakm}{\mathfrak m}

\newcommand{\eps}{\varepsilon}
\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,d}

\DeclareMathOperator{\rad}{rad}

\DeclareMathOperator{\Gal}{Gal}

\DeclareMathOperator{\Rea}{Re}

\DeclareMathOperator{\rd}{rd}

\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\Cl}{Cl}
\DeclareMathOperator{\Fitt}{Fitt}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Hom}{Hom}

\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\title[The Extended Riemann Hypothesis for totally real fields]{Report: The Extended Riemann Hypothesis for Dedekind zeta functions of totally real fields}
\author{Axiom Math}
\date{}

\begin{document}
\begin{abstract}
Let $k$ be a totally real number field. We prove that the Dedekind zeta function $\zeta_k(s)$ has no zeros in the half-plane $\Rea s>1/2$, so that all of its zeros in the critical strip lie on the line $\Rea s=1/2$. The same holds for the $L$-function of $\chi\circ N_{k/\mathbb Q}$ for every Dirichlet character $\chi$, for every finite-order Hecke character of $k$ with the same sign at all real places, and for the Dedekind zeta function of every CM field.

The proof extends the method of Alp\"oge and Claude for Dirichlet $L$-functions. One determinant of iterated unitary theta lifts is bounded from above and from below; the main terms agree, and what remains is a one-sided estimate for a sum over primes, to which a theorem of Landau applies. Over $k$ the comparison takes place on abelian varieties with complex multiplication by a suitably chosen totally imaginary quadratic extension of $k$. Three results from the literature are used without being reproved: the averaged Colmez formula of Yuan--Zhang and Andreatta--Goren--Howard--Madapusi Pera, which evaluates the period governing the main term, and the Brumer--Stark theorems of Dasgupta--Kakde, away from~$2$, and of Dasgupta--Kakde--Silliman--Wang, at~$2$, which bound the Selmer groups in the error term. The zero-free half-plane $\Rea s>31/32$ of Cureton and Thorner replaces the classical zero-free region throughout. The deduction of the main theorems from the three cited results has been formalized in Lean~4.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:introduction}

For a Dirichlet character $\chi$ modulo $q$, the $L$-function
\[
  L(s,\chi)=\sum_{n\ge1}\frac{\chi(n)}{n^s}=\prod_p\frac1{1-\chi(p)p^{-s}}\qquad(\Rea s>1)
\]
continues to an entire function when $\chi$ is nonprincipal, and to a meromorphic function with a simple pole at $s=1$ otherwise. The distribution of primes in arithmetic progressions is governed by the zeros of these functions in the strip $0<\Rea s<1$ \cite[Chapters 17--19]{Davenport}. The classical zero-free regions, from Hadamard and de la Vall\'ee Poussin to Vinogradov \cite{Vinogradov}, Korobov \cite{Korobov} and Ford \cite{Ford}, have the shape
\[
 \sigma\ge1-\frac{c}{(\log(|t|+3))^{2/3}(\log\log(|t|+3))^{1/3}}
\]
and so approach the line $\Rea s=1$ as the height grows; see \cite{Khale} for Dirichlet $L$-functions and \cite{Sokolovskii,BartzI,BartzII,Hinz,Coleman} for Dedekind zeta functions and Hecke $L$-functions.

Two recent results replace these regions by half-planes. Cureton and Thorner \cite{CuretonThorner}, building on \cite{OpenAIQRH,OpenAISeven,OpenAIPrimitive} and on the metaplectic theory of Kazhdan and Patterson \cite{KP,KPErratum}, proved that for every number field $K$ the Dedekind zeta function $\zeta_K(s)$ and the $L$-function of every finite-order Hecke character of $K$ are nonzero for $\Rea s>31/32$, apart from the pole at $s=1$. Alp\"oge and Claude \cite{AlpogeRemark,AlpogeGRH} went all the way to the critical line for Dirichlet $L$-functions: they proved the Generalized Riemann Hypothesis, $L(s,\chi)\ne0$ for $\Rea s>1/2$ and every Dirichlet character $\chi$. Both results were formalized in Lean~4.

The proof in \cite{AlpogeRemark,AlpogeGRH} is, at heart, an argument of Chebyshev's kind. A nonzero integer is at least as large as the product of the prime powers known to divide it, and if both the size of the integer and those prime powers are known well enough, the comparison becomes an inequality about primes. Dirichlet's class number formula has the same shape: $L(1,\chi)$ is an explicit positive number times the class number, which is at least $1$. In \cite{AlpogeRemark,AlpogeGRH} the integer is the determinant of one family of iterated unitary theta lifts, built from Taylor coefficients of theta functions on an elliptic curve with complex multiplication, and there is one such integer at every scale. Its size is computed from the period of the curve, its forced prime factors from the supersingular primes, and the two main terms agree exactly. What is left is a one-sided bound for a sum over primes, and by a theorem of Landau a one-sided bound suffices. Section~\ref{sec:overview-rat} explains this in more detail.

In this paper we carry the comparison out over an arbitrary totally real number field $k$. The outcome is the Riemann hypothesis for the Dedekind zeta function of $k$, and more generally for the Hecke $L$-functions of $k$ whose characters have the same sign at every real place.

\subsection{Main results}\label{sec:main-results}

Let $K$ be a number field with ring of integers $\OO_K$, absolute discriminant $D_K$, and $r_1$ real and $r_2$ complex places. Write $\N\fraka=|\OO_K/\fraka|$ for a nonzero ideal $\fraka$. The Dedekind zeta function
\begin{equation}\label{eq:intro-dedekind}
 \zeta_K(s)=\sum_{\fraka\ne0}\frac1{\N\fraka^{s}}=\prod_{\frakp}\frac1{1-\N\frakp^{-s}}\qquad(\Rea s>1)
\end{equation}
continues meromorphically to $\C$ with a simple pole at $s=1$. With $\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)$ and $\Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s)$, the function
\begin{equation}\label{eq:intro-completed-dedekind}
 \xi_K(s)=s(1-s)D_K^{s/2}\,\Gamma_{\R}(s)^{r_1}\Gamma_{\C}(s)^{r_2}\,\zeta_K(s)
\end{equation}
is entire and satisfies
\begin{equation}\label{eq:intro-dedekind-fe}
 \xi_K(s)=\xi_K(1-s).
\end{equation}
The zeros of $\zeta_K$ in the strip $0<\Rea s<1$ are therefore symmetric about the line $\Rea s=1/2$. They control the error term in the prime ideal theorem: if $\zeta_K(s)\ne0$ for $\Rea s>\theta$, then
\[
 \#\{\frakp:\N\frakp\le x\}=\int_2^x\frac{dt}{\log t}+O\bigl(x^{\theta}\log(D_Kx^{[K:\Q]})\bigr),
\]
by the explicit formula \cite{Landau,IK}.

We shall work with ray-class characters in ideal-theoretic form. Let $\frakm\subset\OO_K$ be a nonzero ideal. A \emph{narrow ray-class character} modulo $\frakm$ is a multiplicative function $\xi$ on the nonzero ideals of $\OO_K$ which vanishes on the ideals not coprime to $\frakm$, restricts to a character of the group of ideals coprime to $\frakm$, and satisfies $\xi((\alpha))=1$ whenever $\alpha\in\OO_K$ is nonzero, $\alpha\equiv1\pmod{\frakm}$, and $\sigma(\alpha)>0$ for every real embedding $\sigma$ of $K$. Such a character has finite order. It is \emph{principal} if it takes the value $1$ on every ideal coprime to $\frakm$. By Hecke's theory \cite{Hecke,TateThesis} there is a unique entire function $\mathcal L_K(s,\xi)$ with
\begin{equation}\label{eq:intro-entire-hecke}
 \mathcal L_K(s,\xi)=
 \begin{cases}
  (s-1)\displaystyle\sum_{\fraka\ne0}\xi(\fraka)\N\fraka^{-s}&\text{if $\xi$ is principal,}\\[10pt]
  \displaystyle\sum_{\fraka\ne0}\xi(\fraka)\N\fraka^{-s}&\text{otherwise}
 \end{cases}
 \qquad(\Rea s>1).
\end{equation}
We call it the \emph{entire $L$-function} of $\xi$. For principal $\xi$ it equals $(s-1)\zeta_K(s)\prod_{\frakp\mid\frakm}(1-\N\frakp^{-s})$, and its value at $s=1$ is a nonzero multiple of the residue of $\zeta_K$. For nonprincipal $\xi$ it differs from the $L$-function $L_K(s,\xi_0)$ of the primitive character $\xi_0$ inducing $\xi$ by finitely many Euler factors, none of which vanishes for $\Rea s>0$. No gamma factors are included. In this language the theorem of Cureton and Thorner \cite[Corollary~1.2]{CuretonThorner} reads $\mathcal L_K(s,\xi)\ne0$ for $\Rea s>31/32$.

A Dirichlet character $\chi$ modulo $q$ gives the narrow ray-class character $\chi\circ\N_{K/\Q}$ modulo $q\OO_K$, with value $\chi(\N\fraka)$ at $\fraka$. Our first theorem concerns these characters.

\begin{theorem}\label{thm:intro-main}
Let $k$ be a totally real number field and let $\chi$ be a Dirichlet character. Then
\[
 \mathcal L_k(s,\chi\circ\N_{k/\Q})\ne0\qquad\text{for }\Rea s>1/2 .
\]
\end{theorem}

The trivial character gives $\mathcal L_k(s,1)=(s-1)\zeta_k(s)$. Together with the functional equation \eqref{eq:intro-dedekind-fe} this yields the Riemann hypothesis for $\zeta_k$.

\begin{corollary}\label{cor:intro-dedekind}
Let $k$ be a totally real number field. Then $\zeta_k(s)\ne0$ for $\Rea s>1/2$, $s\ne1$. Every zero of $\zeta_k$ in the strip $0<\Rea s<1$ lies on the line $\Rea s=1/2$, and
\[
 \#\{\frakp\subset\OO_k:\N\frakp\le x\}=\int_2^x\frac{dt}{\log t}+O\bigl(x^{1/2}\log(D_kx^{[k:\Q]})\bigr).
\]
\end{corollary}

When $k$ is abelian over $\Q$, the function $\mathcal L_k(s,\chi\circ\N_{k/\Q})$ is a product of Dirichlet $L$-functions up to finitely many Euler factors, and Theorem~\ref{thm:intro-main} follows from the rational case \cite{AlpogeRemark,AlpogeGRH}; see Proposition~\ref{prop:abelian-norm}. For a general totally real field there is no such factorization, and the comparison of determinants has to be made over $k$ itself.

Theorem~\ref{thm:intro-main}, applied to all totally real fields at once, extends in two directions by class field theory. Let $k$ be totally real. A narrow ray-class character $\xi$ modulo $\frakm$ is \emph{totally even} if $\xi((\alpha))=1$ for every nonzero $\alpha\equiv1\pmod{\frakm}$ in $\OO_k$, and \emph{totally odd} if $\xi((\alpha))=\sgn\N_{k/\Q}(\alpha)$ for every such $\alpha$. In either case we say that $\xi$ has \emph{uniform sign}. Let $\chi_4$ be the nonprincipal character modulo~$4$. If $\xi$ is totally odd then $\xi\cdot(\chi_4\circ\N_{k/\Q})$ is totally even, and a totally even character cuts out a cyclic extension of $k$ which is again totally real. Applying Theorem~\ref{thm:intro-main} to that extension, with $\chi=1$ or $\chi=\chi_4$, gives the following.

\begin{theorem}\label{thm:intro-uniform}
Let $k$ be a totally real number field and let $\xi$ be a narrow ray-class character of $k$ of uniform sign. Then $\mathcal L_k(s,\xi)\ne0$ for $\Rea s>1/2$. If $\xi_0$ is the primitive character inducing $\xi$, every zero of $L_k(s,\xi_0)$ in the strip $0<\Rea s<1$ lies on the line $\Rea s=1/2$.
\end{theorem}

Next let $K$ be a CM field with maximal totally real subfield $k$, and write $K=k(\sqrt{-\delta})$ with $\delta\in\OO_k$ totally positive. The three quadratic extensions $k(i)$, $k(\sqrt{\delta})$ and $K$ of $k$ are related by an identity of Euler products, and $k(\sqrt\delta)$ is totally real. This expresses the norm characters of $K$ through those of the totally real fields $k$ and $k(\sqrt\delta)$.

\begin{theorem}\label{thm:intro-cm}
Let $K$ be a CM field, or more generally a number field with an automorphism that induces complex conjugation under every embedding $K\hookrightarrow\C$. Then $\mathcal L_K(s,\chi\circ\N_{K/\Q})\ne0$ for $\Rea s>1/2$ and every Dirichlet character $\chi$. In particular every zero of $\zeta_K$ in the strip $0<\Rea s<1$ lies on the line $\Rea s=1/2$.
\end{theorem}

Theorems~\ref{thm:intro-uniform} and~\ref{thm:intro-cm} are proved in Section~\ref{sec:scope} as Propositions~\ref{prop:uniform-ray} and~\ref{prop:central-ray}, and Theorem~\ref{thm:intro-main} is proved in Section~\ref{sec:reduction} as Theorem~\ref{thm:technical-endpoint}.

\begin{remark}\label{rem:intro-mixed}
The restriction to uniform sign in Theorem~\ref{thm:intro-uniform} is a limitation of the method and not of the exposition. The method attaches to $k$ a CM extension, and a character of $k$ that factors through a CM extension has the same sign at every real place. Twisting a character of mixed signature by $\chi_4\circ\N_{k/\Q}$ reverses all of its signs and leaves it mixed, so the field it cuts out is never totally real. For such characters, and for number fields outside the scope of Theorem~\ref{thm:intro-cm}, the half-plane $\Rea s>31/32$ of \cite{CuretonThorner} remains the best result known. Section~\ref{subsec:scope-limits} explains why the known constructions stop at totally real and CM fields.
\end{remark}

\subsection{What is assumed from the literature}\label{sec:intro-inputs}

The proofs in this paper are complete relative to three results from the literature, which we use without reproving them and state in full in Section~\ref{sec:literature}. The first, which we call Theorem~A, is the averaged Colmez formula of Yuan and Zhang \cite[Theorem~1.1]{YuanZhang}, proved independently by Andreatta, Goren, Howard and Madapusi Pera \cite{AGHMP}. It expresses the average, over all CM types, of the Faltings heights of the abelian varieties with complex multiplication by a given CM field as a logarithmic derivative of a quadratic Hecke $L$-function. We use it to evaluate one archimedean period exactly, in the height computation of Lemma~\ref{lem:individual-height}.

The other two inputs are Brumer--Stark theorems, which control class groups of abelian CM extensions of totally real fields by Stickelberger elements built from partial zeta values. Theorem~B is the strong Brumer--Stark theorem of Dasgupta and Kakde \cite[Theorem~1.3]{DasguptaKakde}: away from~$2$, the Stickelberger element lies in the Fitting ideal of the dual of the minus part of a smoothed class group. Theorem~C is the Brumer--Stark theorem over $\Z$ of Dasgupta, Kakde, Silliman and Wang \cite[Theorems~1.1 and~1.2]{DKSW}, which supplies the corresponding statement at the prime~$2$. Theorems~B and~C enter at a single point, the bound for certain odd Selmer groups in Proposition~\ref{prop:odd-length}.

Every other ingredient is proved here or is already available in formalized form. We have formalized in Lean~4 the deduction of Theorems~\ref{thm:intro-main}, \ref{thm:intro-uniform} and~\ref{thm:intro-cm} from Theorems~A, B and~C. In the formal development the three theorems are stated as axioms, each a transcription of a printed statement specialized to the fields in question, and every step from those statements to the main theorems is proved, including the passage from the printed Brumer--Stark statements to the form in which Proposition~\ref{prop:odd-length} uses them. Appendix~\ref{sec:verification} describes the formal development in the repository \cite{ERHLiteratureInputs} and states exactly what the proof assistant has checked.

\subsection{What is taken from the proof over \texorpdfstring{$\mathbb Q$}{Q}, and what is new}\label{sec:intro-new}

The method is that of Alp\"oge and Claude, and a large part of their work is used here as it stands. Their formalization \cite{AlpogeGRH} develops the following over an arbitrary CM field, and we take all of it over without change: algebraic modular forms on definite unitary groups and their integral structures; the theta correspondence for unitary groups, the seesaw identity and the Rallis inner product formula along a chain of lifts; Poincar\'e series and the selection of spanning translates; the Galois representations attached to unitary eigenforms and the bounds for congruence modules by the method of Ribet and Taylor--Wiles--Kisin; the integral theory of theta functions on abelian schemes, including the theorem of the cube over a general base; and the outer analytic argument leading to Landau's theorem. The overall architecture, one determinant bounded from two sides, is theirs. So is the observation that an exact evaluation of a period makes the main terms cancel.

What is new is everything that depends on the base field being larger than $\Q$. Over $\Q$ the proof rests on an imaginary quadratic field and a CM elliptic curve, on the Chowla--Selberg formula, and on Stickelberger's theorem for abelian fields. None of these is available over a general totally real field $k$, and each has to be replaced. The imaginary quadratic field becomes a CM extension $F=k(\sqrt{-\delta})$, chosen so that its quadratic character sorts the primes of $k$ and so that the Galois group of its normal closure is as large as possible (Section~\ref{sec:inputs}). The elliptic curve becomes a family of abelian varieties with multiplication by $\OO_F$, with differentiation normalized separately at each infinite place, and the Chowla--Selberg formula becomes an exact formula for the height of each eigenline of the cotangent space, deduced from Theorem~A (Lemma~\ref{lem:individual-height}). The comparison of Galois conjugates, which over $\Q$ stays on one elliptic curve, becomes a comparison across the $2^n$ CM types of $F$ (Lemma~\ref{lem:algebraic-germ}). The local analysis of Taylor coefficients requires a study of formal groups with multiplication by $\OO_F$ at primes of every splitting type in $k$, including the ramified ones, together with a proof that the divisibility obtained is sharp (Lemma~\ref{lem:marked-clearer} and Proposition~\ref{prop:lower-coefficient}). Stickelberger's theorem is replaced by Theorems~B and~C, applied to the layers of a cyclotomic tower that is not abelian over $\Q$ (Proposition~\ref{prop:odd-length}). Finally, the classical zero-free region, which over $\Q$ is used to choose auxiliary primes and to bound tails, is replaced by the half-plane of Cureton and Thorner \cite{CuretonThorner}, together with a zero-density estimate for quadratic twists over $k$ (Lemma~\ref{lem:aux-twist-count}). For $k=\Q$ the construction reduces to that of \cite{AlpogeGRH}, and Section~\ref{sec:overview} explains each replacement in turn.

\subsection{Organization}

Section~\ref{sec:overview} recalls the argument over $\Q$ and the principle behind it, explains what fails when $\Q$ is replaced by a totally real field, and describes how each difficulty is resolved. Section~\ref{sec:literature} states Theorems~A, B and~C. Section~\ref{sec:inputs} constructs the arithmetic and geometric objects attached to $k$: a CM extension $F=k(\sqrt{-\delta})$ and its cyclotomic tower, the CM abelian schemes with their theta sections, the heights of the marked derivatives, the denominators of jets, the bound for the odd Selmer groups, and a coefficient showing that the finite bounds are attained. Section~\ref{sec:reduction} compares the two bounds for the determinant, obtains a one-sided estimate for a smoothed sum over primes, and deduces Theorem~\ref{thm:intro-main} by Landau's theorem. Section~\ref{sec:scope} treats abelian fields, characters of uniform sign, and CM fields, and explains where the method stops.

\section{Summary of the strategy}\label{sec:overview}

This section explains the argument before the details. We first recall the proof over $\Q$, then describe what goes wrong over a totally real field and how each difficulty is overcome, and finally list the sizes of the parameters and show how the final estimate comes out of them.

\subsection{The argument over \texorpdfstring{$\mathbb Q$}{Q}}\label{sec:overview-rat}

We begin by recalling how \cite{AlpogeRemark,AlpogeGRH} prove that $L(s,\chi)\ne0$ for $\Rea s>1/2$. The proof has an analytic outer layer, which reduces the theorem to a one-sided inequality for a sum over primes, and an arithmetic core, which proves that inequality by exhibiting a nonzero integer whose size and whose prime factors are both known with great precision.

The outer layer rests on an old observation. For an imaginary quadratic field $\Q(\sqrt{-d})$ with character $\chi_{-d}$, the sum $\sum_{p^m\le y}\chi_{-d}(p^m)\log p$ is, up to the prime powers, a race between the primes that split and the primes that stay inert, each weighted by $\log p$. By the explicit formula a zero of $L(s,\chi_{-d})$ with real part $\beta$ contributes a term of size about $y^\beta$, so the Riemann hypothesis for $L(s,\chi_{-d})$ says that the race is always close, to within $y^{1/2+\eps}$. Landau observed that one need not control the race in both directions. The Laplace transform of a nonnegative function first ceases to converge at a real point, so a bound on one side, together with the absence of real zeros to the right of~$1/2$, already forces every zero onto the line. Only an inequality is needed, and only in one direction: the inert primes must never outweigh the split primes by more than about $\sqrt y$.

In the proof this takes the following form. Suppose that $L(\rho,\chi)=0$ with $1/2<\Rea\rho<1$. Enlarge the modulus of $\chi$ to a multiple $q_0$ of $18480\,q$ and choose a prime $d\equiv q_0/2-1\pmod{q_0}$ such that no twist $L(s,\psi\chi_{-d})$, with $\psi$ modulo $q_0$ and $\chi_{-d}$ the character of $\Q(\sqrt{-d})$, vanishes at $\rho$ or to excessive order on the segment $[\Rea\rho,1)$. A zero-density estimate for quadratic twists shows that almost every $d$ qualifies. Consider the smoothed sum over prime powers
\[
 R_{q_0}(y)=\sum_{\substack{u\le y\\u\equiv1\,(q_0)}}\Lambda(u)\bigl(1-\chi_{-d}(u)\bigr)\Bigl(\frac1u-\frac1y\Bigr)-\frac{\log y}{\varphi(q_0)}-c_{q_0},
\]
where $c_{q_0}$ is the constant for which $R_{q_0}(y)\to0$. Its Laplace transform $\int_0^\infty R_{q_0}(\e^v)\e^{(1-s)v}\dd v$ is meromorphic in $\Rea s>0$. Its poles lie at the zeros of the functions $L(s,\psi)$ and $L(s,\psi\chi_{-d})$, and at a point of the real segment $(0,1)$ the residue is a positive multiple of the difference between the total order of vanishing of the untwisted family and that of the twisted family. Suppose we know that, for every $\eps>0$,
\begin{equation}\label{eq:overview-rat-onesided}
 R_{q_0}(y)\le y^{-1/2+\eps}\qquad(y\text{ large}).
\end{equation}
Then for $\beta<\Rea\rho$ close to $\Rea\rho$ the function $\e^{(\beta-1)v}-R_{q_0}(\e^v)$ is eventually nonnegative, and Landau's theorem on Laplace transforms of nonnegative functions \cite{LandauOsc} forbids a singularity of the transform to the right of $\beta$ unless there is one on the real axis. Tracing this through the choice of $d$ shows that the untwisted family cannot vanish at $\rho$. The whole problem is thus reduced to the upper bound \eqref{eq:overview-rat-onesided}.

How can one prove an upper bound for a sum over primes without knowing where the primes are? The simplest instance is Chebyshev's \cite{Chebyshev}. The binomial coefficient $\binom{2n}n$ is a nonzero integer, it is at most $4^n$, and it is divisible by every prime $p$ with $n<p\le2n$. Since a nonzero integer is at least as large as the product of any prime powers known to divide it, $\sum_{n<p\le2n}\log p\le n\log4$. In general, if $D$ is a nonzero integer and $p^{g_p}$ is known to divide $D$ for each prime $p$, then
\begin{equation}\label{eq:overview-chebyshev}
 \log|D|-\sum_p g_p\log p=\log\Bigl|D\prod_pp^{-g_p}\Bigr|\ \ge\ 0,
\end{equation}
because the \emph{cofactor} $D\prod_pp^{-g_p}$ is again a nonzero integer. Chebyshev's inequality is only correct up to a constant factor, since the true size of the sum is about $n$, and an inequality whose main term is off by a constant factor says nothing about zeros. To reach \eqref{eq:overview-rat-onesided} from \eqref{eq:overview-chebyshev} one needs integers whose size and whose forced divisibility at the inert primes are known so exactly that the main terms on the two sides agree, leaving a remainder of size about $\sqrt y$.

The integers come from Taylor coefficients of theta functions on elliptic curves with complex multiplication, which behave like the Bernoulli numbers attached to the circle $\C/2\pi i\Z$. The simplest case is the curve $\C/\Z[i]$, studied by Hurwitz \cite{Hurwitz}. Let $\varpi=2.62205\ldots$ be the lemniscate constant, the real period of this curve. For $k\equiv0\pmod4$ the Eisenstein sum of the lattice is a rational multiple of $\varpi^k$,
\[
 \sum_{\lambda\in\Z[i]\smallsetminus\{0\}}\frac1{\lambda^k}=\frac{(2\varpi)^k}{k!}\,H_k ,
\]
and the left side equals $4L(\bar\psi^k,k)$, where $\psi$ is the Hecke character of $\Q(i)$ that sends $(\alpha)$ to $\alpha$ when $\alpha\equiv1\pmod{2+2i}$. The first \emph{Hurwitz numbers} $H_k$ are
\[
 \renewcommand{\arraystretch}{1.25}
 \begin{array}{c|ccccccc}
  k & 4 & 8 & 12 & 16 & 20 & 24 & 28\\\hline
  H_k & \dfrac1{2\cdot5} & \dfrac3{2\cdot5} & \dfrac{3^4\cdot7}{2\cdot5\cdot13} & \dfrac{3^4\cdot7^2\cdot11}{2\cdot5\cdot17} & \dfrac{3^6\cdot7^2\cdot11}{2\cdot5} & \dfrac{3^7\cdot7^3\cdot11^2\cdot19}{2\cdot5\cdot13} & \dfrac{3^9\cdot7^4\cdot11^2\cdot19\cdot23}{2\cdot5\cdot29}
 \end{array}
\]
In this range every prime in a numerator is inert in $\Q(i)$, that is, congruent to $3$ modulo~$4$, and the power of such a prime grows steadily with $k$. Every odd prime in a denominator splits in $\Q(i)$, and divides the denominator of $H_k$ exactly when $p-1$ divides $k$; this is Hurwitz's analogue of the theorem of von Staudt and Clausen \cite{Hurwitz,KatzHurwitz}. The divisibility at inert primes has a geometric cause. At such a prime the curve has supersingular reduction, multiplication by $p$ is purely inseparable on its formal group, and this forces a power of $p$ of exponent roughly $k/p$ into the coefficients of order $k$ \cite{KatzCartier}. The Taylor coefficients of order $a$ used in the proof gain divisibility in the same way, step by step along the Frobenius orbit, as described below.

A single coefficient is not enough. The value $L(\bar\psi^k,k)$ differs from $1$ by an exponentially small amount, so $\log H_k=\log k!-k\log(2\varpi)+O(1)$, which is about $k\log k$. The inert primes contribute about $\sum_{p\le k}(k/p)\log p$ over $p\equiv3\pmod4$, roughly half of that, since half of all primes are inert. Inserting $H_k$ into \eqref{eq:overview-chebyshev} therefore gives
\[
 \sum_{\substack{p\le k\\ p\equiv3\,(4)}}\frac{\log p}p\ \le\ \log k+O(1),
\]
whereas the truth is $\tfrac12\log k+O(1)$. This is a correct inequality about the inert primes, but it is off by a factor of two in its main term: a Chebyshev-type inequality. The missing half lies in the cofactor, about which a single coefficient tells us nothing except that it is a nonzero integer. The proof therefore uses not single coefficients but determinants of many of them, of all orders up to about the scale $y$, built from several theta functions and from curves at several levels. The construction is arranged so that both the size of the determinant and the forced prime powers can be computed to the precision at which their main terms coincide.

Concretely, \eqref{eq:overview-rat-onesided} is proved by bounding a single determinant in two ways. To prove \eqref{eq:overview-rat-onesided} at a large integer $x$, one works over the CM field $E_j=\Q(\sqrt{-d},\zeta_{q_1})$, where $q_1$ is $q_0$ times a large power of $2$ and a small power of $3$, and constructs a chain of $m\asymp\sqrt x$ theta lifts between unitary groups of hermitian spaces over $E_j$. The archimedean weights of the forms involved are chosen as follows. The infinite places of $E_j$ correspond to residues modulo $q_1$. A sparse set $\Phi_b$ of places in the class $-1$ modulo $q_0$ carries a large weight $b$; the places $\Phi_a$ in the class $+1$ modulo $q_0$ carry the still larger differentiation order $a=xb$; all remaining weights are negligible. The lifts start from algebraic modular forms on a definite unitary group and end, after $m$ steps, in a space $V_T$ of forms on an indefinite unitary group. One selects a family of columns in $V_T$ and estimates the determinant of the lattice they span in two ways.

The upper bound is the arithmetic half of \eqref{eq:overview-chebyshev}. The theta kernel is realized on a CM elliptic curve, and its Taylor coefficients of order $a$ are integral. At a prime $p$ inert in $\Q(\sqrt{-d})$ the formal group of the curve has height two, and a Taylor coefficient of order $a$ gains divisibility by roughly $p^{a/p^r}$ at each step $r$ of the Frobenius orbit, unless the place reached at that step is one of the heavy places in $\Phi_b$. The gain is therefore a sum over prime powers $p^r$, restricted to $p^r\equiv1$ modulo $q_0$ because Frobenius must carry the class $+1$ to itself and not to $-1$. At the archimedean places the size of the conjugates of the theta values is governed by the period of the elliptic curve, which the Chowla--Selberg formula \cite{ChowlaSelberg} expresses through $(L'/L)(1,\chi_{-d})$. By the product formula, the logarithm $C_\infty$ of the archimedean covolume of the columns is at most the number of columns times $\mathcal A-m\Delta_D$ plus an error, where $\mathcal A$ is an explicit main term and $\Delta_D$ is, up to normalization, the prime sum $R_{q_0}(x)$.

The same determinant is bounded below by an identity of Rallis type, which evaluates inner products of theta lifts through special values of $L$-functions of anticyclotomic twists. Three things have to be controlled. The local factors are again Taylor coefficients on the formal group, and one needs to know that the divisibility found in the upper bound is attained and not exceeded; we call this the lower witness. The projection away from unwanted Hecke eigenspaces introduces congruence modules, whose sizes are bounded by the method of Ribet and Taylor--Wiles--Kisin \cite{Ribet,TaylorWiles,Kisin} in terms of certain odd Selmer groups of $E_j$. Finally those Selmer groups are bounded using Stickelberger's theorem, which applies because $E_j$ is abelian over $\Q$ \cite{MazurWiles}. The result is a lower bound for $C_\infty$ of the shape $\dim V_T\cdot\mathcal A$ minus an error.

Finally, the two bounds are compared. They have the same main term $\mathcal A$. This is the crux: the constant $\gamma-\Rea(L'/L)(1,\chi_{-d})$ produced by the Chowla--Selberg formula at the archimedean places is exactly the constant term of the prime sum produced at the finite places. After cancellation one is left with $m\Delta_D\le{}$error, and dividing by $m\ge\sqrt x$ gives \eqref{eq:overview-rat-onesided}.

It is instructive to read this comparison as a single identity at the scale $y$. Applying \eqref{eq:overview-chebyshev} to the determinant $D_y$ and rewriting the sum over primes by the explicit formula gives, schematically,
\[
 \log C(y)+A(y)=(\text{main terms})-\sum_\varrho\frac{y^\varrho}{\varrho(1-\varrho)}+(\text{smaller terms}),
\]
where $\varrho$ runs over the relevant zeros. Here $C(y)\ge1$ is the cofactor, which can be described as the index of the lattice spanned by the chosen theta functions in the lattice of all functions of the same kind with integral Taylor coefficients, and $A(y)\ge0$ is the defect in Hadamard's inequality, the logarithm of the ratio between the product of the lengths of the columns and the true covolume. Once the main terms cancel, the left side is nonnegative and the identity is a one-sided bound of the kind Landau's argument requires. The analogy with Dirichlet's class number formula is close, and is perhaps the best way to remember the structure of the proof.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}lll@{}}
\toprule
& class number formula & identity at scale $y$\\
\midrule
where & the single point $s=1$ & every scale $y$\\
computable size & $2\pi/(w\sqrt{|d|})$ & the period of the curve, growth of theta functions\\
positive integer & the class number $h$ & the cofactor $C(y)$\\
positive by geometry & the regulator & the size defect $A(y)$\\
conclusion & $L(1,\chi_{-d})\ne0$ & a one-sided bound, so no zeros off the line\\
\bottomrule
\end{tabular}
\end{center}
In both cases the proof uses only the inequality that a positive integer is at least $1$.

\begin{remark}
The analogy can be pushed further, although nothing in the proof depends on it. The Taylor coefficients of $\log\theta$ on $\C/\Z[i]$ are, up to elementary factors, the special values $L(\bar\psi^k,k)/\varpi^k$ of Hecke characters of $\Q(i)$ of weight $k$, and the coefficients of $\theta$ are polynomials in them. For such values the Bloch--Kato conjecture \cite{BlochKato} predicts a factorization into an order of a finite arithmetic group, local factors at the primes, and a torsion term. The Hurwitz numbers fit this pattern: their denominators match the torsion term, the forced powers of inert primes are local contributions caused by supersingular reduction, and what remains of the numerator plays the role of the arithmetic group. In this language the proof uses, for each weight up to the scale $y$, three facts about a special value: that it is an algebraic multiple of a power of the period, that its size is known, and that its prime factors obey a rule. It never evaluates an $L$-function inside the critical strip. The Riemann hypothesis comes out of how infinitely many special values, each at its own integer point, fit together as the weight grows.
\end{remark}

\subsection{What changes over a totally real field}\label{sec:overview-passage}

Let $k$ be totally real of degree $n$ and discriminant $D_k$. The automorphic machinery of \cite{AlpogeGRH} carries over to $k$ unchanged, as explained in Section~\ref{sec:intro-new}; the difficulty lies in the arithmetic. If one simply replaces $\Q(\sqrt{-d})$ by the compositum $k\cdot\Q(\sqrt{-d})$, three things go wrong as soon as $n\ge2$.

First, primes can no longer be sorted. The quadratic character of $k\cdot\Q(\sqrt{-d})$ over $k$ is $\chi_{-d}\circ\N_{k/\Q}$. A prime $\frakq$ of $k$ of even residue degree has square norm, so the character is $+1$ at $\frakq$ even when the rational prime below is inert in $\Q(\sqrt{-d})$. The dichotomy between inert and split primes, on which the formal-group gain depends, is lost.

Second, the main terms no longer match. A CM elliptic curve has a period governed by $(L'/L)(1,\chi_{-d})$, a quantity attached to $\Q$. The prime sum over $k$ has a constant term governed by the quadratic $L$-function of $k$. Unless the CM field and its abelian variety are intrinsic to $k$, the main term $\mathcal A$ does not cancel.

Third, the fields are no longer abelian. A CM extension of $k$ is in general not Galois over $\Q$. Automorphisms of $\C$ then move it through $2^n$ distinct CM types, and Stickelberger's theorem does not apply to its cyclotomic tower.

We now describe how these difficulties are overcome, in the order in which the constructions appear in Sections~\ref{sec:inputs} and~\ref{sec:reduction}.

The first step is to replace the compositum by a CM field intrinsic to $k$. Fix a real place $\varsigma_0$ of $k$ and a modulus $q_0$ divisible by $18480$, by the primes ramified in $k$, and by the conductor of the maximal abelian subfield $k^{\mathrm{ab}}$ of $k$. We choose a totally positive $\delta\in\OO_k$ generating a prime ideal of prime norm $d$, with
\[
 2(\delta+1)\in q_0\OO_k,\qquad q_0\nmid d+1,
\]
and put $F=k(\sqrt{-\delta})$. Its quadratic character $\eta=\eta_{F/k}$ is a genuine character of $k$ of conductor $(\delta)$, and it sorts the primes of $k$ into inert and split. The congruence makes every prime of $k$ above $q_0$ split in $F$, so the CM field does not interfere with the cyclotomic tower $E_j=F(\zeta_{q_1(j)})$, and the second condition ensures that no power of $d$ is $-1$ modulo $q_0$. The fields $E_j$ replace $\Q(\sqrt{-d},\zeta_{q_1})$.

Next, $\delta$ and the primes at which the level structures sit have to be chosen. Over $\Q$ these choices used zero-density estimates for Dirichlet $L$-functions and the classical zero-free region. Over $k$ we use two tools. A power-saving count, proved by theta reflection and a second moment of quadratic symbols, bounds the number of admissible $\delta$ of norm up to $X$ for which some twist $\mathcal L_k(s,(\psi\circ\N_{k/\Q})\eta)$ vanishes in a fixed box to the right of $1/2$ (Lemma~\ref{lem:aux-twist-count}). The half-plane of Cureton and Thorner \cite{CuretonThorner} does the rest: it bounds the tails of the prime sums by a power, $|R(x_1)|\le x_1^{-1/33}$, and applied to the Galois closure of $F$ it supplies the split primes $p_0,p_1,N$ at which the level structures are placed (Lemma~\ref{lem:admissible-choice}).

The bookkeeping at the infinite places also changes. The infinite places of $E_j$ are now indexed by pairs: a real place of $k$, which we call the row, and a cyclotomic coordinate modulo $q_1$. Both $\Phi_a$ and $\Phi_b$ are placed in the single row $\varsigma_0$. At a prime $p$ the Frobenius permutes rows as well as coordinates, and a place of $\Phi_a$ returns to the row $\varsigma_0$ at step $r$ exactly when the residue degree of the relevant prime $v\mid p$ of $k$ divides $r$. Summing the gains over all $v$ and $r$ reproduces the prime-power sum over $k$ twisted by $\eta$, which is what the outer analytic argument needs. One new phenomenon appears: two places of $\Phi_a$ can meet under Frobenius at an inert prime when the order of $-p^{f_v}$ modulo $q_0$ is odd. The missing gain is recovered by commuting a scaled Hecke operator through the chain, at a cost bounded in Lemma~\ref{lem:source-index}. Since local valuations now depend on the place of the coefficient field, all heights and indices are expressed through the averages
\[
 \langle a\rangle_\infty=\frac1{[K:\Q]}\sum_{\sigma:K\hookrightarrow\C}a_\sigma,\qquad
 \langle h\rangle_p=\frac1{[K:\Q]}\sum_{w\mid p}e_wf_wh_w,
\]
which are stable under extension of $K$ and satisfy the product formula.

The geometric object changes as well. The CM elliptic curve is replaced by an abelian variety of dimension $n$ with complex multiplication by $\OO_F$, and at stage $j$ by the induced abelian scheme with multiplication by $\OO_{E_j}$, carrying a symmetric line bundle with a cubical structure and a primitive global section $S_j$. That such theta sections exist and can be controlled exactly is where the hypothesis that $k$ is totally real is used at the deepest level: $F$ is then a CM field, and positive definite forms compatible with $\OO_F$ exist (Section~\ref{subsec:scope-limits} explains why this fails for other fields). The theorem of the cube and Mumford's theory of the theta group \cite{MumfordTheta} show that the normalized values of $S_j$ at torsion points are integral, and include a unit at every finite place (Lemma~\ref{lem:primitive-readings}).

A single scalar period no longer normalizes all directions at once, because the element $\sqrt{-\delta}$ has different absolute values at different real places of $k$. Differentiation in the direction of an infinite place $\tau$ is therefore scaled by its own factor $s_{j,\tau}$, and what must be computed is the mean of $\log|s_{\sigma,\tau}|^2$ over the conjugates $\sigma$, for each $\tau$ separately. This is the height of a line, the $\tau$-eigenline of the cotangent space, in the sense of Yuan and Zhang. Here the special shape of $\delta$ is decisive. Because $(\delta)$ is a prime of degree one, unramified in the normal closure of $k$, the conjugates of $\delta$ are independent modulo squares, and the Galois group of the normal closure of $F$ permutes transitively all $n2^n$ pairs consisting of a CM type of $F$ and a place in it. All the lines have the same height, and the averaged Colmez formula (Theorem~\ref{thm:lit-colmez}) with the decomposition of Proposition~\ref{prop:lit-decomposition} determines it. The result is Lemma~\ref{lem:individual-height}:
\[
 \bigl\langle\log|s_{\sigma,\tau}|^2\bigr\rangle_\infty=-\log\Omega_j,\qquad
 \Omega_j=\frac{2\pi}{\rd(E_j)}\exp\Bigl(\gamma-\frac1n\,\frac{L_k'}{L_k}(1,\eta)\Bigr),
\]
where $\rd$ denotes the root discriminant. This is the analogue of the Chowla--Selberg formula. The constant on the right is precisely the one that appears in the prime sum over $k$, and the main term $\mathcal A$ cancels as before.

A second height enters, of a different nature. The size of the section $S_j$ itself is controlled by the formula of Bost and Moret-Bailly \cite{Bost,MoretBailly,Pazuki} for the degree of the line of theta sections, which bounds the conjugates of the vacuum vector uniformly in the stage.

At the finite places, Lemma~\ref{lem:marked-clearer} gives a denominator for jets which is independent of the stage, and the rest of Section~\ref{sec:inputs} computes the divisibility of jets place by place: at unramified primes through the Frobenius structure of the formal group, at the prime $d$ through its tame ramification, and at the primes dividing $q_1D_k$ through an explicit description of the formal exponential. Proposition~\ref{prop:lower-coefficient} shows that the resulting bounds are attained.

The failure of $F$ to be Galois over $\Q$ affects the upper bound through the conjugates of the columns. For an automorphism $\sigma$ of $\C$ the conjugate CM type $\sigma\Phi_j$ is in general neither $\Phi_j$ nor its complex conjugate, so the Galois conjugates of the columns live on different abelian varieties. Lemma~\ref{lem:algebraic-germ} identifies the conjugate of a Taylor coefficient of a translated theta section with a Taylor coefficient on the conjugate variety, by the main theorem of complex multiplication \cite{ShimuraTaniyama,MilneFundamentalCM}. The automorphisms $\sigma$ and $c\sigma c$ lead to two presentations of the same conjugate variety, and the conjugate of the Gram determinant is bounded by a Cauchy--Schwarz inequality between them. Only a one-sided bound results, and only a one-sided bound is needed.

It affects the lower bound through the odd Selmer groups. Since $E_j$ is not abelian over $\Q$, Stickelberger's theorem is unavailable. But each layer $E_j(\mu_{\ell^b})$ is an abelian CM extension of the totally real field $E_j^+$, which is the setting of the Brumer--Stark conjecture. Proposition~\ref{prop:odd-length} bounds the odd Selmer groups by combining the theorems of Dasgupta--Kakde and Dasgupta--Kakde--Silliman--Wang (Theorems~\ref{thm:lit-dk} and~\ref{thm:lit-dksw-fitting}), which give annihilation by the Stickelberger element at $s=0$, with the congruences of Deligne and Ribet \cite{DeligneRibet}, which move the statement to the twists at negative integers. The latter hold at every prime, including~$2$, by the method of Shintani and Cassou-Nogu\`es \cite{Shintani,CassouNogues}.

\subsection{Scales and the error budget}\label{sec:overview-scales}

We end the overview by showing how the error terms are balanced. Table~\ref{tab:scales} lists the parameters of an admissible datum at a large integer $x$. The parameter $P=(\varsigma_0,q_0,\delta)$ is fixed, implicit constants may depend on it, and $W=\exp\bigl(\sqrt{100q_0d+2}\,\sqrt{\log x\log\log x}\bigr)$.

\begin{table}[htbp]
\centering
\caption{Parameters of an admissible datum at length $x$.}
\label{tab:scales}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Role & Size \\
\midrule
$m$ & number of theta lifts, a power of $2$ & $\sqrt x\le m\le2\sqrt x$ \\
$R,\ k_D,\ t$ & target rank, source rank, step & $x^5\le R\le3x^5$,\ \ $k_D=R+1-m$,\ \ $t=5R$ \\
$j$ & stage of the tower, $2^j=m^{22}$ & $\log x\le j\le32\log x$ \\
$A=q_1/q_0$ & number of places in $\Phi_a$ & $3^{\lfloor\log_3j\rfloor+5}2^j$ \\
$f=|\Phi_j|$ & number of infinite places of $E_j$ & $nAh_{q_0}$,\ \ $h_{q_0}=[k(\zeta_{q_0}):k]$ \\
$x_1$ & second cutoff for the prime sums & $\lfloor\e^W\rfloor\ge x^{10^6}$ \\
$b,\ L=\log b$ & weight on $\Phi_b$, with $|\Phi_b|\ge A/L$ & $W^6\le L\le W^6+1$ \\
$a$ & order of differentiation on $\Phi_a$ & $a=xb$; other weights $a/x_1$ \\
$p_0,\ p_1,\ M$ & split primes of the principal level & $10L\le\log p_i\le11L$,\ \ $M=p_0p_1$ \\
$N$ & split prime of the terminal level & $\log N\le30mL$ \\
$U_D,\ V_D$ & units of error per dimension of $V_T$ & $U_D=faL^3$,\ \ $V_D=faL^4$ \\
\bottomrule
\end{tabular}
\end{table}

Write $d_T=\dim V_T$. The columns selected in Section~\ref{sec:reduction} number $r'\ge(1-4/b^2)d_T$. Proposition~\ref{prop:det-comparison} proves
\[
 C_\infty\le r'(\mathcal A-m\Delta_D+V_D),\qquad
 2I_{\mathrm{fin}}\le d_TU_D,\qquad
 d_T(\mathcal A-3V_D)\le C_\infty+2I_{\mathrm{fin}},
\]
where $I_{\mathrm{fin}}$ is the index of the integral source lattice (Lemma~\ref{lem:source-index}) and the last inequality is the lower bound (Lemma~\ref{lem:chain-height}). Eliminating $C_\infty$ gives $m\Delta_D\le faL^5$. The quantity $\Delta_D$ is the total gain at the finite places, and an identity proved in Section~\ref{sec:reduction} (equation \eqref{eq:rem-id}) writes it in terms of prime sums:
\[
 \Delta_D=a\Bigl\{\frac{|\Phi_b|}n\bigl(R_{q_0}(x)-R_{q_0}(x_1)\bigr)+A\,R_0(x_1)\Bigr\},
\]
where $R_0$ is a second prime sum, comparing the primes of $k$ with those of $\Q$. Both tails at $x_1$ are at most $x^{-2}$ in absolute value, and $|\Phi_b|\ge A/L$. Dividing by $m\ge\sqrt x$ we obtain
\[
 R_{q_0}(x)\le C_P\,\exp\Bigl(36\sqrt{100q_0d+2}\,\sqrt{\log x\log\log x}\Bigr)\,x^{-1/2},
\]
which is \eqref{eq:overview-rat-onesided} over $k$ (Proposition~\ref{prop:one-sided}).

\section{Three theorems from the literature}\label{sec:literature}

We state the three results on which the paper depends, in the notation of their sources, and record the instance of each that is used. The letters $E$, $F$, $H$, $S$, $T$, $\Sigma$ in this section are those of the sources. From Section~\ref{sec:inputs} on, $F$ and $E_j$ will denote specific CM fields attached to $k$, and we shall say explicitly how the present statements are applied to them.

\subsection{The averaged Colmez formula}\label{subsec:lit-colmez}

Let $A$ be an abelian variety of dimension $g$ over a number field $K$, with everywhere good reduction, and let $\mathcal A$ be its N\'eron model over $\OO_K$. Let $\omega(\mathcal A)$ be the determinant of the sheaf of invariant differentials of $\mathcal A$, a line bundle on $\Spec\OO_K$, with the metric
\[
 \|\alpha\|_v^2=\frac1{(2\pi)^g}\left|\int_{A_v(\C)}\alpha\wedge\bar\alpha\right|
\]
at each archimedean place $v$. The \emph{Faltings height} of $A$ is $h(A)=[K:\Q]^{-1}\,\widehat{\deg}\,\omega(\mathcal A)$. It does not change under extension of $K$.

Let $E$ be a CM field of degree $2g$ with maximal totally real subfield $F$. A CM type of $E$ is a set $\Phi$ of $g$ embeddings $E\hookrightarrow\C$ containing one from each pair of complex conjugates. An abelian variety with complex multiplication by $\OO_E$ of type $\Phi$ is defined over a number field and has potentially good reduction, and Colmez \cite{Colmez} showed that its Faltings height depends only on $\Phi$. Write $h(\Phi)$ for this height. Let $\eta_{E/F}$ be the quadratic Hecke character of $F$ attached to $E/F$, and let $L_f(s,\eta_{E/F})$ be its $L$-function, without gamma factors.

\begin{theorem}[Yuan--Zhang {\cite[Theorem~1.1]{YuanZhang}}; Andreatta--Goren--Howard--Madapusi Pera \cite{AGHMP}]\label{thm:lit-colmez}
Let $d_F$ be the absolute discriminant of $F$ and $d_{E/F}$ the norm of the relative discriminant of $E/F$. Then
\[
 \frac1{2^g}\sum_{\Phi}h(\Phi)
 =-\frac12\,\frac{L_f'(0,\eta_{E/F})}{L_f(0,\eta_{E/F})}-\frac14\log(d_{E/F}\,d_F),
\]
where $\Phi$ runs through the $2^g$ CM types of $E$.
\end{theorem}

We shall also use the first step of the proof in \cite{YuanZhang}, which is independent of the rest of that paper. For a CM type $\Phi$ and $\tau\in\Phi$, Yuan and Zhang attach to an abelian variety $A$ of type $(\OO_E,\Phi)$ a metrized line bundle $\mathcal N(A,\tau)$, built from the $\tau$-eigenquotient of the invariant differentials of $A$ and the $\tau c$-eigenquotient for the dual abelian variety, and they set $h(A,\tau)=\tfrac12[K:\Q]^{-1}\widehat{\deg}\,\mathcal N(A,\tau)$.

\begin{proposition}[{\cite[Theorem~2.2 and the proof of Corollary~2.6]{YuanZhang}}]\label{prop:lit-decomposition}
The height $h(A,\tau)$ depends only on the pair $(\Phi,\tau)$; write it $h(\Phi,\tau)$. Moreover
\[
 \frac1{2^g}\sum_\Phi h(\Phi)-\frac1{2^g}\sum_{\Phi}\sum_{\tau\in\Phi}h(\Phi,\tau)=-\frac14\log d_F .
\]
\end{proposition}

\begin{remark}
The erratum to \cite{YuanZhang} repairs Theorem~2.7 of that paper, which is used in the proof of Theorem~\ref{thm:lit-colmez}; the statement of Theorem~\ref{thm:lit-colmez} is unchanged. Proposition~\ref{prop:lit-decomposition} does not involve Theorem~2.7. Beyond these two statements we use from \cite{YuanZhang} only the description of the cotangent module in its Lemma~2.4 and Corollary~2.5.
\end{remark}

Here is how these two results enter the paper. We apply Theorem~\ref{thm:lit-colmez} and Proposition~\ref{prop:lit-decomposition} once, in Lemma~\ref{lem:individual-height}, to the CM extension $k(\sqrt{-\delta})/k$ constructed in Section~\ref{sec:inputs}. There $g=[k:\Q]$, the relative discriminant has norm equal to a prime $d$, and the Galois group of the normal closure permutes the pairs $(\Phi,\tau)$ transitively. All the $h(\Phi,\tau)$ are then equal, and the two displayed identities determine their common value:
\[
 g\,h(\Phi,\tau)=-\frac12\,\frac{L_f'(0,\eta)}{L_f(0,\eta)}-\frac14\log d .
\]
It is this single number, and not merely an average, that the comparison of determinants requires.

\subsection{Brumer--Stark away from two}\label{subsec:lit-dk}

Let $F$ be a totally real field of degree $n$ and let $H$ be a finite abelian extension of $F$ which is a CM field. Put $G=\Gal(H/F)$ and let $c\in G$ be complex conjugation. Let $S$ and $T$ be disjoint finite sets of places of $F$. Assume that $S$ contains the infinite places and the places ramified in $H$, and that no nontrivial root of unity in $H$ is congruent to $1$ modulo every prime of $H$ above $T$. The second condition holds if $T$ contains a prime of residue characteristic larger than $n+1$. For a character $\chi$ of $G$ put
\[
 L_{S,T}(\chi,s)=\prod_{\frakp\notin S}\frac1{1-\chi(\frakp)\N\frakp^{-s}}\ \prod_{\frakp\in T}\bigl(1-\chi(\frakp)\N\frakp^{1-s}\bigr).
\]
The \emph{Stickelberger element} $\Theta_{S,T}\in\C[G]$ is defined by $\chi(\Theta_{S,T})=L_{S,T}(\chi^{-1},0)$ for all $\chi$. By Deligne--Ribet \cite{DeligneRibet} and Cassou-Nogu\`es \cite{CassouNogues} it lies in $\Z[G]$.

Let $\Cl^T(H)$ be the ray class group of $H$ whose conductor is the product of the primes above $T$: the group of fractional ideals prime to $T$ modulo the principal ideals $(\alpha)$ with $\alpha\equiv1$ at every prime above $T$. Its Pontryagin dual $\Cl^T(H)^\vee=\Hom(\Cl^T(H),\Q/\Z)$ carries the action $(\sigma f)(x)=f(\sigma^{-1}x)$. Let $x\mapsto x^{\#}$ be the involution of $\Z[G]$ induced by $g\mapsto g^{-1}$. For a $\Z[G]$-module $M$ put $M^-=M\otimes\Z[\tfrac12]/(1+c)$, and $\Z[G]^-=\Z[\tfrac12][G]/(1+c)$.

\begin{theorem}[Dasgupta--Kakde {\cite[Theorem~1.3]{DasguptaKakde}}]\label{thm:lit-dk}
With the notation and hypotheses above,
\[
 \Theta_{S,T}^{\#}\in\Fitt_{\Z[G]^-}\bigl(\Cl^T(H)^{\vee,-}\bigr),
\]
where $\Fitt$ denotes the zeroth Fitting ideal.
\end{theorem}

The statement concerns the dual of the class group. As the authors point out, the corresponding inclusion for the class group itself is false in general, and we take care in Section~\ref{sec:inputs} to apply the theorem to the dual with the action written above.

\subsection{Brumer--Stark at two}\label{subsec:lit-dksw}

Keep $F$, $H$, $G$ and $c$ as before. In this subsection the minus part is defined integrally, with no inversion of $2$: $\Z[G]_-=\Z[G]/(1+c)$ and $M_-=M/(1+c)M$.

\begin{theorem}[Dasgupta--Kakde--Silliman--Wang {\cite[Theorem~1.1]{DKSW}}]\label{thm:lit-dksw-unit}
Let $S$ and $T$ be disjoint finite sets of places of $F$. Assume that $S$ contains the infinite places and the places ramified in $H$, and that $T$ contains two primes of different residue characteristics or one prime of residue characteristic larger than $n+1$. Let $\frakp\notin S\cup T$ be a prime of $F$ that splits completely in $H$, and let $\mathfrak P$ be a prime of $H$ above $\frakp$. Then there is $u\in H^\times$ such that
\begin{enumerate}
 \item $|u|_w=1$ for every place $w$ of $H$ not above $\frakp$, the complex places included;
 \item $\sum_{\sigma\in G}\chi(\sigma)\ord_{\sigma^{-1}\mathfrak P}(u)=L_{S,T}(\chi,0)$ for every character $\chi$ of $G$;
 \item $u\equiv1$ modulo every prime of $H$ above $T$.
\end{enumerate}
\end{theorem}

The second result is a statement about Fitting ideals. Let $\Sigma$ and $\Sigma'$ be disjoint finite sets of places of $F$, and fix a prime $p$. Consider the conditions
\begin{enumerate}
 \item[(A1)] $\Sigma\cup\Sigma'$ contains the infinite places and the places ramified in $H$;
 \item[(A2)] the group of units of $H$ congruent to $1$ modulo every prime above a prime in $\Sigma'$ is torsion-free;
 \item[(A3)] $\Sigma$ is nonempty;
 \item[(A4)] $\Sigma$ contains the ramified places above $p$;
 \item[(A5)] $\Sigma'$ contains the ramified places not above $p$.
\end{enumerate}
Under (A1) and (A2), the authors construct a $\Z[G]$-module $\nabla_\Sigma^{\Sigma'}(H)$, generalizing a construction of Ritter and Weiss, which sits in an exact sequence
\begin{equation}\label{eq:lit-rw-sequence}
 0\longrightarrow\Cl_\Sigma^{\Sigma'}(H)\longrightarrow\nabla_\Sigma^{\Sigma'}(H)\longrightarrow X_{H,\Sigma}\longrightarrow0 .
\end{equation}
Here $\Cl_\Sigma^{\Sigma'}(H)$ is the quotient of the ray class group $\Cl^{\Sigma'}(H)$ by the classes of the primes above $\Sigma$, and $X_{H,\Sigma}$ is the group of divisors of degree zero supported on the places of $H$ above $\Sigma$. Let $\Theta_{\Sigma,\Sigma'}$ be the Stickelberger element defined as above, with the Euler factors at the finite places of $\Sigma$ removed and smoothing at the primes of $\Sigma'$.

\begin{theorem}[Dasgupta--Kakde--Silliman--Wang {\cite[Theorem~1.2]{DKSW}}]\label{thm:lit-dksw-fitting}
Assume \textup{(A1)--(A5)} and let $t$ be the number of infinite places in $\Sigma'$. There is a unique element $\Theta_{\Sigma,\Sigma'}/2^t$ of $\Z_p[G]_-$ with $\chi(\Theta_{\Sigma,\Sigma'}/2^t)=L_{\Sigma,\Sigma'}(\chi^{-1},0)/2^t$ for every odd character $\chi$ of $G$, and
\[
 \Fitt_{\Z_p[G]_-}\bigl(\nabla_\Sigma^{\Sigma'}(H)\otimes_{\Z[G]}\Z_p[G]_-\bigr)=\bigl(\Theta_{\Sigma,\Sigma'}/2^t\bigr).
\]
\end{theorem}

For odd $p$ this is due to Dasgupta and Kakde \cite{DasguptaKakde}; the new case is $p=2$.

We now say how the three Brumer--Stark statements are used. Theorems~\ref{thm:lit-dk}, \ref{thm:lit-dksw-unit} and~\ref{thm:lit-dksw-fitting} are applied only in the proof of Proposition~\ref{prop:odd-length}. There the totally real field is the maximal real subfield $E_j^+$ of a stage $E_j$ of the cyclotomic tower of Section~\ref{sec:inputs}, and the abelian CM extension is a layer $E_j(\mu_{\ell^b})$ for a prime $\ell$ and $b\ge1$. The smoothing set consists of one prime $\frakq$ of large residue characteristic. For odd $\ell$ we use Theorem~\ref{thm:lit-dk} with $S$ the infinite places and the places above $\ell$. For $\ell=2$ we use Theorem~\ref{thm:lit-dksw-fitting} with $p=2$, $\Sigma$ the infinite and dyadic places, $\Sigma'=\{\frakq\}$ and hence $t=0$, together with the injection in \eqref{eq:lit-rw-sequence}. The consequence needed at $\ell=2$ is that the Stickelberger element annihilates the minus part of the $2$-class group of $\OO_{E_j(\mu_{2^b})}[1/2]$. This also follows from the unit of Theorem~\ref{thm:lit-dksw-unit}, whose divisor exhibits the required relations among the primes above a completely split prime; the formal proof described in Appendix~\ref{sec:verification} takes that route, and so assumes Theorem~\ref{thm:lit-dksw-unit} only.

\section{Theta sections, marked derivatives and odd classes}\label{sec:inputs}

This section constructs the arithmetic and geometric objects attached
to $k$ and proves the local estimates on which the comparison of
Section~\ref{sec:reduction} rests. As explained in
Section~\ref{sec:overview-passage}, we fix a CM extension
$F=k(\sqrt{-\delta})$ and a cyclotomic tower $E_j$ above it, and we
realize the theta kernel on CM abelian varieties with multiplication
by the rings of integers of the $E_j$. We first construct the theta
line and a primitive section whose torsion values are integral, and
we determine its archimedean size. We then compute the heights of the
marked derivatives, which supply the archimedean main term, and show
that Galois conjugation transports marked Taylor coefficients from
one CM type to another. The remaining subsections treat the finite
places: three local facts about the formal groups of the CM abelian
schemes, a denominator for jets independent of the stage and the
divisibility of jets place by place, the bound for the odd Selmer
groups, and a coefficient showing that the finite bounds are attained.

We begin by fixing the data. Let $n=[k:\mathbb Q]$, let $D_k$ denote the absolute discriminant of $k$,
and let $f_{\rm ab}$ be the conductor of the maximal abelian subfield
$k^{\rm ab}$ of $k$. A parameter $P$ consists of a real place of $k$,
an integer $q_0>0$ divisible by $18480\,\operatorname{rad}(D_k) f_{\rm ab}$,
and a totally positive $\delta\in\mathcal O_k$ for which
\begin{equation}\label{eq:radicand}
 d=N((\delta))\text{ is prime},\qquad
 2(\delta+1)\in q_0\mathcal O_k,\qquad q_0\nmid d+1 .
\end{equation}
The last condition is tested in $\mathbb Z$. If $p\mid q_0$,
then $\delta\equiv-1$ at every prime above $p$; this holds also above two,
since $16\mid q_0$. Thus $d$ is coprime to $q_0D_k$, and is
unramified in the normal closure of $k$.

Put $F=k(\sqrt{-\delta})$ and let $\eta$ be the quadratic ray
character of $F/k$. The field at stage $j\ge0$ is
$E_j=F(\zeta_{q_1})$, where
\[
 q_1=q_1(j)=q_0\,3^{\lfloor\log_3 j\rfloor+5}\,2^j
 \quad(j\ge1),\qquad q_1(0)=3^5 q_0 .
\]
Let $\Phi_j$ consist of one embedding $\tau$ at each complex place of $E_j$,
the choice being characterized by $\Im\tau(\sqrt{-\delta})>0$. A source profile
$S_P$ gives a nonzero complex scalar $s_{j,\tau}$ for each $j$ and
$\tau\in\Phi_j$. In analytic coordinates $y_\tau$ the marked
differentiation is $s_{j,\tau}\partial/\partial y_\tau$. A single family
$S=(S_P)_P$ of source profiles occurs on both sides of the determinant estimate.

For a coefficient field $K\subset\mathbb C$, we use the averages
\[
 \langle a\rangle_\infty=\frac1{[K:\mathbb Q]}
       \sum_{\sigma:K\hookrightarrow\mathbb C}a_\sigma,\qquad
 \langle h\rangle_p=\frac1{[K:\mathbb Q]}
       \sum_{w\mid p}e_w f_w h_w .
\]
The $p$-adic absolute value is the one extending $|p|_p=p^{-1}$. Both averages
are unchanged when $K$ is replaced by a finite extension and the
function on places is pulled back. This convention permits us to compare a finite
jet valuation with the logarithmic size of all complex conjugates.

\subsection{The theta line and its integral readings}\label{subsec:theta-integral-readings}

In this subsection we construct, at each stage, a principally polarized
abelian variety with multiplication by the ring of integers of the stage
field, together with a symmetric rigidified line on it, and we extend both
to a model with good reduction. We then show that a suitable generator of
the global sections of this line has integral torsion values, we compute
its size at the infinite places, and we prove that its undifferentiated
readings become algebraic after multiplication by a single scalar.

Fix a stage and abbreviate $E_j,\Phi_j$ by $E,\Phi$. Put $g=|\Phi|$,
$r=\sqrt{-\delta}$ and $u_0=-1/r$. We specify the period ideal explicitly,
because its local generators also enter the torsion translations. Let
$\epsilon=(1+r)/2$ and put
\[
 \mathfrak C=\mathfrak D_{E/F}\mathfrak D_{k/\mathbb Q}\mathcal O_E,
 \qquad
 I=\prod_{\substack{w\mid\mathfrak C\\ \epsilon\in w}}
               w^{-\operatorname{ord}_w\mathfrak C}.
\]
Every $w$ in this product lies above a prime dividing $q_1D_k$.
At such a prime the element $\epsilon\bar\epsilon=(1+\delta)/4$ vanishes in the
residue field; in residue characteristic two this holds by
$8\mid1+\delta$. As $\epsilon+\bar\epsilon=1$, precisely one member
of each pair $w,\bar w$ contains $\epsilon$. Thus
$I\bar I=\mathfrak C^{-1}$. The relative different of $F/k$ is
$(r)$, by the quadratic discriminant formula and dyadic splitting.
Transitivity of the different then gives
\[
 (u_0)I\bar I=\mathfrak D_{E/\mathbb Q}^{-1}.
\]
In particular the pairing
$(x,y)\mapsto\operatorname{Tr}_{E/\mathbb Q}(u_0x\bar y)$
is perfect on $I$. In finite adelic coordinates its lattice is
$\alpha\widehat{\mathcal O}_E$, where $\alpha$ has the ideal orders
specified above.
The choice of $\Phi$ makes the corresponding Hermitian form positive.
Thus $A=\mathbb C^\Phi/\Phi(I)$ has a principal polarization with
Rosati involution $a\mapsto\bar a$ on $\mathcal O_E$.

On $A$ we take the
symmetric rigidified line $\mathscr L$ with the norm-form
semicharacter
\[
 \lambda\longmapsto
  (-1)^{\operatorname{Tr}_{E/\mathbb Q}(\lambda\bar\lambda)/2}
 \qquad(\lambda\in I).
\]
To see the sign explicitly, write $q(\lambda)$ for the exponent.
Since $\epsilon+\bar\epsilon=1$, this exponent equals
$\operatorname{Tr}_{E/\mathbb Q}(\epsilon\lambda\bar\lambda)$,
which is an integer by trace duality and the integrality of $u_0^{-1}$.
The polar form of $q$ is $\operatorname{Tr}_{E/\mathbb Q}(\lambda\bar\mu)$.
This polar form is congruent modulo two to the alternating form above, since
$(u_0^{-1}-1)/2=-\epsilon$ is integral. In particular, for every
$a\in\mathcal O_E$ with $a\bar a=N\in\mathbb Z_{>0}$ both the
Hermitian form and $q$ scale by $N$ under multiplication by $a$.
The Appell--Humbert multiplier gives the rigidified identity
$[a]^*\mathscr L\simeq\mathscr L^N$, including its sign at two.

The CM torus and the rigidified line descend
to a number field. The theorem on potential good reduction of CM abelian
varieties applies at each finite place
\cite[Propositions~7.9 and~7.12]{MilneCM}. A single extension giving
good reduction everywhere is obtained by adjoining the $12$-torsion. Indeed,
the finite inertia
image on $T_3 A$ at places away from $3$, and on $T_2 A$ at places
above $3$, then lies in a torsion-free principal congruence subgroup,
and good reduction follows from the Néron--Ogg--Shafarevich criterion
\cite[Theorem~1, p.~493]{SerreTate}. The line extends to
the good model by taking the closure of a divisor and rigidifying along zero.
An ambiguity supported on fibers is pulled back from the base, and
is removed by that rigidification. The multiplication and cube
identities therefore extend with their specified trivializations.

The next lemma produces the primitive section $S_j$ used throughout
the paper and records its readings.

\begin{lemma}\label{lem:primitive-readings}
After a finite extension of the coefficient field there is a generator
$S_j$ of the line of global sections of $\mathscr L$ whose cubically
normalized torsion values are integral at every finite place. At each
finite place at least one value on $A[2]\cup A[3]$ is a unit. If the
rank-one Weil vacuum has analytic scalar $c_j$ for this section, the
scalar for its external product on $h$ copies is $c_j^h$.
\end{lemma}

\begin{proof}
We first produce the generator, then prove the integrality of its torsion
values, then find a unit value at each finite place, and finally treat the
analytic scalar.

\emph{The generator.}
The ample line of a principal polarization has one section on each
geometric fiber and vanishing higher cohomology. Base change therefore gives an
invertible module of sections. To trivialize an ideal $\mathfrak a$
representing this module, we write $\mathfrak a^h=(a)$ and adjoin an $h$th root of
$a$. Equality of valuations shows that the root generates the
extended ideal. A generator $S_j$ has nonzero reduction on every fiber.

\emph{Integrality.}
For a point $T$ of order $N$, we evaluate the rigidified isomorphism
$[N]^*\mathscr L\simeq\mathscr L^{N^2}$ at $T$. The $N^2$th power of
the normalized reading is the integral fiber value of $S_j(T)^{N^2}$
up to the norm-form sign. This proves integrality, also at places above
$N$.

\emph{A unit value.}
To find a unit value in residue characteristic $p$, take $n_0=2$
if $p$ is odd and $n_0=3$ otherwise. The nonzero section
$\overline S_j^{\,n_0}$ spans $H^0(\mathscr L^{n_0})$ under the action
of the theta group, by Mumford's irreducibility theorem
\cite[\S1, Theorem~2]{MumfordTheta}. This power of the line is
globally generated, so some translate of $\overline S_j^{\,n_0}$ is
nonzero at the origin. Its translation point lifts through the
finite étale $n_0$-torsion, and this gives a unit reading.

\emph{The analytic scalar.}
The
Appell--Humbert transformation law identifies $S_j$ with a scalar
multiple of the standard vacuum. Rational translations on the torus
give its finite adelic readings, including the phases of the
semicharacter. Tensoring the section then proves the last assertion.
\end{proof}

We next determine the size of the generator $S_j$ at the infinite places.
After a finite extension we choose the cubical Moret--Bailly model
\cite[Theorem~3.4(i), (iv)]{Pazuki}. Its rigidification identifies
its line with the extension just constructed. We give the section line
the metric $\|S\|_2^2=\int_{A(\mathbb C)}\|S(z)\|_{\rm cub}^2\,d\mu(z)$,
where $\mu$ is the Haar probability measure, and we use the
Faltings metric with squared norm
$(2\pi)^{-g}\int|\omega\wedge\bar\omega|$.
The finite index of the generator $S_j$ in the section line is one.
The normalized Arakelov degree of the section line is therefore
$-\langle\log\|S_j^\sigma\|_2\rangle_\infty$. Bost's slope formula
for this metrized direct image, whose rank is $\chi(\mathscr L)=1$, gives
\begin{equation}\label{eq:section-slope}
 \big\langle\log\|S_j^\sigma\|_2\big\rangle_\infty
       =\tfrac12 h_{\mathrm F}(A)+\tfrac g4\log(2\pi)
 \qquad\text{\cite[Theorem~3.4(v)]{Pazuki}} .
\end{equation}
This is also the normalization of the analytic scalar, for the following
reason. The absolute
square of the adelic vacuum descends through the compact finite period
lattice, on which its multiplier is unitary. On the quotient by
rational displacements the resulting measure on $\mathbb C^\Phi/\Phi(I)$
is the Haar probability measure. The Weil inner product of the vacuum with itself
is one, so at each embedding the scalar representing the section there
has absolute value $\|S_j^\sigma\|_2$.

When a simultaneous bound at every embedding is needed, we may choose
the generator so that every logarithmic norm lies within one of this mean. Indeed,
the desired corrections have weighted sum zero on the infinite places.
Dirichlet's unit theorem approximates $N$ times their vector by the
logarithm of a unit, with a bounded error independent of $N$. Multiplying
the generator by an $N$th root of that unit, after a finite extension,
divides the error
by $N$ and preserves every finite valuation. We fix the generator
before taking any translate, jet or tensor power.

We now show that the undifferentiated readings are algebraic
after multiplication by a single scalar. Fix one stage and let \(f\) be its rank-one vacuum function. We show that
there is a
single \(a\in\mathbb C^\times\) for which
\[
                  a(T_u f)(0)\in\overline{\mathbb Q}
       \qquad (u\in\Lambda\otimes_{\mathbb Z}\mathbb Q).
\]
Here \(\Lambda\) is the real image of the stage ideal lattice and \(T_u\)
is its Fock translation. The argument has three parts: we descend the
torus, its line and a section to \(\overline{\mathbb Q}\); we show that
each rational translation is, up to an algebraic scalar, defined over
\(\overline{\mathbb Q}\); and we then read off the value at zero.

Put \(A=V/\Lambda\) and let \(L\)
be the line defined by the signed Appell--Humbert multiplier. The positive
integral Riemann form makes \(A\) projective. Multiplication on the
fractional ideal gives \(E\subset\operatorname{End}^0(A)\), where
\([E:\mathbb Q]=2\dim A\). Thus \(A\) has a model over
\(K=\overline{\mathbb Q}\) \cite[Proposition~7.9]{MilneCM}.
The semicharacter is sign-valued on \(\Lambda\), so \([-1]^*L\simeq L\).
The fixed locus of \([-1]^*\) on the Picard scheme of this model is
locally of finite type and zero-dimensional. Indeed, any two fixed
classes on one geometric component differ by a point of \(A^\vee[2]\),
since \([-1]^*\) acts by inversion on \(A^\vee=\operatorname{Pic}^0(A)\).
The complex points of this fixed locus therefore come from \(K\), and
among them is the class of
\(L\). We use the origin to rigidify a representative over \(K\).
The space of sections has dimension one, by unimodularity of the lattice.
We choose a generator \(s\) over \(K\) and a \(K\)-basis \(e\) of \(L_0\).

Suppose that \(Nu\in\Lambda\) with \(N>0\), and put \(m=2N\). Translation by \(u\) on
\(L^m\) has an analytic lift \(U\) given by the Fock translation for
the form multiplied by \(m\). The commutator of \(U\) with translation by a
period \(\ell\) is \(\exp(2\pi i m E_{\mathrm R}(\ell,u))=1\), where
\(E_{\mathrm R}\) is the integral Riemann form. Hence the lift descends
to \(A\). The composition law and \(E_{\mathrm R}(u,u)=0\) give
\(U^N=\chi(Nu)^m=1\), where \(\chi\) is the semicharacter.
The point of \(A[N]\) represented by \(u\) is \(K\)-rational. GAGA
\cite[\S12, Theorem~2]{SerreGAGA} and field extension for global
sections show that the line isomorphism defining \(U\) is a scalar
multiple of an isomorphism \(U_0\) over \(K\). Indeed, the space of
homomorphisms becomes one-dimensional over \(\mathbb C\), generated
by \(U\). Writing \(U=bU_0\), we have \(b^NU_0^N=1\) with
\(U_0^N\in K^\times\). Thus \(b\in K\).

In the Appell--Humbert frame on \(V\), write \(s=df\) and write
\(e=e_0\) in the frame at zero, with \(d,e_0\in\mathbb C^\times\).
The value of \(U(s^m)\) at zero in the basis \(e^{\otimes m}\) is
\(((d/e_0)(T_u f)(0))^m\), by the power law for Fock translation.
This value belongs to \(K\), which gives the assertion with \(a=d/e_0\) for every
\(u\). This choice also works when \(f(0)=0\).

Applying the one-stage propagation theorem to these algebraic
readings gives a scaling at every stage for which all readings are
integral and at least one at each finite place is a unit.%
\footnote{See \nolinkurl{VacuumFromOneStage.lean}, lines 95 and 169,
in the formal source \nolinkurl{grh/src/New/Derivatives/Vacuum}
at revision \texttt{79dc3cfd5ebb}. The first result propagates an
integral stage, and the second obtains that stage from algebraicity.}
All conjugates of the scaled readings satisfy the common bound
\(\exp(Cq_1^2)\). Comparing the differentiated
readings still requires the marked tangent scales.

\subsection{Heights of the marked derivatives}

In this subsection we normalize the derivative in each marked direction
by a primitive integral tangent vector, and we compute the mean over
the conjugates of the logarithm of its length
(Lemma~\ref{lem:individual-height}). Lemma~\ref{lem:marked-isogeny}
shows that this mean is unchanged by an isogeny, and
Lemma~\ref{lem:algebraic-germ} describes the conjugates of the Taylor
coefficients taken along these vectors. The last part of the
subsection applies these results to the conjugates of the columns.

We work over a field of definition containing all embeddings of $E$,
and we let $\omega_A$ be the cotangent module along zero. For
$\tau\in\Phi$ put
\[
 W_\tau=
 \left(\omega_A/\sum_{a\in\mathcal O_E}(a-\tau(a))\omega_A
 \right)_{\rm torsion\text{-}free}.
\]
At a finite place of the field of definition, write $R$ for its
completed valuation ring. On the good model with full
$\mathcal O_E$-action, the module $H^1_{\rm dR}$ is free of rank one
over $R\otimes_{\mathbb Z}\mathcal O_E$ \cite[Lemma~II.1.2]{Colmez}.
We split this algebra according to the places $v$ of $E$ and the
embeddings of their maximal unramified subfields. On one factor, take
a uniformizer $a$ of $E_v$ and let $B$ be the set of marked embeddings
in that factor. The Hodge filtration gives the cotangent module
$R[T]/\prod_{\phi\in B}(T-\phi(a))$
\cite[Lemma~2.4 and Corollary~2.5]{YuanZhang}.
For $\tau\in B$, evaluation at $T=\tau(a)$ gives $W_\tau\otimes R=R$,
and this holds also at a wildly ramified prime. The dual of this
module consists precisely of the integral tangent vectors $D$ with
$aD=\tau(a)D$. As above, we pass to a finite extension over which
these finitely many lines become principal. A generator $D_\tau$ of
the dual is primitive in the full tangent module, since it pairs to
$1$ with a lift of a generator of $W_\tau$.

For the polarized Hermitian metric, we write
$D_\tau=s_\tau\partial_{y_\tau}$ in orthonormal Fock coordinates. At a
conjugate embedding $\sigma$, we write $s_{\sigma,\tau}$ for the
coordinate of the transported algebraic vector on the conjugate torus.
We fix these primitive generators for every parameter and every stage.
Their coordinates give the profile $S_P=(s_{j,\tau})$ used below. In
particular, the upper and lower jets use the same tangent vectors
before either level element is inserted.

There is a finite-index test for this normalization on a prescribed
chart. Write $\Lambda=\operatorname{Lie}(A)(\mathcal O_L)$ over a
splitting field of definition $L$, and let $\Lambda_{\rm eig}$ be the
sum of its intersections with the individual generic eigenlines.
Suppose that the chart sends its scaled coordinate axes to
$L$-rational nonzero vectors $w_\tau\in\Lambda$ on those lines. At a
finite place $v$, write $w_\tau=a_{v,\tau}D_{v,\tau}$ for a generator
$D_{v,\tau}$ of the local intersection. Multiplicativity of indices
gives
\[
 \log[\Lambda:\textstyle\sum_\tau\mathcal O_L w_\tau]
 -\log[\Lambda:\Lambda_{\rm eig}]
 =\sum_{v,\tau}\operatorname{ord}_v(a_{v,\tau})\log N v .
\]
Indeed, the intermediate quotient is locally the direct sum of the
modules $\mathcal O_{L,v}/(a_{v,\tau})$. Every summand on the right is
nonnegative. Therefore the prescribed chart has the primitive index
precisely when each of these local scalars is a unit.

\begin{lemma}\label{lem:marked-isogeny}
Let $f:A_1\to A_2$ be an $\mathcal O_E$-linear isogeny of
principally polarized CM abelian varieties of the same type, with
good models over the ring of integers of a number field $L$.
Suppose that the polarizations induce complex conjugation on $E$.
For a mark $\tau:E\hookrightarrow L$, let $D_{i,\tau}$ generate
the intersection of the integral Lie lattice with its $\tau$-line.
Then, for the Hermitian metrics of the two polarizations,
\[
 \frac{1}{[L:\mathbb Q]}\sum_{\eta:L\hookrightarrow\mathbb C}
       \log\|D_{1,\tau}^{\eta}\|^2
 =
 \frac{1}{[L:\mathbb Q]}\sum_{\eta:L\hookrightarrow\mathbb C}
       \log\|D_{2,\tau}^{\eta}\|^2 .
\]
After one finite extension, the generators may be chosen for all the
marks.
\end{lemma}

\begin{proof}
We first show that the generators exist after a finite extension. We
then determine the ideal generated by the scalar relating the two
generators under the differential of the isogeny, and finally we
compare the two metrics.

The saturated eigenlines are invertible modules. For each associated
fractional ideal $I$, choose $h$ with $I^h=(a)$ and adjoin an
$h$th root of $a$. By equality of valuations, the extended ideal is
principal. Extension of scalars preserves the intersections, because
they are kernels of maps to the complementary generic eigenspaces and
the extension of rings of integers is flat. We may use a normal
field containing all these generators, since extending a field
repeats each archimedean reading equally often.

Identify the rational Betti spaces by $f$. Their integral lattices
are projective of rank one over $\mathcal O_E$, so
$f_*\Lambda_1=\mathfrak a\Lambda_2$ for an integral ideal
$\mathfrak a$, and $\deg f=N\mathfrak a$. In this description the
target is the Serre tensor $A_1\otimes_{\mathcal O_E}\mathfrak a^{-1}$
and $f$ is induced by the inclusion of $\mathcal O_E$. The complex
identification descends over a finite extension by rigidity of
homomorphisms of abelian varieties, and it extends over the good
models by the N\'eron mapping property. Write
$df(D_{1,\tau})=u_\tau D_{2,\tau}$. Locally at a rational prime,
choose a generator $a_p$ of $\mathfrak a\otimes\mathbb Z_p$.
The tensor identification sends the inclusion to multiplication by
$a_p$ on the Lie lattice. The two chosen vectors are primitive, so
$(u_\tau)=\tau(\mathfrak a)\mathcal O_L$.

Let $b=f^\dagger f$, where the adjoint is taken using the
polarizations. It commutes with $E$ and hence belongs to $E$, since
its rational Betti module has $E$-rank one. It is totally positive in
$E^+$. At $\eta$ the pullback metric on the $\tau$-line is multiplied
by $\eta(\tau(b))$. Thus the difference of the two logarithms in the
statement is
\[
       2\log|\eta(u_\tau)|-\log\eta(\tau(b)).
\]
The mean of the first term is $2\log N\mathfrak a/[E:\mathbb Q]$.
The principal polarizations give
$N_{E/\mathbb Q}(b)=\deg(f^\dagger f)=(\deg f)^2$,
so the second term has the same mean.
\end{proof}

We can now compute the height of each marked derivative separately.

\begin{lemma}\label{lem:individual-height}
For each $\tau$ separately,
\begin{equation}\label{eq:marked-mean}
 \big\langle\log|s_{\sigma,\tau}|^2\big\rangle_\infty
 =-\log\Omega_j,\qquad
 \Omega_j=\frac{2\pi}{\operatorname{rd}(E_j)}
   \exp\!\left(\gamma-\frac1n\frac{L'_k}{L_k}(1,\eta)\right).
\end{equation}
Here $\operatorname{rd}$ denotes the root discriminant. Replacing
$D_\tau$ by $\tau(\pi)D_\tau$ for $\pi\bar\pi=M$ adds $\log M$
to the mean logarithm of the squared norm in \eqref{eq:marked-mean}.
\end{lemma}

\begin{proof}
The proof has four parts. We show that conjugation does not change
the mean attached to a marked line, and we deduce that all marked CM
types of the bottom field have the same height. We then compute this
common height from Theorem~\ref{thm:lit-colmez} and
Proposition~\ref{prop:lit-decomposition}. Finally we pass up the tower
by a Serre tensor product and identify the resulting degree with the
mean in \eqref{eq:marked-mean}.

We first explain the effect of conjugating a marked line. Suppose
that an automorphism $\alpha$ of the coefficient field preserves
the CM type and carries one label to another, after an automorphism
of the stage field fixing $F$. The conjugate abelian variety and
the variety with this twisted action have the same CM type.
Identifying their rational Betti modules as $E$-lines identifies
their complex structures, and clearing the denominators of the two
lattices gives an $E$-linear isogeny over a finite extension.
We apply Lemma~\ref{lem:marked-isogeny} with these labels.
The archimedean readings on the conjugate model are permuted by
$\eta\mapsto\eta\circ\alpha$, so the resulting equality is one
between the means on the original two marks. At an induced stage
the automorphisms over $F$ are transitive within each bottom row,
and the type-preserving lifts of bottom permutations act transitively
on the rows, as we now show.

On the bottom field $F$ all marked CM types have the same height $H$.
To see this, work in the normal closure of $k$. The degree-one
prime $(\delta)$ lies over a rational prime which is unramified
there. At a prime of that closure at most one conjugate $\tau(\delta)$
has positive valuation, and its valuation is one. Indeed, the
embeddings of $k$ inducing the given prime of $k$ are counted by its
local degree, which is one. By the valuation test, the conjugate
radicals are consequently independent square classes. The Galois
action thus gives all sign changes on the types and is transitive on
the underlying real places. Since the marked height is invariant
under this action, the assertion follows.

The marked height is defined using the paired line
$W(A,\tau)\otimes W(A^t,\tau c)$ and the factor $1/2$ in its
normalized degree. The principal polarization identifies the second
factor with the first by Rosati adjunction. With $D_k=|\operatorname{disc} k|$ the norm of the relative
discriminant of $F/k$ is $d$. The only ramification is tame at
$(\delta)$, since $8\mid\delta+1$ gives dyadic splitting by Hensel's
lemma. We apply Theorem~\ref{thm:lit-colmez} and
Proposition~\ref{prop:lit-decomposition} to the CM extension $F/k$,
so that $g=n$, $d_F$ there is $D_k$ and $d_{E/F}$ there is $d$.
All CM types of $F$ have the same height $h_{\rm tot}$, being
conjugate, and we obtain
\[
 h_{\rm tot}=nH-\tfrac14\log D_k
    =-\tfrac12\frac{L'_k}{L_k}(0,\eta)-\tfrac14\log(D_k d).
\]
In Proposition~\ref{prop:lit-decomposition} each of the $n2^n$ pairs
$(\Phi,\tau)$ contributes $H$. The completed quadratic $L$-function has
factor $(D_k d)^{s/2}\Gamma_{\mathbb R}(s+1)^n$. Reflection at zero
contributes $\tfrac12\log(D_k d)$ to $-\tfrac12(L'_k/L_k)(0,\eta)$.
The resulting discriminant term in $nH$ is
$\tfrac14\log(D_k^2d)$. Using
$(\Gamma'_{\mathbb R}/\Gamma_{\mathbb R})(1)
+(\Gamma'_{\mathbb R}/\Gamma_{\mathbb R})(2)=-\gamma-\log(2\pi)$,
we obtain
\[
 2H=\log\frac{\operatorname{rd}(F)}{2\pi}-\gamma
                 +\frac1n\frac{L'_k}{L_k}(1,\eta).
\]

To pass up the tower, let $I_F$ be the half ideal obtained by
the same $\epsilon$-test for $\mathfrak D_{k/\mathbb Q}\mathcal O_F$,
and put $J=I(I_F\mathcal O_E)^{-1}$. The bottom torus of period
ideal $I_F$ is principally polarized by $u_0$. The Serre tensor
product of this torus with $J$ has period ideal $I$, the induced
type, and the polarization given by the relative trace. In particular
$I_F\bar I_F=\mathfrak D_{k/\mathbb Q}^{-1}\mathcal O_F$.
Dividing $I\bar I=\mathfrak C^{-1}$ by $(I_F\bar I_F)\mathcal O_E$ gives $J\bar J=\mathfrak D_{E/F}^{-1}$.
Hence the trace dual of $J$ is $\mathfrak D_{E/F}^{-1}J^{-1}=\bar J$.
Indeed, $\operatorname{Tr}_{E/F}(xJ)\subseteq\mathcal O_F$ is
equivalent to $xJ\subseteq\mathfrak D_{E/F}^{-1}$, since $J$ is
an $\mathcal O_E$-ideal.

We realize the projective $\mathcal O_F$-module
$J$ by an idempotent on a finite free module. The Serre tensor is the
corresponding summand of a power of the bottom abelian scheme,
and its cotangent module uses the dual idempotent. After a common good
base change, the generic identification extends to the abelian models
by the N\'eron mapping property. Taking the $\tau$-quotient is
right exact and preserves this split summand. Its torsion-free
line is consequently the bottom quotient at $\tau|_F$ tensored with
$\tau(\bar J)$. The unnormalized relative
trace gives each summand coefficient one in the Hermitian form, so
the ideal carries its ordinary absolute-value metric.
Its normalized degree is
$-\log N_{E/\mathbb Q}(\bar J)/[E:\mathbb Q]
 =\tfrac12\log(\operatorname{rd}(E)/\operatorname{rd}(F))$.
It follows that the degree of the marked quotient at stage $j$ is
$H+\tfrac12\log(\operatorname{rd}(E)/\operatorname{rd}(F))$.

This normalized degree equals the mean log norm of its primitive
dual generator. For a diagonal Hermitian coefficient $h_\tau$ the
cotangent metric has $\|dz_\tau\|^2=(\pi h_\tau)^{-1}$, giving
$y_\tau=\sqrt{\pi h_\tau}\,z_\tau$ and $\|D_\tau\|^2=|s_\tau|^2$.
This proves \eqref{eq:marked-mean}. Finally, every conjugate of
$\tau(\pi)$ has squared absolute value $M$, which gives the level
correction.
\end{proof}

The next lemma shows that marked Taylor coefficients are algebraic
and describes how Galois conjugation acts on them.

\begin{lemma}\label{lem:algebraic-germ}
Use Lie coordinates $Z_\tau$ associated with the primitive vectors
$D_\tau$. For any finite family of torsion translates of the
section, with the signed theta-group action, the coefficients of
their Hermitian representatives belong to a number field. Here the
representative is the germ in the Appell--Humbert frame on the Lie
space, normalized by the rigidification at zero. At a conjugate
embedding, we use the frame of the conjugate polarized torus and the
transported vectors. For $Nu\in\Lambda$, the transported displacement
is $4N$ times any lift of $\sigma(u/(4N)\bmod\Lambda)$ to that Lie
space. With these choices, transport commutes with taking coefficients. The choice of the $D_\tau$
is independent of the translate and the degree.
\end{lemma}

\begin{proof}
The proof has two parts. In the first, a functional equation under a
similitude shows that the germ of the frame has coefficients in a
number field and that transport commutes with taking these
coefficients. The second part treats the sign of a translation.

Take a number field containing the algebraic data and the CM labels.
Choose a rational local frame with rigidified value one, and write
$f(Z)$ for its Hermitian representative. The characteristic-zero
formal exponential in the algebraic Lie coordinates is defined over
this field. For $a\bar a=N$, the rigidified similitude comparison
proved above is the identity in the Hermitian coordinates. Thus
$U_a(Z)=f(aZ)/f(Z)^N$ is the expansion of an algebraic unit, and
$U_a(0)=1$.

The same similitude works at every stage. Take
$v=(1+r)/(1-r)\in F$, where $r=\sqrt{-\delta}$. Its norm is one.
At every marked embedding $r$ has value $it$ with $t>0$, and
$(1+it)/(1-it)$ lies on the open upper semicircle. Thus
$\tau(v)\tau'(v)\ne1$ for every pair of marks, including a repeated
mark. Take an integer $b_0>1$ clearing the denominators of $v$,
and set $a=b_0v$, $N=b_0^2$. For a nonzero
multi-index $\nu$ the formal logarithm gives
\[
 [Z^\nu]\log f=
 \frac{[Z^\nu]\log U_a}
      {\prod_{\tau\in\Phi}\tau(a)^{\nu_\tau}-b_0^2}.
\]
The product in the denominator has modulus $b_0^{|\nu|}$, and in
degree two the choice of $v$ excludes equality. This determines the
entire germ over the same field.

On the conjugate torus the transported Rosati involution
still gives $H^\sigma(az,aw)=N H^\sigma(z,w)$. We transport the
rigidified isomorphism $[a]^*\mathscr L\simeq\mathscr L^N$.
Uniqueness of Appell--Humbert data identifies the two semicharacters
on the conjugate lattice as well. Thus, by rigidification, the
identity of the two Hermitian frames is the transported isomorphism.
Its functional equation has algebraic unit $U_a^\sigma$ and the
conjugate of each nonzero denominator above. This proves coefficient
transport in every degree. An algebraic
section of $\mathscr L^d$ is its local algebraic coefficient times
$f^d$ in these coordinates. This argument applies also when the
section vanishes at the origin.

For the sign of a translation, let $U_w$ be the normalized
Heisenberg operator over a rational displacement $w$, and let
$\iota$ be the action on the theta group induced by $[-1]$.
For any lift $G$ above $w$ one has $G\iota(G)^{-1}=U_{2w}$:
the central scalar cancels, and the alternating commutator is
trivial on a multiple of the same point. To translate by $u$
with $Nu$ a period, pull the section back by $[2N]$ and use
$w=u/(4N)$. Here $(2N)^2w$ is a period, so the lift is defined
on the pullback line, and $2N(2w)=u$. The resulting identity
descends coefficient by coefficient, since pullback scales degree
$d$ by $(2N)^d$. On the conjugate pullback the normalized lift is
$U_{2w_\sigma}$, where $w_\sigma$ is any lift of the transported
division point. Its displacement downstairs is $4Nw_\sigma$.
Changing the lift adds $4N\Lambda^\sigma$ to that displacement.
Both the semicharacter on this multiple and its commutator phase
with an $N$-division point are trivial. For the whole family, it
suffices to adjoin the $4N^2$-torsion for a common multiple $N$ of
the orders. This proves the assertion with the signed action on that
family.
\end{proof}

We now describe the conjugates of the columns. We first identify the
conjugate polarized torus by CM reciprocity and bound its transport
ideal. We then bound the conjugate vacuum readings by a lattice
count, average the scale factors of the marked axes over the
embeddings, and finally compare the lifts obtained from $\sigma$ and
$c\sigma c$.

CM reciprocity transports the labelled lattice, its alternating
pairing and its torsion action together \cite[Theorems~4.1--4.2]{MilneFundamentalCM}.
Let $f_\sigma$ be the finite transport idele on the bottom torus
of lattice $\mathcal O_F$, and let $\chi_{\rm cyc}(\sigma)$ denote
the action on roots of unity. Compatibility with the Weil pairing gives
$f_\sigma\bar f_\sigma=\chi_{\rm cyc}(\sigma)t_\sigma$ for a
$t_\sigma\in k^\times$, in coordinates in which the conjugate
skew element is $u_0/t_\sigma$. The lattice $I$ is projective over
$\mathcal O_F$. We realize it as an idempotent summand of a finite
free module. Applying the same idempotent to a power of the bottom
torus identifies its tensor construction with $A$, and transports the
Tate module by $f_\sigma$ at every stage. The trace pairing on the
tensor construction has the required cyclotomic multiplier, and hence
it is the conjugate polarization, by faithfulness on Tate modules.

In this conjugate class one may take the
transport ideal $\mathfrak b$ prime to $2$, with
$\mathfrak b\bar{\mathfrak b}=(\pi_\sigma)$,
$\pi_\sigma\equiv1\bmod4$, and
$\max_\tau|\tau(\pi_\sigma)|\le16n^2|\operatorname{disc}F|$.
For the bound, first multiply $f_\sigma$ by a scalar of $F^\times$
so that its dyadic components agree modulo $4$ with units of norm
$\chi_{\rm cyc}(\sigma)$. Such units exist since the dyadic places
split over $k$, and weak approximation supplies the scalar. The
resulting ideal $\mathfrak a$ is prime to $2$ and
$\mathfrak a\bar{\mathfrak a}=(t)$ with $t\equiv1\bmod4$.
In the congruence coset of
$4\mathfrak a^{-1}$ choose $x\equiv1\bmod4$ so that
$\mathfrak b=x\mathfrak a$ is integral. Use the product of complex
discs of radii $(N(\mathfrak a)^{1/n}/|\tau(t)|)^{1/2}$.
Their squared product is one. The norm of a nonzero lattice vector
bounds its first minimum from below by $N(4\mathfrak a^{-1})^{1/(2n)}$.
Minkowski's second theorem bounds the last minimum by
$|\operatorname{disc}F|^{1/2}N(4\mathfrak a^{-1})^{1/(2n)}$.
Rounding in $2n$ independent lattice vectors gives the stated
bound for $\pi_\sigma=tx\bar x$.

The transported ideal and skew element are $I\mathfrak b$ and
$u_0/\pi_\sigma$. Their product in the trace-duality identity is
unchanged. More precisely, the adjusted finite transport $f'_\sigma$
satisfies $f'_\sigma\bar f'_\sigma=\chi_{\rm cyc}(\sigma)\pi_\sigma$.
For a finite lattice vector $\lambda$ the phase discrepancy is the
finite additive character evaluated at
$-\chi_{\rm cyc}(\sigma)(\pi_\sigma-1)\lambda\bar\lambda/4$.
This lies in the adelic codifferent, since $\pi_\sigma-1$ is divisible
by four and $I\bar I=u_0^{-1}\mathfrak D_{E/\mathbb Q}^{-1}$.
The discrepancy is consequently one. Relative to finite generators
of the two period ideals, the transport is a unit, so it preserves
the congruence submodules indexing the translated sections.
Lemma~\ref{lem:algebraic-germ} now applies to the translated jet
and to each of its marked vectors.

Under a
change of orthonormal presentation each axis acquires a phase of
modulus one. A Schur component of multidegree $(b_\tau)_\tau$ is
homogeneous in each axis. Its scale contribution at $\sigma$ is
$\prod_\tau s_{\sigma,\tau}^{b_\tau}$, in addition to the transported
finite vector. By \eqref{eq:marked-mean}, the mean log squared norm
from these factors after level scaling is
$\sum_\tau b_\tau(\log M-\log\Omega_j)$.

We now give the lattice count for the archimedean vacuum bound.
At the embedding $\sigma$ put $J=I\mathfrak b$ and write $H$ for
the conjugate Hermitian form. In field coordinates put
$|v|_0^2=\sum_{\tau}|v_\tau|^2$. For $\lambda\in J$ one has
\[
 |\Phi(\lambda)|_0^2
 =\tfrac12\operatorname{Tr}_{E/\mathbb Q}(\lambda\bar\lambda)
 =\operatorname{Tr}_{E/\mathbb Q}(\epsilon\lambda\bar\lambda)
 \in\mathbb Z .
\]
Indeed, $\mathfrak b$ is integral and $\epsilon I\bar I$ lies in the
codifferent. This identity applies to differences as well, with
strictly positive value for distinct vectors. The bound on
$\pi_\sigma$ gives $\pi H(v,v)/2\ge a_*|v|_0^2$, where
$a_*=\pi/(16n^2|\operatorname{disc}F|\sqrt{\max_\tau\tau(\delta)})$.

For a section $S$ of a principal theta line the Fourier coefficients
of $\|S(z)\|^2/\|S\|_2^2$ on the period torus have absolute values
$\exp(-\pi H(\lambda,\lambda)/2)$, indexed by the period lattice
via the polarization. To check the normalization, take a symplectic
period matrix $X+iY$ and coordinates $z=x+(X+iY)y$. Integrating the
squared theta series against the $k$th character in $x$ leaves the
pairs of indices differing by $k$. Completing the square and
integrating against the $l$th character in $y$ gives the Gaussian
Fourier transform. Its modulus divided by the constant coefficient is
\[
 \exp\!\left[-\tfrac\pi2
 \big(k^tYk+(Xk-l)^tY^{-1}(Xk-l)\big)\right],
\]
as claimed for the period $(X+iY)k-l$. A theta characteristic
changes only the phases of these coefficients, since it translates
the norm on the torus.

On the shell $|v|_0^2=m$ in real dimension $D$, the polynomial
$\prod_{j=1}^{4m}(2m-2\langle v,X\rangle-j)$ vanishes at every
other shell point and is nonzero at $v$. Indeed, the squared
distances are integers between $1$ and $4m$. These evaluation
polynomials are independent, so the shell has at most
$\binom{D+4m}{D}$ points. With $r=e^{-a_*/4}$, summing the terms
of degrees $4m$ in $(1-r)^{-D-1}$ bounds the Gaussian sum.
We apply this with $D=2g$ and take a square root. Every normalized
torsion reading of $S_j^\sigma$ is bounded by $e^{V_\sigma}$, where
\[
 \Gamma_*=-\log(1-e^{-a_*/4}),\qquad
 V_\sigma=\log\|S_j^\sigma\|_2+(g+1/2)\Gamma_* .
\]

For rank $h$ the finite readings before the Weil move are products
of $h$ such readings. The transport takes the vacuum line to the
target vacuum line up to a unitary finite translation. Its scalar
has modulus at most $e^{hV_\sigma}$: the squared norm is the Haar
mean, and the bound on finite readings extends to the adelic quotient
by rational translations and continuity. For the moved unit vacuum
the squared evaluation is a sum of matrix coefficients over rational
vectors with integral finite component. At such a vector the finite
phase is trivial on the trace defining the squared archimedean length,
so this length is an integer, also on differences. The archimedean
coefficient has modulus at most $e^{-a_*|v|_0^2}$. The same shell
count with $D=2gh$ bounds the logarithm of the moved reading by
$hV_\sigma+(gh+1/2)\Gamma_*$.

The mean of this logarithmic majorant is $O_P(gh+1)$. Indeed,
$I$ is projective over $\mathcal O_F$ of rank $[E:F]$. Taking the
direct sum of a number of copies that is a multiple of the class
number makes its Steinitz class, and that of the corresponding sum of
bottom lattices, trivial. The resulting products of unpolarized CM
varieties are isomorphic, since their complex structures are induced.
Thus $h_{\rm F}(A)=[E:F]h_{\rm F}(A_F)$ by additivity. We apply
\eqref{eq:section-slope}. Since $g\le n q_1$, the resulting bound
fits the quadratic allowance in $q_1h+1$ for all $h\ge1$ once
the stage is sufficiently large in terms of $P$.

Let $Y$ be the matrix of algebraic columns in a rational metric $W$,
and let $c$ denote complex conjugation. Then
\[
 \sigma\det(\bar Y^{\,t}WY)
   =\det\!\left(\overline{(c\sigma c)(Y)}^{\,t}W\sigma(Y)\right).
\]
The exterior-power Cauchy--Schwarz inequality bounds this mixed
determinant by the product of two covolumes in the given coordinates.

To average the
scale factors, take a normal coefficient field $K$, enlarge it to
contain the algebraic marked data, and put
$\mu(\eta,\tau)=\log\|D_\tau^\eta\|^2$ for $\eta:K\hookrightarrow\mathbb C$.
For each $\eta$ take the period lattice $\Lambda_\eta$ of the
conjugate polarized fiber in its own Weil coordinates, indexed by
the conjugate CM type. Write $g=\dim A$. In these coordinates the
alternating form of the principal polarization is
$\omega=\pi^{-1}\sum_{j=1}^g dx_j\wedge dy_j$. Its top divided
power integrates to one on a fundamental domain by unimodularity,
so $\operatorname{covol}(\Lambda_\eta)=\pi^g$ at every embedding.
Reindex the coordinates by the transported labels. CM equivariance
makes the derivative of the algebraic eigenparameters diagonal,
because an off-diagonal entry intertwines two distinct characters of
$E$. If $t_{\eta,\tau}$ is its inverse diagonal entry, the primitive
tangent dual to that parameter has squared length
\[
  |t_{\eta,\tau}|^2
     =\pi\,\omega_\eta(D_\tau^\eta,iD_\tau^\eta).
\]
Here $\omega_\eta$ is the pullback of the displayed form to the
algebraic Lie space. Thus the period determinant uses the same
scale as the polarized tangent at this reading, with covolume
factor $\pi^g/\operatorname{covol}(\Lambda_\eta)=1$.
The second embedding for $\eta=\sigma|_K$ is
$\eta'=c\circ\eta\circ(c|_K)$. This operation permutes the embeddings.
Thus the product of the two absolute scale factors at a mark has logarithm
\begin{equation}\label{eq:paired-scales}
 \nu(\eta,\tau)=\tfrac12\bigl(\mu(\eta,\tau)+\mu(\eta',\tau)\bigr),
 \qquad \langle\nu(\cdot,\tau)\rangle_\infty=-\log\Omega_j .
\end{equation}

For the lower bound in Lemma~\ref{lem:chain-height} we also need the
positive norm of the untwisted lift. Write $f_i,\pi_i$ for the adjusted
transport ideles and real generators for $\sigma$ and $c\sigma c$.
These automorphisms agree on the labelled CM field and on roots of
unity. Indeed, complex conjugation commutes with all embeddings of a
CM field into its normal closure. Thus
$(f_1/f_2)\overline{(f_1/f_2)}=\pi_1/\pi_2$, and this ratio is
positive at every real place because the two polarizers induce the
same type. By the Hasse norm theorem for $F/k$ there is $r\in F^\times$
with $r\bar r=\pi_1/\pi_2$. On the rational diagonal, multiplication by
$r$ changes the normalized real coordinates by $\tau(r)/|\tau(r)|$
and the normalized finite coordinates by $u=f_1^{-1}rf_2$ with
$u\bar u=1$. The change preserves the signed characteristic. For
a period $z$ of the second torus the phase discrepancy is evaluated at
$(1-r\bar r)z\bar z/4$. This belongs to the codifferent, since
$(u_0/\pi_2)z\bar z$ does and
$(\pi_2-\pi_1)/(4u_0)$ is integral.

The scalar in the comparison of the two rank-one vacua can be
read from the translated Taylor series. Write
\(\sigma_1=\sigma,\ \sigma_2=c\sigma c\). In each of the two target
Weil data let \(F_i\) be the vector in the finite part giving the
\(\sigma_i\)-image of the source jets for every finite translate,
with the marked axes scaled as above. At an integral translation
the source vacuum transforms by the inverse lattice semicharacter.
Comparing those jets with the jets at translation zero shows that
the target Heisenberg operator, including its semicharacter, fixes
\(F_i\): the full Taylor series determines a vector in the finite
part, and each marked scale is nonzero. The fixed line is the
vacuum line. Thus \(F_i=b_i\vartheta_i\) with \(b_i\ne0\), since the
source vacuum has a nonzero Taylor series. Put
\(\gamma=\sigma_2\sigma_1^{-1}\). Applying \(\gamma\) to the first
target's translated coefficients and using the second target's
identity gives the factor \(b_2/\gamma(b_1)\) from the first vacuum
to the second. The same factor works at every translate and in
every Taylor degree.

The theta functional is consequently carried to the first one up to
a scalar independent of the derivative degree. Indeed, the change
preserves the Heisenberg pairing and bijects the two rational
diagonals. In the finite theta kernel it acts by the unitary
translation $u$. On summing over the compact $U(1)$ classes one may
translate the summation variable, leaving its character value as a
scalar. Thus the two transforms of the untwisted character lift give
the same target lift with the two marked monomials. Write $v_l$ for
the source lift of marginal $l$ in the unscaled level convention,
and $v'_l$ for the common target lift of the same marginal in unit axes.
The finite Weil multipliers cancel in the pairing. Taking absolute
values gives
\[
 |\sigma\langle v_l,v_l\rangle|
   = C_\sigma\,\exp\!\left(\sum_\tau l_\tau\nu(\sigma|_K,\tau)\right)
                     \langle v'_l,v'_l\rangle .
\]
Level scaling adds $\log M$ to each $\nu$ in this formula.
Here $C_\sigma>0$ is the modulus of the comparison scalar, including
the character values. At fixed rank and level it cancels on division
by the zero-degree formula. The positive inner product on the right
is taken in one target. This comparison uses the local
unitary translation even when the two transported period ideals
represent different ideal classes.

\subsection{Local formal groups and marked exponentials}\label{subsec:local-formal-groups}

The estimates at the finite places in the rest of this section rest on
three local facts about the formal groups of the CM abelian schemes at
a prime $p$. We collect them here, before they are used. They concern a
$p$-divisible group with an action of the ring of integers of a
$p$-adic field whose Tate module is free of rank one. The first
computes the differential of a generating character on the primitive
marked tangents, at ramified and unramified primes alike.

\begin{lemma}\label{lem:ramified-cm-character}
Let $C=\mathbf C_p$, let $L/\mathbf Q_p$ have ramification index $e$,
and let $G/\mathcal O_C$ be a $p$-divisible group with
$\mathcal O_L$-action and rank-one $\mathcal O_L$-Tate lattice.
Write $S$ for the set of embeddings that occur in its Lie algebra. For $\tau\in S$
let $D_\tau$ generate the intersection of its $\tau$-line with
$\operatorname{Lie}G$. If $\chi$ generates $T_pG^\vee$ over
$\mathcal O_L$, then
\[
 v_p(d\log\chi(D_\tau))=
 \sum_{n\ge1}\frac{\#\{\sigma\notin S:
             \bar\sigma=\mathrm{Fr}^n\bar\tau\}}{e p^n}.
\]
Here $\bar\tau$ denotes the residue embedding and
$\mathrm{Fr}(x)=x^p$. For a residue embedding $s$, put
$d_s=\#\{\sigma\in S:\bar\sigma=s\}$ and
$\rho_\tau=\sum_{n\ge1}d_{\mathrm{Fr}^n\bar\tau}/(e p^n)$.
Each residue embedding has $e$ lifts, of which exactly $d_s$
are marked. The displayed sum is therefore $1/(p-1)-\rho_\tau$.
\end{lemma}

\begin{proof}
The proof has four steps. We first factor a generator of the kernel
of the specialization map into elements indexed by the embeddings. We use this
factorization to write down the prismatic Dieudonn\'e module of the
dual group. The differential of the character is then expressed, up
to a unit, as the value of a solution of a Frobenius equation, and
the valuation of that value is computed by iterating the equation.

\emph{Step 1: a factorization.}
Put $R=A_{\inf}(\mathcal O_C)$, $A=\mathcal O_L\otimes_{\mathbf Z_p}R$
and $\varphi=1\otimes\varphi_R$. Write $\xi$ for a generator of
$\ker(\theta:R\to\mathcal O_C)$. The factors of $A$ are indexed by
the embeddings of the maximal unramified subfield. Fix a uniformizer
$\pi$ of $L$. For each embedding $\sigma:L\to C$ let $\xi_\sigma$
be the element that has component $\pi-[\sigma(\pi)^\flat]$
in the factor $\bar\sigma$ and component $1$ elsewhere; here we
choose compatible $p$-power roots. The product of these elements
over all embeddings generates $(\xi)$ in $A$
\cite[arXiv version, Lemma~4.4]{AnschutzCM}. Indeed, evaluation
at the distinct uniformizer roots embeds each residue factor of
$A/(\xi)$ into the product of its copies of $\mathcal O_C$, by
division by the monic polynomial. Thus $(\xi)$ is the intersection
of the evaluation kernels. On each factor these kernels are
distinct principal prime ideals, and their intersection is equal
to their product. Put
$P=\prod_{\sigma\notin S}\xi_\sigma$,
$Q=\prod_{\sigma\in S}\xi_\sigma$.

\emph{Step 2: the module of the dual group.}
We use the contravariant prismatic Dieudonn\'e functor over
$\mathcal O_C$, with prism ideal $(\varphi(\xi))$. For a module
$(M,F)$ it identifies the Lie algebra of the dual group with
$M/F^{-1}(\varphi(\xi)M)$, functorially. The module of
$\mathbf Q_p/\mathbf Z_p$ is $(R,\varphi_R)$
\cite[Remark~1.14, Corollary~4.49 and Lemma~4.75]{AnschutzLeBras}.
We take $M=A$ with $F(x)=\varphi(P)\varphi(x)$. The linearized
Frobenius of this module has cokernel killed by $\varphi(\xi)$, and
its Lie quotient is $A/(Q)$. On a residue factor this last ring is
\[
 \mathcal O_C[T]/Q_s(T),\qquad
 Q_s(T)=\prod_{\sigma\in S,\,\bar\sigma=s}(T-\sigma\pi).
\]
Indeed $\xi\in(Q)$, so one may first specialize by $\theta$.
The dual of the group represented by $M$ therefore has Lie type
$S$ and height $[L:\mathbf Q_p]$. Its rational Tate module has
rank one over $L$. An isomorphism of its integral Tate lattice
with that of $G$ identifies the Hodge--Tate subspaces, because in
this multiplicity-one representation each of them is the sum of the
Lie eigenspaces indexed by $S$. The integral classification
\cite[Theorem~5.2.1]{ScholzeWeinstein} now identifies $M$ with
the module of $G^\vee$, using the dual $\mathcal O_L$-action.

\emph{Step 3: the character.}
Let $\ell:\mathcal O_L\to\mathbf Z_p$ be the map that extracts the
coefficient at $\pi^{e-1}$ in the relative power basis and then
applies the unramified trace. It generates the integral dual,
because the power-basis pairing has unit antidiagonal and the
unramified trace is perfect.
We extend $\ell$ over $R$. The morphism dual to $\chi$ is represented
contravariantly by $x\mapsto\ell(bx):M\to R$. The condition that
this map commute with Frobenius is equivalent to
$\varphi(b)=\varphi(P)b$. The integral solutions form a free
rank-one $\mathcal O_L$-module \cite[arXiv version, Lemma~4.7]{AnschutzCM}:
modulo $\pi$, each component of $\varphi(P)$ becomes a unit over the
fraction field of the tilt. Thus
$\chi$ selects a generator. Put $u=\varphi^{-1}(b)$, so that $b=Pu$.

After $\theta$ is applied, $P$ on factor $s$ becomes the product of the
unmarked linear factors. For $s=\bar\tau$ the primitive vector in
$A/(Q)$ is represented by $Q_s(T)/(T-\tau\pi)$, which spans the
eigenline and is monic. Multiplication by $P$ changes it to the
monic quotient of the full uniformizer polynomial by $T-\tau\pi$.
Multiplication by $u$ scales this vector by
$\theta_\tau(u)$, where $\theta_\tau(a\otimes r)=\tau(a)\theta(r)$.
On this factor $\ell$ extracts the leading coefficient. Thus the
map on the two Lie quotients gives $d\log\chi(D_\tau)$ equal to
$\theta_\tau(u)$ up to a unit.

\emph{Step 4: the valuation.}
We iterate the relation $u=\varphi^{-1}(P)\varphi^{-1}(u)$. The valuation of
$\theta_\tau(\varphi^{-n}\xi_\sigma)$ is zero
unless $\bar\sigma=\mathrm{Fr}^n\bar\tau$. In that case the two
terms have distinct valuations $1/e$ and $1/(ep^n)$, so the
valuation is $1/(ep^n)$. It remains to control the terminal
factor $\theta_\tau(\varphi^{-N}u)$. The reduction of $b$ modulo
$\pi$ is nonzero on every residue factor. Indeed, the Frobenius
equation propagates vanishing around the cycle, since each factor
of $\varphi(P)$ reduces to a nonzero element of the tilt, and vanishing
everywhere would make $b/\pi$ another integral solution. The
same holds for $u$. On each factor we write its ramified Witt
expansion as $[x_0]+\pi[x_1]+\cdots$, with $x_0\ne0$. After inverse
Frobenius and evaluation the leading term has valuation
$v^\flat(x_0)/p^N$, which is eventually less than $1/e$ on all the
finitely many factors. All higher terms have valuation at least $1/e$.
The terminal valuation therefore tends to zero. Summing the other
terms proves the formula.
\end{proof}

The lemma determines the polydisc on which the formal exponential
of $G$ has integral coordinates.

\begin{corollary}\label{cor:cm-character-disk}
In any integral smooth parameters at the origin, the formal
exponential of $G$ in the variables $\sum_{\tau\in S}D_\tau z_\tau$
has bounded coefficients on the polydisc of radii $p^{-\rho_\tau}$.
More precisely, every coefficient $a_\nu$ in each parameter
satisfies $|a_\nu|\prod_\tau p^{-\nu_\tau\rho_\tau}\le1$.
Each nonempty marked axis has the stated radius as the largest
one on which all smooth parameters have this bound.
\end{corollary}

\begin{proof}
We first realize the exponential on every strictly smaller closed
polydisc as a section of a division torsor, which gives the
coefficient inequalities. We then show that the bound cannot hold
on a larger radius on any axis.

Assume the marked set is nonempty. Then $G$ is connected on the
special fiber. Indeed, its height is
$[L:\mathbf Q_p]$, and any nonzero étale quotient already has
at least this height by its $L$-action. Let $h$ be the height,
and choose a $\mathbf Z_p$-basis $\chi_1,\ldots,\chi_h$ of the
dual Tate module. Write $\ell_i(z)=d\log\chi_i(\sum D_\tau z_\tau)$.
The preceding lemma bounds the coefficient at $\tau$ in every
$\ell_i$, because an integral multiple by $a\in\mathcal O_L$ multiplies
that coefficient by $\tau(a)$. Hence on any strictly smaller
closed polydisc $B$ the functions $v_i(z)=\exp(\ell_i(z))$ are
analytic and have $|v_i-1|<1$.

Choose $N$ large enough that $y_0(z)=\exp_G(p^Nz)$ is defined
on $B$ by the local logarithm and its inverse. On the rigid generic
fiber of the connected formal group,
$[p^N]$ is a finite étale isogeny. Pulling it back along $y_0$
gives a torsor on $B$ under $G[p^N]$. On the torsor, with
division point $y$, the $h$ functions
\[
                  \chi_i(y)/v_i(z)
\]
take values in $\mu_{p^N}$, since their $p^N$th powers are one.
Cartier duality identifies $G[p^N]_C$ with
$(\mu_{p^N})_C^h$ by these characters. The ratios thus identify
the division torsor with the trivial torsor under this group,
because on translating $y$ they are multiplied by precisely the
corresponding character values. Their common identity selects an
analytic section on all of $B$. Near zero this section is $\exp_G(z)$ by
the local exponential identity, so its smooth parameters have
the prescribed Taylor expansions. They take values in the open
unit ball. The Gauss bound on $B$, followed by passage to the
indicated radii from below, gives the coefficient inequalities.

Suppose now that all smooth parameters had this bound on a larger
radius on one axis. Since their constant terms are zero, they would
map its open disc into
the formal group. Composing with a generating character would
extend $\exp(d\log\chi(D_\tau)z_\tau)$ to that disc. The linear
coefficient given by the lemma and the radius $p^{-1/(p-1)}$
of the ordinary exponential exclude such an extension.
\end{proof}

At an unramified prime the formal group can be written down
explicitly. The next lemma gives its logarithm in coordinates indexed
cyclically by the marks.

\begin{lemma}\label{lem:unramified-cyclic-log}
Let $L/\mathbb Q_p$ be unramified of degree $f$, and let $G$ be
as in Lemma~\ref{lem:ramified-cm-character}, with nonempty marked
set $S$. Index the marks cyclically in Frobenius order. Let $g_i$
be the positive distance from $i-1$ to $i$. In smooth integral
parameters on $G$, with linear terms dual to the prescribed primitive
tangents, its marked logarithm has the following form. Put
$E(i,0)=0$ and $E(i,k)=g_i+\cdots+g_{i-k+1}$ for $k\ge1$.
Up to multiplication of each parameter and its Lie coordinate by
the same unit, the $i$th logarithm is
\[
       L_i(T)=\sum_{k\ge0}p^{-k}T_{i-k}^{\,p^{E(i,k)}} .
\]
In particular, choose any $t_i$ with $v_p(t_i)=\rho_i$. In the
coordinates $T_i=t_iY_i$, $z_i=t_iZ_i$ this gives
\[
 Z_i=Y_i+u_iY_{i-1}^{p^{g_i}}+\Delta_i(Y),
 \qquad u_i\in\mathcal O_{\mathbf C_p}^{\times}.
\]
Each term of $\Delta_i$ is a pure $p$-power with coefficient of
valuation at least $p-1$.
\end{lemma}

\begin{proof}
The proof has four steps. We construct an integral formal group
with the displayed logarithm and show that it is connected of
the correct finite height. We then equip it with the required
action and identify it with the given group. Finally we
compute the valuations of the terms of the logarithm after scaling.

\emph{Step 1: an integral formal group.}
We first construct the formal group over $\mathbb Z_p$ with the
displayed logarithm. Write $q_i=p^{g_i}$. The logarithm satisfies
$L_i(T)=T_i+p^{-1}L_{i-1}(T^{q_i})$, where the power on a tuple
acts coordinatewise. Set $F(X,Y)=L^{-1}(L(X)+L(Y))$.
To prove integrality, observe that
\[
 p(F_i-X_i-Y_i)=
 L_{i-1}\bigl(F(X^{q_i},Y^{q_i})\bigr)-
 L_{i-1}\bigl(F(X,Y)^{q_i}\bigr).
\]
In degree $d\ge2$ only coefficients of $F$ of degrees less than $d$
enter the right side. If these are integral, the two arguments
agree modulo $p$ through degree $d$, by Frobenius over $\mathbb F_p$.
For integral series congruent modulo $p$, raising them to $p^e$
makes their difference divisible by $p^{e+1}$, by the binomial
theorem. Since $E(i,k)\ge k$, each summand of the logarithmic
difference is divisible by $p$ even after division by $p^k$.
This proves the induction. The group identities follow by applying $L$.

\emph{Step 2: multiplication by a power of the prime.}
Put $S_i(T)=T_{i-1}^{q_i}$. Then $L(S(T))=p(L(T)-T)$.
The tuple $L(pT)/p$ is integral with identity linear term, so
$L^{-1}(pT)$ is divisible by $p$. Thus
$[p](T)=F(S(T),L^{-1}(pT))$ reduces to $S(T)$.
Modulo $p$, the coordinates of $[p^n]$ are therefore powers of distinct
variables, with product of exponents $p^{nf}$.
They form a regular sequence. Lifting to $\mathbb Z_p[[T]]$ shows
that the quotient by the coordinates of $[p^n]$ is $p$-torsion-free
and finite free of this rank: one permutes $p$ to the end of the lifted
regular sequence and lifts the special-fiber monomial basis by
completeness. The same argument with target variables adjoined
shows that $[p]$ is finite flat. This gives a connected
$p$-divisible formal group of height $f$.

\emph{Step 3: the action and the comparison.}
Teichm\"uller units $a\in\mathcal O_L$ act by
$T_i\mapsto i(a)T_i$, writing $i$ also for its embedding.
Indeed $i-k$ carried forward by $E(i,k)$ is $i$, so these
diagonal substitutions intertwine $L$ with the same scalings in
the Lie algebra. The Teichm\"uller units span $\mathcal O_L$
over $\mathbb Z_p$. Addition in $F$ and coefficientwise limits of
integer multiples extend the action to $\mathcal O_L$.
The ring laws hold in logarithm coordinates. The Tate lattice has
rank one over $\mathcal O_L$, by its height. Its Lie type is $S$.
Scholze--Weinstein's integral classification identifies this group
over $\mathcal O_{\mathbf C_p}$ with the given $G$: an isomorphism
of the rank-one lattices carries the marked Hodge--Tate subspace
to the other by multiplicity one \cite[Theorem~5.2.1]{ScholzeWeinstein}.
This identification scales each integral marked axis by a unit because the
unramified idempotents split the Lie lattice.

\emph{Step 4: the scaled coordinates.}
Finally $q_i\rho_{i-1}=1+\rho_i$. Iteration shows that the
valuation of term $k\ge1$ after scaling is
\[
 p^{E(i,k)}\rho_{i-k}-\rho_i-k
        =\sum_{j=0}^{k-1}\bigl(p^{E(i,j)}-1\bigr).
\]
This vanishes for $k=1$ and is at least $p-1$ for $k\ge2$.
Unit changes of the primitive tangents preserve the inequalities.
\end{proof}

\subsection{Finite denominators}\label{subsec:finite-denominators}

With the local facts of Section~\ref{subsec:local-formal-groups} in
hand, this subsection bounds the jets at the finite places. We first prove
a denominator that is independent of the stage, and then treat in
turn the unramified primes, the auxiliary prime and the fixed primes.

We normalize valuations by $v_p(p)=1$. For a nonzero level
$u\in\mathcal O_F$ the
variables in the translated jet are $\tau(\bar u)s_\tau Z_{\tau i}$,
where $i$ indexes the copies of the line. The upper estimate uses integral
linear combinations of the finite translates whose displacement is
cleared by $u$ at every place above the rational prime under
consideration. Equivalently, a rational integer prime to $p$ can
clear the remaining displacements.

The next lemma gives a denominator for all such jets that is
independent of the stage.

\begin{lemma}\label{lem:marked-clearer}
Put
\[
 C_F=\prod_{p\mid\operatorname{disc}F}
        p^{\lceil v_p(|\operatorname{disc}F|)/4\rceil}.
\]
At each finite place, every integral polynomial differential operator
on a standard jet has integral value at the origin after all variables
are multiplied by $C_F$. Moreover, $C_F=d\,c$ with $c\mid D_k$.
\end{lemma}

\begin{proof}
We bound the derivatives at the origin of the logarithm of a local
frame: first those of order at least three, then those of order one,
and then the constant Hessian. We then pass to the translates and
end with the divisibility.

Let $f(0)=1$ be the Hermitian representative of a local rigidified
frame, and put $G=\log f$ in characteristic-zero Lie coordinates.
Integral invariant derivatives preserve the formal ring of the smooth
model. The cube identity says that the alternating third difference of
$f$, in multiplicative notation, is an integral formal unit.
We differentiate it logarithmically in the second and third variables
along $D_i,D_j$ and then set these two variables to zero. This gives
$D_iD_jG(z)-D_iD_jG(0)$ in the integral formal ring.
All derivatives of $G$ of order at least three at zero are therefore
integral.

Inversion gives integrality of first derivatives at odd
primes. At a dyadic place the factors of $F$ occur in conjugate pairs.
We choose an integral CM element $a$ with $a\bar a$ a rational integer
and $a-a\bar a$ a unit on the marked component being tested. This can
be done explicitly. For the marked prime $w$ choose $b\in\mathcal O_F$
having order $\operatorname{ord}_{\bar w}(2)$ at $\bar w$ and order
zero at every other dyadic prime. Then $2b/\bar b$ is dyadically
integral and a unit at $w$. We clear its remaining denominators by an
odd integer $t$ and take $a=2tb/\bar b$. The identity $[a]^*\mathscr L\simeq
\mathscr L^{a\bar a}$ gives the first derivative after multiplication
by this unit.

For the constant Hessian $H_{\sigma\tau}$, we apply Rosati adjunction
to the two variables of the rigidified Poincaré biextension. The
ratio of its pullbacks by $(b,1)$ and $(1,\bar b)$ is an integral
unit. Taking a mixed logarithmic derivative gives
\[
  (\sigma(b)-\bar\tau(b))H_{\sigma\tau}\ \text{integral}
                    \qquad(b\in\mathcal O_F).
\]
Within one rank-one factor, $\sigma$ and $\bar\tau$ restrict to
different embeddings of $F$, since the type is induced. Between
independent factors the mixed Hessian is zero. In the embedding
matrix of an integral basis of $F$, we subtract the two corresponding
columns and multiply the difference by $H_{\sigma\tau}$. The new
matrix is integral and its determinant is $H_{\sigma\tau}$ times
the old determinant. Hence
$v_p(H_{\sigma\tau})\ge-\tfrac12v_p(|\operatorname{disc}F|)$.
The two factors of $C_F$ on a second derivative suffice. A derivative
of $e^G$ is the sum, over the partitions of its labelled
differentiations, of products of derivatives of $G$. The coefficients
in this formula are integers, even in residue characteristic two.

We turn to the translates.
For a rational displacement $y$ in a level-$u$ translate, we take a
rational integer $b$ prime to $p$ for which $buy$ belongs to the
period lattice, and pull back the translated section by $b\bar u$.
The commutator with a period $\lambda$ is then integral, by adjunction
against $buy$. The translation is represented by a point of the
theta group of the pullback line. An integral lift at the valuation
ring differs from the normalized lift by a unit, since raising to
the order of the point gives units for both lifts. The pullback is
thus an integral formal factor times the pulled-back frame. The
formal multiplication by $b$ is invertible over the valuation ring.
Leibniz's rule gives the asserted estimate for the original
level-scaled jet, and hence for integral linear combinations.
Finally, $|\operatorname{disc}F|=D_k^2d$ and $d\nmid D_k$, which gives
the claimed divisibility.
\end{proof}

For the estimates that use a chain, let $x$ be its length parameter,
$m$ its number of edges, $k_D$ its source rank and $f=|\Phi|$.
Section~\ref{sec:reduction} gives the selection of these integers.
The long rows, indexed by $\Phi_a$, have $a=xb$ height-one
columns. The rectangular weights $\kappa_i$ are $b$ on
$\Phi_b$ and $o=xb/x_1$ elsewhere. Both $\Phi_a$ and $\Phi_b$
lie over one real embedding, with cyclotomic coordinates $+1$
and $-1$ modulo $q_0$, respectively.

The sharper estimates act on the Schur components of these jets.
At a prime $p\mid q_1$, we fix a bottom mark and a reading $w$
on the normal closure of $F$. Let $\beta_w(r)$ be the fraction of
elements of the $r$th Frobenius coset of inertia at $w$ which take
this mark out of the CM type. The local gain per box is
$G_w=\sum_{r\ge1}\beta_w(r)p^{-r}$. This gain is the same for the stage
marks above the given bottom mark, since the type is induced.
Write $v\mid p$ for the induced prime of $k$, with local degrees
$e_v,f_v$. Averaging $G_w$ over the conjugate readings inducing $v$
gives
\begin{equation}\label{eq:fixed-mean}
 \sum_{r\ge1}\frac{1-e_v^{-1}{\bf1}_{f_v\mid r}}{2p^r}
 =\frac12\left(\frac1{p-1}-\frac1{e_v(p^{f_v}-1)}\right).
\end{equation}
Indeed, the fraction of returns to the bottom real embedding is
$e_v^{-1}{\bf1}_{f_v\mid r}$. At a return the sign is preserved
because $v$ splits in $F$. On the other images, sign changes at the
destination pair the two signs in the average, as in the proof of
Proposition~\ref{prop:lower-coefficient}.

In fact the distinguished mark has $G_w=0$ on a fraction
$2^{1-e_vf_v}$ of the readings over $v$, counted with local degrees.
To see this, we fix a prime of the normal closure of $k$ above $v$
using the distinguished embedding. Its completion contains both
roots of every conjugate of $X^2+\delta$, since every place above
$p\mid q_1$ splits in $F/k$. By the independent sign changes of
Lemma~\ref{lem:individual-height}, its extensions to $F^{\rm nor}$
therefore run through all sign choices with equal weight. Passing
to $(F^{\rm nor})^+$ identifies simultaneous reversal. In the
orbit of the distinguished embedding there are $e_v f_v$ embeddings
of $k$. We label their two lifts by the two primes of $F$ above $v$.
Every element of the decomposition group preserves these labels,
and each embedding in the orbit is reached by a positive Frobenius
power followed by inertia. The gain vanishes exactly when all the
marks in the orbit have the same label. Thus \eqref{eq:fixed-mean}
can be the gain at every reading over $v$ precisely when $e_v f_v=1$.

Away from $q_1d$, one instead follows the CM embeddings under
Frobenius. A power
$p^r$ for which a marked embedding passes to the complementary type
pairs that embedding with the conjugate of its image. On each row of
a Schur diagram the gain is summed over its own such powers. The loss
in replacing a factorial by its linear valuation is determined by
$v_p(n!)=(n-s_p(n))/(p-1)$, where $s_p(n)$ is the sum of the base-$p$
digits of $n$.

We begin with the unramified exits. At a good odd prime we first compute the length of the formal
$p$-kernel, then describe the local frame in scaled variables and the
clipping of the gains that results, and finally treat the returns
joining two long rows, at which a term is lost.

Write $g$ for Frobenius on embeddings at a good odd prime. For
each mark $i$ write $S_i=\{r\ge1:g^ri\notin\Phi\}$ and
$j_r(i)=c g^ri$ for $r\in S_i$, where $c$ is CM conjugation.
The sum $\gamma_i=\sum_{r\in S_i}p^{-r}$ is the gain on that
axis and its Cartier radius has valuation $\rho_i=1/(p-1)-\gamma_i$.

One can compute the length of the formal $p$-kernel before
choosing Cartier coordinates. On a good maximal-order CM model
write $G_v$ for the factor of $A[p^\infty]$ at $v\mid p$,
$f_v=[E_v:\mathbf Q_p]$ at this unramified prime, and $d_v$ for
the number of marks above $v$. The rank-one Betti lattice gives
$G_v$ height $f_v$, and its Lie module has rank $d_v$. On the
geometric special fiber a nonzero étale quotient of $G_v$ has
rational Tate module a nonzero $E_v$-vector space. Its height is
therefore at least $f_v$. If $d_v>0$ this leaves no height for the
positive-dimensional connected part, so $G_v$ is connected. If
$d_v=0$, then $G_v$ is étale. Let $a_i$ be the strictly positive distance
from the preceding mark to $i$ in its Frobenius orbit. Each occupied
orbit has length $f_v$, and its consecutive marked intervals partition
the orbit, including when there is just one mark. Thus in any smooth
parameters $T$ at zero, over the geometric residue field $\kappa$,
\[
 \dim_\kappa\kappa[[T]]/([p]^*T)
       =p^{\sum_{v:d_v>0} f_v}=p^{\sum_{i\in\Phi} a_i}.
\]
Indeed, the quotient is the local algebra at the identity of $A[p]$,
whose length is the rank of its connected part.

In variables scaled to those radii, the local frame of a principal
line has, up to an integral unit, the form
\[
 \exp\!\left(\varkappa
      \sum_i\sum_{r\in S_i} b_{ir} Z_i^{p^r}Z_{j_r(i)}\right),
 \qquad v_p(\varkappa)=1/(p-1)-1,\quad b_{ir}\in O .
\]
In several matrix cells each monomial is summed over the cells.
After clearing a translation locally by $u$, the translated
section in that frame is its level power times an integral series
in the smooth parameters. This follows from the pullback and
integral theta-group action in Lemma~\ref{lem:marked-clearer}.
In particular, the same exponential factors can be used for
every linear combination of allowed translates.

To see the resulting clipping, write $L_i=a{\bf1}_{i\in\Phi_a}$
for the number of long height-one columns at $i$, $C_i$ for the
number of remaining columns and $B_i$ for the number of their boxes.
In the Schur determinant expansion a contraction from $i$ to
$j=j_r(i)$ consumes $p^r$ source occurrences and one target
occurrence. Alternation allows at most one contraction of identical
entries in a target column. The resulting deduction from the
uncoupled factorial estimate is bounded, for this exit, by
\[
 \min(L_i/p^r,L_j+C_j)+C_i/p^r+\min(B_i/p^r,B_j).
\]
Indeed, the first term bounds the pairings from long columns, the
last bounds pairings between the remaining boxes, and the middle
term allows one further source occurrence per remaining column
after division by $p^r$. Subtracting this bound from
$(L_i+B_i)/p^r$ leaves
\[
 (L_i/p^r-L_j-C_j)_+ +(B_i/p^r-B_j)_+-C_i/p^r .
\]
On a chain edge $C_i=\kappa_i+O(x^{O(1)})$ and
$B_i=k_D\kappa_i+O(x^{O(1)})$, with nonnegative offsets.
Only the powers $p^r<x_1$ enter the two desired positive parts. This
gives the long-row and rectangular gains except at a return joining two
long rows, where the missing term is $(a/p^r-o)_+$. We call such a
return a collision.

For such a collision the prime $v$ of $k$ must be inert in $F$,
$r/f_v$ must be odd, and $p^r\equiv-1\bmod q_0$.
Writing $h=f_v\operatorname{ord}_{q_0}(-p^{f_v})$, a collision
occurs exactly when that order is odd, and then its exponents are
the odd multiples of $h$. Equivalently, $h$ is the least common
multiple of $f_v$ and $\operatorname{ord}_{q_0}(-p)$ on a collision.
Indeed, $4\mid q_0$ forces $r$ odd, and then both divisibilities
are necessary and sufficient for an odd $r$ at this inert place.

There are two ranges in which the lost long-row terms can be summed
directly. Put $r_p=\lceil\log_p m\rceil$. If $h>r_p$, the geometric
series for the missing terms over all $m$ edges is at most
$2mfa/p^{r_p+1}\le 2fa/p$. If $p\equiv\pm1\bmod m$, we use the crude
bound $2mfa/p$. Writing $p=mc\pm1$, one bounds the sum of this latter
quantity against $\log p$ over $p<x_1$ by $O(fa(1+\log x_1)^2)$.
Both sums fit in $fa(\log b)^3$ on the scales of
Section~\ref{sec:reduction}.

For a remaining collision one has $h\le r_p$ and
$p\not\equiv\pm1\bmod m$. This case is treated on two summands of a
lattice, which are defined below and estimated in turn. Let $w$ be a
prime of $E_j$ meeting
a long row and let $d_w$ be its residue degree. This degree is the least
common multiple of $2f_v$ and $\operatorname{ord}_{q_1}(p)$,
since an embedding of $E_j$ is determined by its restrictions
to $F$ and to the cyclotomic field. As $m^{22}\mid q_1$ and $m$
is a power of two, $p\not\equiv\pm1\bmod m$ implies $m\mid d_w$.
Also $w\ne\bar w$, since $p^u\equiv-1\bmod m^{22}$ would require
$u$ odd and $p\equiv-1\bmod m^{22}$. The $N_0=d_w/h$ long
rows meeting the pair $w,\bar w$ alternate between its two sides
in steps of length $h$. There are $N_0/2$ of them on each side.

Choose one $w$ from each pair and write $\mathscr W$ for the set
of chosen primes. Let
$T_w$ be the unnormalized split Hecke sum of index $r_p$ and put
\[
 e_w'=a d_w/(2h),\qquad
 Y=\prod_{w\in\mathscr W}p^{e_w'}T_w,\qquad
 z_p=\lceil 2mfa/p\rceil .
\]
Each long row on the chosen side contributes $a$ to $e_w'$.
Let $M_0$ be the lattice of integral forms on the definite source.
On the summand $p^{z_p}M_0$ the scalar covers the losses over the
whole chain, since on each edge their sum is at most
$|\Phi_a|a/(p^h(1-p^{-2h}))\le 2fa/p$.

On $Y^m M_0$ we move one copy of $Y$ through the prefix ending at
each edge and apply its output Hecke sums to the datum of that edge.
At $w$ the spherical Hecke polynomial
for a lift $L$ at $w$ satisfies, on spherical input,
\[
 {\cal H}_{j+1}(T)L=R_j(T)\,L{\cal H}_j(q_w^{(t+1)/2}T),
 \qquad R_j(0)=1,\quad R_j\in O[T],\qquad q_w=p^{d_w}.
\]
This applies to every translate in the support of the chain datum,
since the level and the twist are unramified at $w$. The even residue
degree makes $q_w^{1/2}$ an integer.

Write $O$ for the valuation ring at the chosen reading, $q=q_w$,
$z=\sqrt q$ and $r=r_p$. Let $n_e$ be the rank after $e$ lifts.
At edge $e$ the extra factor is
\[
 R_e(T)=\prod_{\ell=0}^{t}(1-q^\ell z^{n_e}u_e T),
\]
where $u_e$ is the value at a uniformizer of the base change of the
lifting character. At the chosen reading $u_e$ is a unit. For a
prefix $C_j$ of $j\ge1$ lifts, the factor $R_e$ is evaluated at
$z^{n_j-n_{e+1}}T$. Since $n_{e+1}-n_e=t+1$, each resulting
linear factor has its coefficient of $T$ in $q^{n_{j-1}/2}O$.
Write $b_s$ for the coefficient of $T^s$ in the reciprocal of their
product. Then $b_0=1$ and $b_s\in q^{sn_{j-1}/2}O$.

Let $T_{e,i}$ be the unnormalized split Hecke sum of index $i$ at
rank $n_e$. Comparing degree $r$ in the polynomial identity gives
\[
 z^{(n_j-n_0)r}C_jT_{0,r}
 =\sum_{i=0}^r(-1)^{r-i} b_{r-i}
      q^{\binom i2-\binom r2}\,T_{j,i}C_j .
\]
The coefficient of $T_{j,r}C_j$ is one. For $i<r$ we use
$\binom r2-\binom i2\le(r-i)(r-1)$ and
$n_{j-1}\ge n_0=k_D\ge2r$. Each lower coefficient belongs to $qO$.
Thus $p^{d_w(n_j-n_0)r/2}$ clears the triangular expression on
every supported column. Summing over the $m$ prefixes and all
chosen $w$ costs at most
$rf(t+1)m(m+1)/4$ powers of $p$, since $\sum_w d_w\le f$.

In such a Hecke summand we write the neighbour matrix as $k_1 d k_2$
with integral $k_1,k_2$ at $p$ and $d$ diagonal. Each supported
datum belongs to the $O$-span of vacuum translates whose translation
vectors are integral above $p$. The two integral Weil actions
preserve this local module, and their character factors are units
at $p$. Rational equivariance of the
lift moves the diagonal matrix to the output lattice. The Schur
estimate can therefore be applied in the original marked
coordinates, with the diagonal powers counted in the output tableau.
On the chosen side each height-one column of a long row costs at most
one power of $p$. In a taller column at most $r_p$ distinct entries
use a changed coordinate. The supplementary one-power charge for a
changed entry on the opposite side cancels its negative diagonal
exponent. The determinant character has valuation zero, since each
side has the same number of marks, all of light weight on this pair.
The total long-row cost on one edge is $\sum_{w\in\mathscr W}e_w'$.
The prefactor in $Y$ supplies exactly this power of $p$.

There remains the contribution of the taller columns. Write
$o=a/x_1$. Each such column count on the chosen side is at most
$o+H_1$, with $H_1$ polynomial in $x$. If $p<m$, even summing the
$o$-term over all such primes and all edges costs
$O(m^2 f o(\log m)^2)=o(fa)$ in logarithmic units. If $p\ge m$,
then $r_p=h=1$. In this case every mark on the chosen side is a long
row, because
in its Frobenius orbit the fixed bottom mark and the label $1\bmod q_0$
return together every two steps, and the intervening steps have
complementary CM type. On erasing a long source its full contribution
$a/p$ at the first exit exceeds its clipped contribution by $o$,
since $p<x_1$. This pays the $o$-term on that row.

All diagram
offsets and prefix exponents are polynomial in $x$, uniformly in
$p$, so their sum against $\log p$ over $p<x_1$ and all edges is
$O(x^{O(1)}x_1\log x_1)=o(fa)$. This last comparison uses
$\log b\asymp(\log x_1)^6$. Both summands have now been estimated
with the same marked differential. Lemma~\ref{lem:source-index}
calculates the colength of their sum on the terminal trace kernel.

At the auxiliary prime we first describe the formal multiplication on
the ramified block in explicit coordinates. We then show that the two
marks in a coupling are never both long rows and never both in
$\Phi_b$, and we bound the total pair and factorial error over the
chain.

At $p=d$ the different of $F/k$ is tame of degree two at
$(\delta)$. The completions in the tower have absolute
ramification index $e=1$ or $2$, since $d\nmid q_1D_k$.
We describe the formal multiplication on the ramified block.
Write $R=\mathcal O_{\mathbb C_p}$, let $q$ be the image of $\delta$
at $(\delta)$, and choose the marked uniformizer $\pi=\sqrt{-q}$.
Since this prime has degree one and $p\nmid D_k$, the bottom
completion is $L=\mathbb Q_p(\pi)$ and $q/p\in\mathbb Z_p^\times$.
The stage algebra above it is a product of unramified extensions
of $L$. Write it as $L\otimes_{\mathbb Q_p}U$, with $U$ a product
of unramified fields. Its type consists of all lifts of the chosen
embedding of $L$. In a Lubin--Tate coordinate for $L$ one may take
$[\pi](T)=\pi T+T^p$. We tensor this group with the integral stage
lattice over $\mathcal O_L$. The tensor and the physical
$p$-divisible group have the same rank-one stage Tate lattice and
the same marked Hodge--Tate subspace. The integral classification
therefore identifies them over $R$ \cite[Theorem~5.2.1]{ScholzeWeinstein}.

Choose a generator of the stage lattice over the product of local
integer rings and a $\mathbb Z_p$-basis $(b_j)$ of $\mathcal O_U$.
This presents the group as a product of Lubin--Tate groups with
coordinates $T_j$. The matrix $V=(i(b_j))_{i,j}$ of unramified
embeddings has unit determinant by étaleness. For the given
primitive tangent $D_i$, the coordinate $(VT)_i$ has differential
$c_i\in R^\times$ on $D_i$ and zero on the other axes. This follows
by diagonalizing the regular action of $\mathcal O_U$ with $V$.
Choose $\lambda^{p-1}=-\pi$ and radii $r_i$ in the image of the
chosen reading with $c_i r_i/\lambda\equiv1\bmod\pi$.
Such choices exist by the density of the algebraic numbers in
$\mathbb C_p$. In particular, $v_p(r_i)=1/(2(p-1))$.
Put $W=\operatorname{diag}(\lambda/(c_i r_i))V$ and use scaled
coordinates $Y=W(T/\lambda)$. If $Z^{[p]}$ denotes componentwise
$p$th power, multiplication by $\pi$ is exactly
\[
       [\pi](Y)=\pi\bigl(Y+N(Y)\bigr),\qquad
       N(Y)=-W\bigl((W^{-1}Y)^{[p]}\bigr).
\]
Here $N$ is integral and homogeneous of degree $p$. Let $g$ act on
the residue embeddings by $p$-power Frobenius. Modulo $\pi$ the
entries of row $i$ of $W$ are the $p$th powers of those of row
$g^{-1}i$. Hence $N_i(Y)\equiv-Y_{g^{-1}i}^{p}\bmod\pi$.
For every $(p-1)$st root of unity $a$, one also has $N(aY)=aN(Y)$.
On the Lie disc of radii $r_i$, the series $Y(Z)$ has identity
linear term. Its functional equation gives each coefficient of
degree $h>1$ from earlier coefficients of $N(Y(Z))$, by division by
the unit $\pi^{h-1}-1$. In particular, $Y(Z)=Z+O(Z^p)$,
where the remainder has total degree at least $p$.

The congruences $d^2\equiv1\bmod q_0$ and
$d\not\equiv-1\bmod q_0$ imply $d^u\not\equiv-1\bmod q_0$
for every $u$. For the first congruence, multiplication by
$\delta$ modulo $(q_0/2)\mathcal O_k$ is multiplication by $-1$,
so $d\equiv(-1)^n\bmod(q_0/2)$ and $4\mid q_0$.
The two marks in a coupling have cyclotomic labels related by
$z'\equiv-d^u z\bmod q_1$, now including $u=0$. Consequently
they cannot both be long rows or both belong to $\Phi_b$.

In the local pair expansion the coefficient scaling has valuation
$1/(d-1)-1/e$ and the error in its exponent has precision $1/e$.
Using the common exponent scale of valuation $1/(d-1)-1$ gives
the error valuation at least one inside the parentheses, hence
at least $1/(d-1)$ after multiplication by that scale. Its
exponential is integral. The same three minima as in the
unramified estimate now cost, per pair, at most
$2(b+H_1)+k_D o+H_1$, where $H_1=x^{O(1)}$ bounds the diagram
offsets. For a fixed mark and exponent there are at most two
possible partners, since the cyclotomic label is specified and
there are at most two lifts of the residue embedding in its local
factor. With $n_m$ the last upper rank and
$T=1+\lfloor\log_d(2fn_ma)\rfloor$, the total pair and factorial
error over the chain is at most
\[
 mfT(4b+2k_D o+6H_1+n_m^3).
\]
This is $o(fa)$, because $T=O_P(\log b)$, $m=O(\sqrt x)$,
$\log b=x^{o(1)}$, and $o=xb/x_1$. The remaining bound is the
Cartier gain per box, which dominates the clipped gain. It
retains the contribution from the ramified prime over $d$.

It remains to treat the fixed primes and the auxiliary denominator.
We first explain how the denominator in Lemma~\ref{lem:marked-clearer}
enters this estimate. At $p\nmid D_k$, replacing $d$ by $C_F$ is
multiplication by a local unit on each variable. At the split level
primes $p_0,p_1$ and the terminal prime $N$, the integer $C_F$ itself
is a unit.

The rest of this subsection treats the primes $p\mid q_1$. We fix the
radii, and prove that the local frame is integral on the resulting
polydisc, first on the pure blocks and then on the mixed pairs. We
then extend the integrality to the jets of the translated sections
and collect the errors.

At $p\mid q_1$ the distinguished row must be estimated before
taking the mean in \eqref{eq:fixed-mean}. At a reading $w$ its
Cartier radius has valuation $1/(p-1)-G_w$. The exits are counted
on the bottom field even when $p$ ramifies in $k$. Write $o=xb/x_1$
for the small weight. All large weights lie over one bottom mark.
Its prime and the prime of its conjugate are distinct in the split
local CM algebra. We keep
the Cartier radii on the distinguished row and increase the
valuations of the radii on the other rows by a fixed $C_p$.

Corollary~\ref{cor:cm-character-disk} gives the initial polydisc
in every smooth integral chart of the good CM scheme. Regular
functions and changes of smooth basis therefore pull back
integrally on it and on each smaller polydisc.

To identify these radii with the ones in the
column estimate, let $E_{\mathfrak P}$ have ramification index $e$,
and let $d_s$ count the marked embeddings above residue embedding
$s$, numbered in Frobenius order. Inertia is transitive on the
$e$ lifts of each residue embedding. Restricting to the bottom
local field preserves the marked fraction, since each compatible
bottom embedding has $e(E_{\mathfrak P}/F_{\mathfrak p})$ lifts
with the specified residue embedding, and the type is induced.
Thus at this very reading
\[
      \rho_s=\sum_{j\ge1}\frac{d_{s+j}}{e p^j}
            =\frac1{p-1}-G_w(\tau).
\]
For integral smooth parameters $x$ vanishing at zero, we take the
formal point $x(\exp(\sum_\tau t_\tau D_\tau Z_\tau))$, where
$v_p(t_\tau)=\rho_s$ for $\tau$ above $s$. Its coefficients are
integral by the corollary. They give a homomorphism from the
completed smooth local coordinates into
$\mathcal O_{\mathbf C_p}[[Z]]$. In particular, every rigidified
comparison unit regular at the integral origin evaluates to an
integral unit there. This assertion uses formal coefficients on
the indicated radii and requires convergence only on smaller discs.

Group the marked variables by restriction to $F$. Let $U$ be the
Hermitian representative of an integral local basis of $\mathscr L$
rigidified to be one at zero, pulled back to these Lie variables. Write
\[
 B(X,Y)=\frac{U(X+Y)}{U(X)U(Y)},\qquad
 C(X,Y,Z)=\frac{B(X+Y,Z)}{B(X,Z)B(Y,Z)}.
\]
The rigidified theorem of the cube identifies its cube defect $C$
with an integral unit in smooth parameters. For $a\in\mathcal O_F$,
the equality $a^\vee\lambda_{\mathscr L}=\lambda_{\mathscr L}\bar a$
identifies the pullbacks of the Poincaré biextension by $(a,1)$ and
$(1,\bar a)$. In the specified Appell--Humbert frame the cross
Hermitian terms and the polar semicharacters agree, so the
identification has constant-one lift. Consequently the ratio
$B(aX,Y)/B(X,\bar aY)$ of the two integral bases is an integral
unit in smooth parameters. We pull both unit identities back along
the integral formal point just constructed, before shrinking any
coordinate.

Each pure block is integral on its full initial polydisc. To prove
this, for its
prime in $F$ we choose a half of the primes above $p$ containing that
prime and one from each other conjugate pair. There exists
$a\in\mathcal O_F$ with $a\bar a=M=h^2p^2$, $p\nmid h$, and
$a\equiv1\bmod p$ at the chosen half. Indeed, by weak approximation
choose $b\in F^\times$ within $p^2\mathcal O_{F_v}$ of $p^{-1}$
on the half and of $1$ on its conjugate. Then $p b/\bar b$ has
the prescribed residues on the half and is integral above $p$.
We clear its other denominators by an integer $h\equiv1\bmod p$.
The multiplier identity for $\mathscr L$ at the beginning of this
section identifies $[a]^*\mathscr L$ with $\mathscr L^M$ by the
identity in the Hermitian frame. Over the good DVR any vertical
divisor of this map is a multiple of the special fiber. Its
restriction to zero has order zero by rigidification, so the map
and its inverse are integral. Thus $Q(Z)=U(aZ)/U(Z)^M$ is an
integral unit on the initial polydisc. On the given block we compare
the terms of degree $\nu\ne0$ in $U(aZ)=Q(Z)U(Z)^M$. The multiplier of
the new coefficient is $\prod_i i(a)^{\nu_i}-M$, where $i$ ranges over
the marks. This multiplier is a unit, and all other terms involve coefficients of
smaller total degree. Induction proves the assertion, also at two.
This step uses the norm-form characteristic in the integral line
identity.

Here is the formal implication. Repeated use of the definition of
$C$ expresses $U(\sum X_i)$, up to an integral unit, as the product of
the pure restrictions $U(X_i)$ and the pair restrictions $B(X_i,X_j)$.
On a pair, write $B$ uniquely as the locally finite product of series
$H_\rho(X^IY^J)$ on primitive mixed multi-indices
$\rho=(I,J)$. Removing the first unmatched monomial by total degree
constructs the factors without division. Uniqueness shows that
extraction commutes with products and scalar substitutions on the two
blocks. Put $R=|I|$ and $S=|J|$.

For $R\ne S$ we iterate the cube identity in the first argument of $B$
and then in its second. Both $B(pX,Y)$ and $B(X,pY)$ equal
$B(X,Y)^p$ times an integral unit. Their quotient shows that
$H_\rho(p^R T)/H_\rho(p^S T)$ is integral with constant term one.
For $R>S$ put $K(T)=H_\rho(p^S T)$.
In degree $n>0$ the equation for $K(p^{R-S}T)/K(T)$ determines
the coefficient of $K$ from earlier ones by division by
$p^{(R-S)n}-1$, a unit. The case $S>R$ is treated by inverting the
quotient.
Thus the loss per ray degree is at most $\min(R,S)$.

For $R=S$, the two distinct bottom marks restrict to distinct
embeddings of $k$, since the stage type is induced from the fixed
bottom type. We subtract the corresponding rows of the embedding
matrix of an integral basis of $k$. Its determinant has valuation
$v_p(D_k)/2$, so expansion along the difference row gives a basis
element with images $\alpha,\beta$ such that
$v_p(\Delta)\le v_p(D_k)/2$, where $\Delta=\alpha-\beta$ and
$v_p(p)=1$. This element is self-adjoint. Adjunction gives the
integrality of $H_\rho(\alpha^R T)/H_\rho(\beta^R T)$.
The cube at $(\beta X,\Delta X,Y)$ gives the same quotient
divided by $H_\rho(\Delta^R T)$, again an integral unit.
Consequently $H_\rho(\Delta^R T)$ is integral for every $R=S$.
Every mixed pair has a light block, since all distinguished marks
restrict to one place of $k$. A monomial on the ray with exponent
$n$ has light degree at least $n\min(R,S)$. Thus the choice
\[
 C_p=\max\{1,\tfrac12 v_p(D_k)\}
\]
pays both losses, including at $p=2$. Interactions within the
distinguished block were treated by the pure restriction.

We now pass to the translated sections.
Write $r_i$ for the resulting coordinate scales. For any permitted
displacement we choose a rational representative $\gamma$ with
$m\gamma$ in the period lattice and $p\nmid m$. Such a representative
exists by approximation modulo the open stabilizer of the finite
vector, with the representative integral in the period lattice at
all places over $p$. Denote the jet of the translated section by
$J_\gamma$. The cubical isomorphism for multiplication by $m$,
pulled back along the integral disk and translated by $\gamma$,
gives
\[
 J_\gamma(mrZ)= U(rZ)^{m^2} H_\gamma(Z),\qquad
 H_\gamma\in\mathcal O_{\mathbb C_p}[[Z]] .
\]
Indeed, multiplication by $m$ takes the translated point $mrZ+\gamma$
to the same point as multiplication by $m^2$ on the origin disk.
Comparing the two local bases there gives the displayed identity
first to the $m^2$th power, up to an integral unit; the section in
the translated basis is an integral series. The translating torsion
point and the root of the unit constant can be taken over an
extension depending on $\gamma$. The normalized unit series has an
integral $m^2$th root by coefficient induction, since $p\nmid m$.
Equality of the two powers leaves a constant root of unity, also
integral, by factorization in the power series domain.

If the vacuum is a scalar multiple of this section,
its integral reading at a unit reading of the section puts the
scalar in $R$. Substitution of $Z/m$ therefore gives integrality
of $J_\gamma(rZ)$, even when the section vanishes at the centre
of the translate. The finite Heisenberg phase is a unit, and the
higher-rank jet is a product over independent matrix coordinates.
These comparisons use the signed uniformization of this section
and the primitive differential fixed in Lemma~\ref{lem:individual-height}.
In passing to the integral lattice of standard data of level one,
the primitive global vacuum has the same span of translates,
because the ratio of two integral normalizations and its inverse are
integral, as one sees by evaluating each at a unit reading of the other.
The level factor on each marked differential is a unit, since
$p\nmid M$ and both $\pi,\bar\pi$ are integral with product $M$.

If the frame after rescaling by $c_i$ is integral with
$v_p(c_i)=1/(p-1)-\gamma_i+C_i$, then Legendre's formula gives
\[
 v_p\bigl(\partial^\nu U(0)\bigr)\ge
 \sum_i\nu_i(\gamma_i-C_i)-\sum_i s_p(\nu_i)/(p-1),
\]
where $s_p$ is the base-$p$ digit sum. This follows by multiplying
the coefficient of $Z^\nu$ by $\prod_i\nu_i!$. The light-degree
debit therefore persists under products and integral sums with the
same degree bounds. We apply it after the separate projection
denominators to each term of the translated Schur column.

At mark $i$ of edge $j<m$ the diagram has
$a{\bf1}_{i\in\Phi_a}+B_{ji}$ boxes, with
$k_D\kappa_i\le B_{ji}\le k_D\kappa_i+x^{60}$.
Every mark off the distinguished row has $\kappa_i=o$.
The added radius therefore costs at most $C_pmf(k_Do+x^{60})$
along a column of the composite. Let $H$ be the largest total
number of boxes on one edge, and $n_m$ the last rank. In the
factorial estimate each base-$p$ digit sum divided by $p-1$ is
at most $1+\log_p\max(1,H)$, and at most $fn_m^3$ such sums
occur per edge. Thus one may take the following error, uniformly
in the reading and in every permitted translate and twist:
\begin{equation}\label{eq:fixed-column-error}
 E_p=mf\bigl[C_p(k_Do+x^{60})+
                  n_m^3(1+\log_p\max(1,H))\bigr].
\end{equation}
Here $H\le f(a+k_Db+x^{60})$. After division by $fmb/k_D$,
the term from $o=xb/x_1$ is $C_p k_D^2 x/x_1$.
It tends to zero since $k_D=O(x^5)$ and $x_1\ge x^{10^6}$.
The other terms tend to zero on the same scale since $n_m$ and
$f$ are polynomial in $x$ and $b$ dominates every power of $x$.
Consequently $\sum_{p\mid q_1}E_p\log p=o(fmb/k_D)$ on the
selected family, whose prime support is fixed.

The distinguished row supplies at least $m(aA+k_D bB)G_w$,
where $A=|\Phi_a|$ and $B=|\Phi_b|$. Each clipped summand is
bounded by $y/p^r$ on its exit, and only the long columns and
the rectangular columns on $\Phi_b$ can contribute. Their exit
fractions at $w$ are those of the distinguished mark. The
valuation of each column thus covers the predicted gain at $w$
less $E_p$. This estimate also applies at a base-ramified prime
of bounded ramification index in the tower.

Finally, every occurrence of the crude denominator in the auxiliary
periods for the regular twists has allowance $d q_1 D_k$ per
marked derivative. Lemma~\ref{lem:marked-clearer} fits that
integer by divisibility.

\subsection{An integer controlling the odd classes}

In this subsection we define certain modules of odd cocycles of the
stage field and bound their lengths, for all primes $\ell$ and all twists
in a given range at once, by the valuations of a single integer of
controlled size.

Write $E^+$ for the maximal totally real subfield of $E$. For $e>0$
let $\mathcal S^-_{\ell,e,\nu}(E,O)$ consist of the continuous
cocycles $z$ of $G_E$ with coefficients in $O/\ell^\nu O(-e)$ which are
unramified outside $\ell$, are zero on the cyclotomic kernels in the
decomposition groups over $\ell$, and satisfy $z(cgc)=-z(g)$
for complex conjugation $c$. For $e=0$
we use instead all everywhere unramified homomorphisms. At two it matters
that we use cocycles, before passing to cohomology.

\begin{proposition}\label{prop:odd-length}
There is $C=C(k)$ such that for each parameter $P$, stage $j$ and
integer $t'\ge0$ there is an integer $X\ge1$ satisfying
\begin{equation}\label{eq:odd-input}
 \log X\le(q_1(j)d+t'+3)^C,\qquad
 \operatorname{length}_O\mathcal S^-_{\ell,e,\nu}(E,O)\le v_O(X)
       \quad(0\le e<t',\ \nu\ge0).
\end{equation}
The second inequality holds for each $\ell$ and all sufficiently
large rings of integers $O$ in the directed system of finite
$\ell$-adic coefficient fields, uniformly in $e$ and $\nu$ once
$O$ is chosen. Here $v_O$ is the valuation of $O$ for which a
uniformizer has valuation one.
\end{proposition}

\begin{proof}
The case $e=0$ is class field theory. For $e>0$ the proof has the
following stages. We restrict the cocycles to a layer of the cyclotomic
tower over $E$, where they become class-group characters on which Galois
acts through an odd character. The theorem of Dasgupta and Kakde at odd
$\ell$, and that of Dasgupta, Kakde, Silliman and Wang at $\ell=2$, show
that a smoothed Stickelberger element controls these characters. A
congruence of Deligne and Ribet then replaces the evaluation of this
element by a special value at $-e$, whose valuation is bounded by that
of an explicit integer $Y_e$. Finally we pass from annihilation to a bound for the length, and
we estimate the size of the resulting integer.

\emph{Step 1: restriction to a cyclotomic layer.}
For $e=0$, class field theory bounds the length by $v_O(h_E)$,
where $h_E$ is the class number. For $e>0$ put $H_b=E(\mu_{\ell^b})$
and let $G_{H_b}$ be its absolute Galois group inside $G_E$.
For $b\ge\nu$ the cyclotomic action on the coefficients is trivial
on $G_{H_b}$, so the restriction of a cocycle $z$ is a homomorphism.
At $w\mid\ell$ the compact groups $D_w\cap G_{H_b}$ decrease to
$D_w\cap\ker\chi_{\rm cyc}$, on which $z$ vanishes. Since the zero set of
$z$ is open and closed, compactness makes $z$ zero on
$D_w\cap G_{H_b}$ for all sufficiently large $b$. One can choose
this depth simultaneously for all $w\mid\ell$ and any finite list
of cocycles. The restriction is thus a character of
$\operatorname{Cl}(\mathcal O_{H_b}[1/\ell])$.
If $\epsilon$ is the quadratic
character of $E/E^+$ and $\chi_{\rm cyc}$ the cyclotomic character,
write $\psi_e=\chi_{\rm cyc}^{-e}\epsilon^{e+1}$ at coefficient precision.
For the restricted character $\phi$, equivariance means
$\phi(gxg^{-1})=\psi_e(g)\phi(x)$. Indeed, on $G_E$ this is
the coefficient action on a restricted cocycle, and on complex
conjugation it is the prescribed oddness, since $\psi_e(c)=-1$.
Thus the pullback action $T_g\phi(x)=\phi(g^{-1}xg)$ has
eigencharacter $\psi_e^{-1}=\chi_{\rm cyc}^{e}\epsilon^{e+1}$.

We shall use that $E/E^+$ is unramified at every finite prime.
Indeed $15\mid q_1$, and for a primitive fifteenth root $z$ the
difference $z-\bar z$ is a unit since $\Phi_{15}(1)=1$. A nontrivial
inertia element in $E/E^+$ would act by conjugation, and would make that
difference zero in the residue field. Taking the compositum with
$E^+(\mu_{\ell^b})$ gives an abelian extension of $E^+$ unramified
at finite places away from $\ell$.

\emph{Step 2: the class-group theorem at odd $\ell$.}
At odd $\ell$, take $S$ to be the infinite places and the places
above $\ell$ in $E^+$, and $T=\{\mathfrak q\}$, with the smoothing
prime chosen below. Thus $S$ contains every ramified place, and the
roots of unity congruent to $1$ at $T$ are trivial by the residue
characteristic bound below. We apply the strong Brumer--Stark theorem of
Dasgupta and Kakde,
Theorem~\ref{thm:lit-dk}, with totally real field $E^+$ and abelian
CM extension $H_b$, on the Pontryagin dual of the
smoothed ray class group in the minus part. The smoothed
Stickelberger element, with the involution for the dual, lies in
the zeroth Fitting ideal.

We now pass from this ideal to
twisted characters. The group $\operatorname{Gal}(H_b/E)$ is cyclic,
as it is a subgroup of $(\mathbb Z/\ell^b)^\times$ for odd $\ell$.
Let $g$ lift a generator of order $m$, let $T_g$ act on characters by
$T_g\phi(x)=\phi(g^{-1}xg)$, and put $a=\chi_{\rm cyc}(g)^e$.
After fixing $b$ and $\mathfrak q$, choose $B\ge\nu$ so that
$\ell^B$ kills the $\ell$-primary smoothed class group. Via
$x\mapsto x/\ell^B\bmod\mathbb Z_\ell$, the characters of this group with values
in $\mathbb Z/\ell^B$ realize its full $\ell$-primary Pontryagin
dual. Let $V$ be the minus part of this dual tensored with $O$.
Then $T_g^m=1$. Coefficients at depth $\nu$ embed at depth $B$ by
multiplication by $\ell^{B-\nu}$. Pullback
along the map from the smoothed class group to the localized class
group embeds the twisted layer characters in $\ker(T_g-a\mid V)$.

On the finite-length module $V$ the kernel and cokernel of $T_g-a$
have equal length. The cokernel is presented by evaluating the
$O[X]$-relations for $V$ at $X=a$. In particular any polynomial
in the zeroth Fitting ideal of this presentation before evaluation
gives an upper bound $v_O(\Theta(a))$ for this length after evaluation.
The finite group ring specifies the smoothed polynomial only modulo
$X^m-1$. Fitting ideals commute with base change, so one can use a
lift $\Theta$ in the polynomial Fitting ideal. Since
$a^m\equiv1\bmod\ell^b$, all such lifts give the same value modulo
$\ell^b$. We choose $b$ larger than the valuation of the integer
below, so that this precision determines the bound.

\emph{Step 3: the class-group theorem at $\ell=2$.}
At $\ell=2$ some layers require no class-group estimate. Suppose that
one completion $E_w$ at $w\mid2$ contains $\mu_{2^b}$. Every
dyadic prime of $E^+$ splits in $E$. Indeed, $E$ contains
$\mu_7$, inertia acts trivially on it, and a dyadic Frobenius
acts by a power of $2$ modulo $7$, whereas conjugation acts by
$-1$. Thus the prime below $w$ splits completely in $H_b/E^+$.
Every odd character of this layer has Euler factor $1-1$ upon
depletion at that prime. All odd readings of the smoothed element
therefore vanish. The minus group ring is free over $\mathbb Z_2$,
with a basis indexed by the pairs $\{g,cg\}$ for conjugation $c$.
Its odd characters separate points after extending scalars, so the
smoothed element itself is zero in this ring. In particular it
annihilates the required minus characters, including at every depth
for which $2^b\mid q_1$.

For the remaining dyadic layers we verify the hypotheses of the Fitting
ideal theorem at two. Take $\Sigma$ to consist of the infinite and dyadic
places of $E^+$, and $\Sigma'=\{\mathfrak q\}$ for an admissible
smoothing prime. Its sign label is a unit and the depleted quadratic
symbol vanishes at primes over $2$, so the sets are disjoint even
at depth zero. Their union contains the infinite and ramified places
(A1), and $\Sigma$ is nonempty (A3). All finite ramification is
dyadic, so $\Sigma$ contains every ramified place above $2$ (A4)
and there are no other finite ramified places to put in $\Sigma'$
(A5). For (A2) choose the residue characteristic
$r>[E^+:\mathbb Q]+1$ away from $2$. A nontrivial torsion unit
congruent to $1$ above $\mathfrak q$ would give a primitive $r$th
root locally, forcing absolute ramification index at least $r-1$.
The extension of $E^+$ is unramified there, so this index is at
most $[E^+:\mathbb Q]$. This argument allows every residue
degree, with smoothing factor $1-N\mathfrak q\,[\mathfrak q]^{-1}$.
At odd $\ell$ the same sign-label test gives
$\mathfrak q\nmid\ell$ at every depth. These sets therefore satisfy
conditions (A1)--(A5)
of Theorem~\ref{thm:lit-dksw-fitting} with $p=2$. Since $\Sigma'$ contains
no infinite place, its factor $2^t$ is $1$. The theorem identifies the
zeroth Fitting
ideal of the minus Ritter--Weiss module with the ideal generated by
the smoothed element.

Here the localized minus class group is a quotient of a submodule of
this minus Ritter--Weiss module. To check the injection before forgetting the ray
condition, we write the augmentation sequence for the permutation module
$Y$ on the places of $H_b$ over $\Sigma$ as
$0\to X_\Sigma\to Y\to\mathbb Z\to0$. On restriction to the group
generated by conjugation, $Y$ is a sum of free and trivial
permutation modules. The two-periodic resolution of the sign module
gives vanishing of $\operatorname{Tor}_1$ for both summands. On
$\operatorname{Tor}_2$, the augmentation is surjective, using a
conjugation-fixed place over an infinite place. Hence
$\operatorname{Tor}_1(X_\Sigma,\mathbb Z_-)=0$ over this group.
Taking minus coinvariants preserves the required injection in the
class sequence. After the flat base change to $\mathbb Z_2$ and
forgetting the ray condition, the Stickelberger element annihilates
the minus class group of $\mathcal O_{H_b}[1/2]$.

\emph{Step 4: the Stickelberger element as a polynomial.}
In both applications the Artin label of an unramified ideal away
from $\ell$ is its norm modulo $\ell^b$ together with its split
or inert sign. If $\theta(h)$ denotes the corresponding smoothed
partial zeta value, the word on ideal classes is
$\sum_h\theta(h)h^{-1}$. Precomposing a character with this action
gives the dyadic inverse-label test. On the odd Pontryagin dual the
involution in the Fitting theorem gives $\sum_h\theta(h)h$.
Writing each label as $g^i$ or $cg^i$, its image in the minus ring
has coefficient $\theta(g^i)-\theta(cg^i)$ at $g^i$, exactly the
polynomial used above. Thus the class-group input follows from the
cited theorems at every admissible prime, independently of a
comparison of two integral presentations of a Ritter--Weiss module.

\emph{Step 5: from weight one to weight $e+1$.}
For clarity, let $\Delta_{\mathfrak q}(1-a,h)$ denote the special
value with smoothing factor $1-(N\mathfrak q)^a[\mathfrak q]^{-1}$
and strict ray-class test function $h$. If $u$ represents the
cyclotomic norm modulo $\ell^b$, the two-weight congruence is
\[
 \Delta_{\mathfrak q}(-e,h)
     \equiv\Delta_{\mathfrak q}(0,hu^e)\pmod{\ell^r},
                    \qquad r\le b .
\]
Indeed, the two test functions $\ell^{-r}h$ at weight $e+1$ and
$-\ell^{-r}hu^e$ at weight $1$ satisfy the integral moment condition
of Deligne--Ribet \cite[Theorem~(0.4)]{DeligneRibet}, since
$u(\mathfrak a)\equiv N\mathfrak a\bmod\ell^b$. This replacement
works at two without applying an idempotent with denominator two.
The value at $-e$ uses the parity-compatible character
$\epsilon^{e+1}$, and is nonzero by the functional equation.

We choose two primes $\mathfrak a_i$ of $E^+$ of distinct residue
characteristics away from the absolute discriminant, and put
\[
 Y_e=\left|L_{E^+}(-e,\epsilon^{e+1})
             \prod_{i=1}^2\bigl((N\mathfrak a_i)^{2(e+1)}-1\bigr)
      \right|.
\]
This is a positive integer. Indeed, the special value is rational, and at
each $\ell$ one may use Deligne--Ribet integrality with a prime
$\mathfrak a_i\nmid\ell$. The smoothing factor of this prime,
$1-\epsilon^{e+1}(\mathfrak a_i)(N\mathfrak a_i)^{e+1}$, divides the
corresponding rational factor above. The Euler factors omitted at
$\ell$ are $\ell$-adic units because $e>0$. The relative
discriminant contributes no further factors on this tower.

\emph{Step 6: the smoothing prime.}
The smoothing prime for the class theorem may be required to have
large residue characteristic. For the same $i$, take a prime of $E$
over $\mathfrak a_i$, of norm $u$. Its relative residue degree is at
most two. Thus $\mu=v_\ell(1-u^{e+1})$ is at most
$v_\ell((N\mathfrak a_i)^{2(e+1)}-1)$. By Chebotarev's theorem there is a
degree-one prime $\mathfrak q$ of $E^+$ splitting in $E$, of
arbitrarily large residue characteristic, with
$N\mathfrak q\equiv u\bmod\ell^{\mu+1}$; for this prescription we use
the Frobenius of the
prime of $E$ in $E(\mu_{\ell^{\mu+1}})/E$.
The smoothing factor of $\mathfrak q$ at $-e$ has valuation exactly $\mu$. In the
Stickelberger sum the inverse Artin symbol acts on the argument
of the class character. Equivalently, the involuted element on the
dual has direct Artin symbols, acting by pullback. Both evaluations
therefore use the pullback eigencharacter $\psi_e^{-1}$,
the weight on the right of the two-weight congruence. The evaluated
sum at zero therefore has valuation at most $v_\ell(Y_e)$ as soon
as $b>v_\ell(Y_e)$. For the dyadic annihilation assertion take also
$b\ge\nu$ and apply the congruence at the coefficient precision.

\emph{Step 7: from annihilation to length.}
A cocycle in the kernel of restriction to the infinite cyclotomic
kernel factors through an abelian cyclotomic group. Conjugation fixes
its argument and negates its value, so this restriction kernel is
killed by two. Thus $2Y_e$ annihilates the dyadic cocycles. To obtain
a length bound, we take generators of the maximal pro-$2$ Galois group
unramified outside $2$. Kummer theory and the $2$-unit sequence give
a generating set of size
\[
 g_2=[E:\mathbb Q]/2+\#\{v\mid2\}
          +\dim_{\mathbb F_2}\operatorname{Cl}(\mathcal O_E[1/2])[2].
\]
Evaluation at these generators injects the module into $g_2$ copies
of $(O/2^\nu O)[2Y_e]$. Indeed, a cocycle and its cyclotomic action
give a homomorphism to a finite semidirect $2$-group. This bounds the
length by $g_2v_O(2Y_e)$. At odd primes the restriction kernel is
zero. Any finite list of cocycles restricts at a common depth as
above, where its span has length at most $v_O(Y_e)$. This bounds
the length of the whole module.

\emph{Step 8: the size of the integer.}
The functional equation bounds the logarithm of the absolute value of
each nonzero special value
by $O(([E:\mathbb Q]+t'+\log|\operatorname{disc}E|+2)^3)$, using
the factorials at $1+e$. For $\mathfrak a_1,\mathfrak a_2$ take
primes above distinct rational primes of size
$O(|\operatorname{disc}E|+2)$ larger than $|\operatorname{disc}E|$,
using Bertrand's postulate twice. Only these two norms enter $Y_e$.
The class number bound and the tower
discriminant formula bound $g_2$, $\log h_E$ and
$\log|\operatorname{disc}E|$ polynomially in $q_1(j)d$. Hence the integer
$h_E\prod_{0<e<t'}(2Y_e)^{\max(1,g_2)}$ has the required
logarithmic size, and works simultaneously at all coefficient depths.
\end{proof}

\subsection{A coefficient realizing the finite bound}

Let $D$ be one of the data at a sufficiently large integer $x$
selected in Section~\ref{sec:reduction}. The chain has $m$ edges
and source rank $k_D$. At each marked place $\tau$ the weight
$\kappa_\tau$ is either $b$ or $o=xb/x_1$. We abbreviate the two level
primes to $p_0,p_1$ and put $M=p_0p_1$. We denote by $\pi\in\mathcal O_F$ the lower level
element with $\pi\bar\pi=M$; its ideal $(\pi)$ is the half-level modulus. We write
\[
 D_\pi=\det(d[\pi]\mid\operatorname{Lie} A)=\prod_{\tau\in\Phi}\tau(\pi).
\]
In this notation the upper level is $\bar\pi$, the lower pullback is
$[\pi]$, and the scaled axes in both kernels are $\tau(\pi)s_\tau$.
We write $f=|\Phi|$, $a_D=xb$, $U_D=f a_D(\log b)^3$. For
$\kappa_\tau\le l_\tau\le\kappa_\tau+x^{42}$ we form the coefficients
\[
 C_{\alpha,y}=c_j^{12}\,
       \frac{\prod_\tau l_\tau!}{\prod_{\tau,i}\alpha_{\tau i}!}
       \prod_{\tau}(\tau(\pi)s_\tau)^{l_\tau} K_\alpha(y),
       \qquad \sum_{i=1}^{12}\alpha_{\tau i}=l_\tau .
\]
Here $K_\alpha(y)$ is the modular theta kernel on the indicator of
the class $y$ for the half-level and the monomial of index $\alpha$,
evaluated at the identity. Equivalently, the row functional on the
ordinary Taylor series of the corresponding section is
$\prod_\tau l_\tau!\,[Z^\alpha]$. Keeping the row factorial outside
the coefficient lets the allocation among the twelve copies vary.

The following proposition divides these coefficients by a suitable
scalar and shows that, at every reading, at least one of the quotients
is no smaller than a prescribed bound. The archimedean and finite
tables of bounds together stay within the finite prime sum, up to an
explicit error term.

\begin{proposition}\label{prop:lower-coefficient}
For each such marginal $l$ there exist a number field
$K\subset\mathbb C$, a scalar $t\in K^\times$, and real tables
$A_\sigma,h_w$ on the complex embeddings and finite places of $K$,
such that $|\sigma(t)|\le e^{A_\sigma}$ and, for every finite set
$T$ of rational primes,
\begin{equation}\label{eq:lower-budget}
 2\langle A\rangle_\infty+2\sum_{p\in T}\langle h\rangle_p\log p
 \le \sum_{\tau\in\Phi}s_{\rm fin}(\kappa_\tau,\tau)
                  +\frac{2U_D}{mk_D\log b}.
\end{equation}
Moreover, for every modulus with ideal $(\pi)$ and every reading above $w\mid p$
there are $y,\alpha$ with $|C_{\alpha,y}/t|_w\ge p^{-h_w}$.
Here $s_{\rm fin}$ is the prime sum in Section~\ref{sec:reduction}.
\end{proposition}

\begin{proof}
The proof is long and proceeds in six
steps. We first identify the joint image of the row functionals on the
indicator sections, which accounts for the denominator. We then state
a bound for the least valuation in this image at each reading, together
with a bound for the total error, and prove both by two local tests, a
character test and a cross-term test of the Poincaré line, followed by
a comparison prime by prime. Finally, we choose the scalar and the
tables, and verify the budget inequality of the proposition.

At a finite reading, let $\mathcal P_l$ be the joint image of the
row functionals on the twelvefold power-one formal section module.
In smooth parameters this module consists of the product of twelve
local theta frames times the integral formal functions, truncated in
the degrees under consideration. The joint image on the indicator
sections is $D_\pi^{-12}\mathcal P_l$. We explain first the denominator
and then the valuation of this module.

\emph{Step 1: the image on the indicator sections.}
We write $K=A[\pi]$, $Y=A[\bar\pi]$ and $w=[\pi]^* S_j$. We verify
the normalization of the original indicators on one copy. On the
generic fiber they sum to $w$: the residue indicators partition the
integral box, whose Schrödinger operator fixes the vacuum. A period
shift by $\pi\lambda$, $\lambda\in I$, preserves every residue
class and has the prescribed signed multiplier. Thus their
pullbacks are sections of $\mathscr L^M$. Each original indicator
$I_t$ is an eigenvector for the deck action of $Y$. In detail, for
$h\in Y$ we put $z=-\alpha^{-1}\pi h$ in the finite coordinates,
and we let $S$ be the set of places of $(\pi)$ and $z_0$ the part of $z$
away from $S\cup\bar S$. If $x_t$ is an integral lift of $t$, then the
eigenvalue is
\[
 \chi(\bar\pi h)^{-1}\operatorname{semichar}(z_0)^{-1}
 \psi_0\!\left(\tfrac12\bar z(2x_t+z)_S\right).
\]
Here $\chi$ is the lattice semicharacter and $\psi_0$ the finite
additive character in the Schrödinger action. The first factor
is the deck correction in $[\bar\pi]^*\mathscr L$ and the second
is the action of the integral complementary shift on the vacuum.
On $S$ the translation preserves $t$, and changing $x_t$ by
$\pi u$ changes the argument by an integral element, since
$\bar\pi h\in I$. The same identities, applied with a period in place
of $h$, also give the asserted signed periodicity.

Both deck actions extend over the good valuation ring. Indeed,
$[a]^*\mathscr L\simeq\mathscr L^M$ for
$a=\pi,\bar\pi$ by the signed multiplier identity. On a discrete
valuation ring of definition, any divisor of the rigidified comparison
is vertical, hence a multiple of the integral special fiber, and
rigidification at zero makes that multiple zero. The two pullbacks
carry their tautological kernel linearizations. Any other generic
splitting for the prescribed signed deck action differs from this
splitting by a character of the kernel. The Cartier dual of the kernel
is finite over the discrete valuation ring, so the character extends
uniquely once its field of definition has been adjoined. This also
accounts for the multiplicative factors at $p\mid M$. The commutator
equals the Weil pairing on the integral kernels, by schematic density
of the generic fiber of their product.
Finally, $w=[\pi]^*S_j$ is primitive whenever $S_j$ is primitive,
since the special-fiber isogeny is faithfully flat.

The perfect commutator pairing with $K$ translates the $Y$-weights
transitively. The $K$-invariant section $w$ consequently has a
nonzero projection on every weight. There are $M^g$ weights and
$M^g$ original indicators, whose sum is $w$. Each weight therefore
receives precisely its own projection of $w$, with coefficient one.

At $p\nmid M$ the two halves of the level are étale and their order
is a unit. In a primitive theta basis this character table and its
inverse are integral: the deck translates permute the weight lines
and the reduction of $w$ is nonzero. The indicators therefore span
the section module of $\mathscr L^M$. By the argument below, this
power separates the required jets. Pullback by
$[\pi]$ is a formal automorphism. On the fixed marginal its action
in Lie variables is the single unit $\prod_\tau\tau(\pi)^{l_\tau}$.

At $p\mid M$ the CM algebra is completely split. The group schemes
$A[\pi]$ and $A[\bar\pi]$ are in perfect commutator duality, and
their finite étale and multiplicative factors exchange roles under
this duality. The diagonalizable factors give an integral character
grading on the space of sections. More explicitly, we write
$Y=C\times B^D$, $K=C^D\times B$, with $C,B$ constant and
$B^D$ the multiplicative $p$-part. The complementary constant
translations transport one primitive basis vector to each weight of
$C^D\times B^D$. In this basis $w=\sum_{d\in B} e_{0,d}$:
the $K$-invariance of $w$ makes the coefficients equal, and its nonzero
reduction makes their common value a unit. There is also a direct
construction of this basis from $w$. In the coaction of $B^D$, we write
$\operatorname{pr}_d$ for the coefficient of the basis character
$d$ in the group algebra $R[B]$. These are integral projections.
The $C^D$-invariance of $w$ places it in the zero $C^D$-weight.
The constant translations by $B$ permute its $B^D$-components
transitively and fix $w$. Since $w$ is primitive, each
$\operatorname{pr}_d(w)$ generates its weight line. Translating
these generators by $x\in C$ gives
$e_{x,d}=T_x\operatorname{pr}_d(w)$. Their reductions therefore
form a permutation basis. Over the fraction field the same
projection is the character average of the signed translates, so
the coordinates of the generic and reduced bases use the same
labels even when $p\mid |B|$. For a character with restrictions
$(\xi,d)$, generic-fiber orthogonality on $B^D$ gives exactly
\[
 I_{\xi,d}=|C|^{-1}\sum_{x\in C}\xi(x)^{-1}e_{x,d}.
\]
The denominator therefore has the valuation of the order of the
constant $p$-part. If this part has order $p^h$, then precisely $h$
of the tangent factors of $[\pi]$ have valuation one. Thus that
denominator generates $D_\pi\mathcal O_{K,w}$ on one copy.

All ranks of this constant part can occur, subject to the stage
multiplicity. Indeed, let $r_j=[E_j:F]$. At a fixed reading the
valuations of $\tau(\pi)$ on the $n$ bottom marks are zero or one.
The independent sign changes in the normal closure of $F$ used in
Lemma~\ref{lem:individual-height} interchange $\pi$ and $\bar\pi$ on
any chosen subset of these rows. Composing the reading with these sign
changes gives
$h=r_j t$ at $\binom nt$ of the $2^n$ sign choices, $0\le t\le n$.
The projection formula above therefore treats the intermediate ranks
as well as the two extremes.

Clearing the denominator and reducing
gives the orbit sums of the remaining constant
$p$-group $C_p$ of translations. Indeed, all $p$-power roots of
unity reduce to one, and the prime-to-$p$ character table remains
invertible. The orbit sums span the invariants of this permutation
action. Over the geometric special fiber the line $\mathscr L^p$
descends to an ample line $\mathscr N$ on $A/C_p$. Each point of
$C_p$ has a unique theta-group lift of order dividing $p$, because
the $p$th-power map on residue scalars is bijective. Their
commutators have order dividing $p$, so the lifts commute. This
splitting gives the descent, and on $\mathscr L^M$ the induced
action agrees with the level action since $C_p$ has no nontrivial
residue-scalar characters. Thus the orbit sums give the pullback
of the full section space of $\mathscr N^{M/p}$.

These sections give all the truncated jets required here. In fact,
if $N$ is any ample line on an abelian variety and one needs degree
at most $b_0$,
we choose a section $s_0$ of $N^3$ nonzero at zero and sections $s_i$
such that the $s_i/s_0$ are regular parameters. This is possible because
$N^3$ is very ample. In $N^a$, $a\ge3b_0+2$, we use the products of
$s_0^{b_0-|\nu|}\prod_i s_i^{\nu_i}$ with a section of
$N^{a-3b_0}$ nonzero at zero. These products give all monomials of degree
$\le b_0$ times a common unit. On the étale quotient the available
exponent is at least $M/p$, which is larger than $3\sum_\tau l_\tau+2$
by the choice of the level primes. The quotient map is étale at
zero. Lifting the spanning matrix by Nakayama's lemma gives the integral
image assertion.

In passing to the power-one Hermitian frame here,
the split ordinary frame is an integral unit in smooth coordinates.
We use the norm similitude constructed above, now choosing the half
containing all marked primes at this completely split level prime.
We write $N=a\bar a$ and let $L$ be the linear part of $[a]$ on the
smooth formal parameters. This linear part is invertible over $R$,
and $p\mid N$.
In homogeneous degree $j>0$ the equation
$U([a]X)=Q(X)U(X)^N$ for the normalized frame has coefficient
operator $H\mapsto H(LX)-NH(X)$. Modulo the maximal ideal this operator
is the invertible substitution by $L$. Induction on $j$ gives an
integral unit in every degree. External products and the
same row functionals on both sides give the exponent twelve.

\emph{Step 2: the valuation bound.}
For the valuation bound, we fix a reading $w$ and write $S_w(\kappa)$
for the local sum over exits from the CM type. For an unramified
Frobenius power $p^r$ an exit from $i$ to the conjugate of $i'$
contributes $(\kappa_i/p^r-\kappa_{i'})_+$. At a ramified prime
we average this expression on the Frobenius coset of inertia.
Put $H=x^{42}$ and $o=a_D/x_1$. We use the source rank $k_D$ as the cutoff. The formal group
calculation gives
\begin{align}
 \min v_w(\mathcal P_l)&\le S_w(\kappa)+E_p,
 \label{eq:min-formal}\\
 \sum_p E_p\log p
 &\ll_P f(b/k_D)\log(2b)+f k_D(H+o)\log(2b).
 \label{eq:lower-error}
\end{align}
Here the minimum means the least valuation of a coordinate in the joint
image. The errors are nonnegative, independent of $w$, and supported at
$p\le2b$ and at the fixed primes dividing $q_0d$.

\emph{Step 3: the character test.}
We recall how the local estimates in \eqref{eq:min-formal} are
obtained. If the local CM algebra has ramification index $e$ and
$d_s$ marks over the residue embedding $s$, we put
$\rho_s=\sum_{r\ge1}(d_{s+r}/e)p^{-r}$.
Let $\varpi_L$ be a uniformizer of the local CM field and $R$ a
coefficient valuation ring. The generic $\varpi_L$-torsion is a
one-dimensional vector space over its residue field, since the
Tate lattice is free of rank one over the local CM ring.
The character summands of its augmentation algebra are therefore
invertible over $R$. Raynaud's description of the finite flat
group gives equations $X_s^p=\delta_s X_{s+1}$
\cite[Theorem~1.4.1 and Corollary~1.5.1]{Raynaud}. In particular,
the cotangent row modulo $\varpi_L$ is cyclic with relation
$\delta_{s-1}dX_s=0$. Nakayama's lemma then gives a cyclic cotangent row
over $R[\varpi_L]$. Its generic eigenvalues and its $R$-rank identify it with
$R[T]/\prod_{\tau\ {\rm in}\ s}(T-\tau(\varpi_L))$. Setting $T=0$
gives $v_p(\delta_{s-1})=d_s/e$. On the dual of this cyclic module,
evaluation at $T=\tau(\varpi_L)$ is a primitive tangent eigenvector.

Lemma~\ref{lem:ramified-cm-character} computes the differential
on the primitive integral axes, including partially occupied rows at
ramified primes. On each occupied local factor we choose one generator
of the dual Tate lattice. The product of the resulting characters
has differential of valuation $1/(p-1)-\rho_s$ on each axis in row $s$.

In Lie coordinates a multiplicative character is an exponential of
its differential. Five copies suffice
to remove the theta frame for this test. We choose $a_1,\ldots,a_4\in
\mathbb Z_p$ with $\sum a_i^2=-1$, which is possible by four squares
modulo $p^m$ and compactness. We normalize the frame $U$ to be one at
zero. In smooth
coordinates $X$, the cubical quotient $U(nz)/U(z)^{n^2}$ is an
integral unit for integral $n$. In each finite degree its coefficient
depends continuously on $n\in\mathbb Z_p$: in Lie coordinates this
follows from the polynomials $n^j$ and $\binom{-n^2}{j}$, and
substitution of the fixed inverse coordinate change is finite in each
degree. It follows that $A=\prod_{r=1}^5 U(a_rz)$, with $a_5=1$, is
an integral smooth unit, since $\sum_r a_r^2=0$. We multiply the
product of the five separate frames by the integral smooth function
$(\chi/A)(X(z_5))$. On $z_r=a_r z$ its value is exactly $\chi$.
The character test thus
has marginal valuation at most $\sum_i(1/(p-1)-\rho_i)l_i$.

At every unramified local CM factor there is also a direct
finite-level calculation of this differential. Let $q=p^h$ be its
residue cardinality and write $s\in\mathbb Z/h\mathbb Z$ for a residue
embedding in Frobenius order. Here $d_s\in\{0,1\}$.
We choose a nonzero geometric point $P_1$ of the $p$-kernel and write
$P_u=[u]P_1$ for its $\mathbb F_q$-labelling. Over a splitting valuation
ring the Raynaud monomial basis is $\prod_s X_s^{n_s}$,
$0\le n_s<p$. Its positive-degree monomials run through the
$q-1$ characters of $\mathbb F_q^\times$, each once
\cite[Proposition~1.2.2, Theorem~1.4.1 and Corollary~1.5.1]{Raynaud}.
Writing $t_s=X_s(P_1)$, we have $X_s(P_u)=t_s[u]^{p^s}$ for $u\ne0$,
where $[u]$ is the Teichm\"uller lift. The $t_s$ are all nonzero by the
cyclic kernel equations. Those equations give
$p v_p(t_s)-v_p(t_{s+1})=d_{s+1}$, hence $v_p(t_s)=\rho_s$.

A generator of the dual Tate lattice restricts to a nontrivial
character of this kernel. Its value at $P_u$ is
$\zeta_p^{\operatorname{Tr}(cu)}$ for some $c\in\mathbb F_q^\times$,
with trace to $\mathbb F_p$. If $y_s$ is the coefficient of $X_s$ in
$\chi-1$ on the kernel, multiplicative character orthogonality gives
\[
 y_st_s=\frac1{q-1}\sum_{u\in\mathbb F_q^\times}
      [u]^{-p^s}\bigl(\zeta_p^{\operatorname{Tr}(cu)}-1\bigr).
\]
We divide by $\zeta_p-1$ and reduce in the residue field. Expanding
$\operatorname{Tr}(cu)=\sum_{j=0}^{h-1} c^{p^j}u^{p^j}$ and using
orthogonality once more gives $c^{p^s}\ne0$. Consequently
$v_p(y_s)=1/(p-1)-\rho_s$.

On the kernel the differential of the
character is $\sum_s y_s\,dX_s$, since all the other positive-degree
monomials lie in the square of the augmentation ideal. The conormal
module of the $p$-kernel is $\omega/p\omega$. On an occupied row,
$dX_s$ generates that summand and pairs to a unit with the primitive
marked tangent. The computed valuation is strictly less than one,
even for $p=2$, because $d_s=1$ recurs in the periodic sum for $\rho_s$.
It is therefore the valuation of the differential itself. One
primitive character works at every occupied row of the factor.

The finite calculation also applies to some wildly ramified factors.
Let $L$ be the local CM field and $L_0$ its maximal unramified
subfield. Suppose that over each residue embedding all the embeddings
of $L$ are marked, or all are unmarked. Let $G$ be the given local
$p$-divisible group over $R=\mathcal O_{\mathbb C_p}$. In the
integral classification of Scholze and Weinstein, $G$ corresponds
to its Tate lattice $T$ and its marked subspace of
$T\otimes\mathbb C_p(-1)$ \cite[Theorem~5.2.1]{ScholzeWeinstein}.
The hypothesis says that this subspace is induced from the selected
embeddings of $L_0$. We apply the classification over $R$ to the pair
with lattice $\mathcal O_{L_0}$ and these marked lines, and call the
result $G_0$. Tensoring $G_0$ with the $\mathcal O_{L_0}$-lattice $T$
gives the pair of $G$: after choosing a basis of $T$ over
$\mathcal O_{L_0}$, tensoring is a finite product, with the action on
its factors given by matrices. Full faithfulness therefore identifies
$G$ with this tensor as an integral $\mathcal O_L$-group.

Put $J^*=\operatorname{Hom}_{\mathcal O_{L_0}}(T,\mathcal O_{L_0})$.
This is an invertible fractional $\mathcal O_L$-ideal by trace
duality. The module of characters and the cotangent module of $G$
are the corresponding modules of $G_0$ tensored with $J^*$, and
differentiation commutes with this identification on products.
A local generator of $J^*$ gives a basis on each marked quotient
at $\tau:L\hookrightarrow\mathbb C_p$. Thus a primitive character
of $G_0$ gives a primitive character of $G$ with the same
differential valuation on a primitive tangent at $\tau|_{L_0}$
and at $\tau$. The fraction of marked lifts at each residue
embedding is unchanged, so both valuations are $1/(p-1)-\rho_s$.
There is no bound on the ramification index of $L/L_0$ in this
argument. Lemma~\ref{lem:ramified-cm-character} computes
the differential also when a residue row is only partially marked.

The same argument also covers a partially marked ramified row
when the type on $L$ consists of all lifts of a single embedding
$\sigma$ of a subfield $K\subseteq L$. We use the Lubin--Tate group
of $K$ for $\sigma$. Its Tate lattice is free of rank one over
$\mathcal O_K$, and its Lie algebra has just that embedding, so
its Serre tensor has the integral classification pair of the given
group. For a generator of the dual Tate module, the character of
the Lubin--Tate group on a primitive tangent has logarithmic
differential of valuation
\[
       \frac1{p-1}-\frac1{e_K(p^{f_K}-1)}
\]
by \cite[Appendix, Theorem~(a),(c)]{SchneiderTeitelbaum}.
Here $e_K$ and $f_K$ are the absolute ramification index and
residue degree. The relative dual generator used above takes a
primitive vector on each lifted axis to a primitive vector for
$\sigma$. Indeed, in a relative uniformizer power basis the
primitive eigenvector is the monic quotient of the defining
polynomial by its marked linear factor. Its leading coefficient
is one. Multiplying the dual generator by a unit changes this
value by the marked embedding of that unit. At a marked embedding
the fraction of lifts still marked after $r$ Frobenius steps is
$1/e_K$ for $f_K\mid r$ and zero otherwise. Summing with weights
$p^{-r}$ gives exactly $\rho_s=1/(e_K(p^{f_K}-1))$.

In particular, when $p$ splits completely in $F$ and is prime to
$q_1dM$, every occupied local factor of $E$ is wholly marked.
Then $\rho_s=1/(p-1)$ and the differential is a unit on every
marked axis. More generally, at an unramified reading we write $u_i$
for its differential on the $i$th primitive vector, taking the product
of the characters over the local factors. On the five-copy diagonal the
coefficient is $\prod_i u_i^{l_i}/\prod_i l_i!$. The diagonal
substitution is an integral sum on the same marginal. Restoring the
factorials gives a coordinate of valuation at most
$\sum_i l_i(1/(p-1)-\rho_i)$, including when $p\le\max_i l_i$.

\emph{Step 4: the cross-term test.}
At an odd prime unramified in $E$ the cross term of the Poincaré
line gives a second test. We describe the unit coefficient on
which this test depends. We write $F_0$ for the normalized Hermitian
frame, put $P_0(x,y)=F_0(x+y)/(F_0(x)F_0(y))$ in Lie
coordinates, and, for a mark $j$, put
\[
 h_j(x)=\partial_j\log F_0(x)-\partial_j\log F_0(0),\qquad
 B_j(x)=p h_j(x)-h_j([p]x).
\]
The two-variable cubical comparison
$P_0([p]x,y)/P_0(x,y)^p$ is an integral unit in smooth parameters.
Its logarithmic derivative in $y$ proves that $B_j$ is integral.
The corresponding Rosati comparison shows that on the formal
$p$-kernel modulo $p$ it transforms by the character $\bar j$.

Let $g$ be arithmetic Frobenius on embeddings and let $a(i)$ be
the distance from a mark $i$ to the next mark in its orbit. The
Raynaud equations, with the unmarked variables eliminated, give
the kernel algebra on an orbit containing marks, modulo $p$, as
\[
 (O/pO)[X_i:i\text{ marked}]/(X_i^{p^{a(i)}}:i\text{ marked}).
\]
In the monomial basis every nontrivial fundamental character
occurs once. Indeed, the $a(i)$ base-$p$ digits at $i$ occupy
successive disjoint intervals in the cyclic residue word. For
$\bar j=g^d i$, with $i$ the immediately preceding mark, the
monomial is $X_i^{p^d}$. Its coefficient in $B_j$ is a unit.
To identify this coefficient on the given frame, we compare the two
biextension maps from the $p$th power of the Poincaré line at
$(x,y)$ to its fibers at $([p]x,y)$ and $(x,[p]y)$. On the two
$p$-kernels both target fibers are rigidified. The quotient of the
two maps is the Weil pairing, up to inversion. In our frame their
factors are $P_0([p]x,y)/P_0(x,y)^p$ and
$P_0(x,[p]y)/P_0(x,y)^p$. The logarithmic derivative in the second
variable at zero is $-B_j(x)$ for the first and zero for the
second. These equalities can be read in smooth parameters on the
integral comparison units and reduced to the special fiber.

In fact, this differentiation works over $O/pO$, even when the
coefficient ring $O$ is ramified. There $d[p]=0$, so the primitive
$D_j$ is tangent to the $p$-kernel. The principal polarization
carries it to a tangent of the Cartier dual kernel whose reduction
is nonzero, even after multiplication by $M$ prime to $p$. For a
finite flat
kernel with coordinate algebra $H$, the universal character is
$\sum_b b\otimes b^*$ for any basis and its dual. Differentiating
it at the dual identity in a nonzero tangent gives a nonzero
element on the residue fiber. The CM idempotents select the conjugate
local factor, and Rosati equivariance puts the function in its
$\bar j$-character over $O/pO$. Its fundamental character line is
free on the indicated monomial: the nonunit Raynaud constants for an
unramified CM factor have valuation one, so they vanish already
modulo $p$. The kernel of an orbit containing a mark is connected by
the displayed equations. We obtain $B_j=uX_i^{p^d}$ on that formal
kernel over $O/pO$, with $u$ a unit since the residue coefficient is
nonzero. If the conjugate factor is étale, its formal kernel is the
identity and the restriction is zero.

We choose $t_i$ with $v_p(t_i)=\rho_i$ and $t_*$ with
$v_p(t_*)=1/(p-1)$, and write $K(X,Y)=P_0(tX,tY)$ and
$\lambda_0=t_*/p$. After the change from smooth to Lie parameters,
successive Frobenius powers in the scaled exponential give
\[
 \lambda_0^{-1}\partial_{Y_j}\log K(X,0)
   \equiv\sum_{i,r:\,g^ri=\bar j}u_{irj} X_i^{p^r}
                 \pmod{\mathfrak m},\qquad u_{irj}\in O^\times.
\]
Here $O$ denotes a valuation ring large enough for this computation
and $\mathfrak m$ its maximal ideal. For the preceding mark,
$p^d\rho_i+\rho_j=1/(p-1)$. Indeed the inverse of the reduced logarithm in
Lemma~\ref{lem:unramified-cyclic-log} expresses each scaled smooth
parameter as a sum of Frobenius powers along its predecessors,
with unit coefficients. For a fixed source the exponents in one
orbit traversal are distinct and increase at each return.
To check integrality, we multiply $B_j$ by $t_j/t_*$, which has
valuation $-G_j$. In smooth coordinates its errors belong to the ideal
generated by $p$ and the pure powers $X_i^{p^{a(i)}}$. After
substitution of the scaled exponential their valuations are at
least $1-G_j$ and $1+\rho_{g^{a(i)}i}-G_j$, respectively. Both
are positive at odd $p$. In Lie degree $h\ge2$ the passage from
$B_j$ to $h_j$ divides by $p(1-p^{h-1})$. The linear Hessian is
integral: for a CM integer $a$ the mixed derivative of the rigidified
Rosati comparison is $(i(a)-\bar j(a))H_{ij}$, and the two distinct
residue embeddings can be separated by such an $a$. Its contribution
after scaling has positive valuation. Thus
$W_j(Z)=(p t_j/t_*)h_j(tZ)$ is integral. The frame identity gives,
at arbitrary $Y$,
\[
 \lambda_0^{-1}\partial_{Y_j}\log K(X,Y)
       =W_j(X+Y)-W_j(Y).
\]
The reduced $W_j$ is a sum of Frobenius powers, so this expression
has the displayed reduction in $X$ for every $Y$.

This reduction also applies in the integral frame chosen for the
global model. Write $x$ for smooth parameters and $x(tZ)$ for their
integral series on the scaled disk. If the local frame is multiplied
by $v(x)\in O[[x]]^\times$, we put $b_j=v^{-1}D_jv$.
The primitive invariant vector $D_j$ differentiates the smooth
completed local ring into itself, so $b_j\in O[[x]]$. The change in
$W_j$ is exactly
\[
   \lambda_0^{-1}t_j\bigl(b_j(x(tZ))-b_j(0)\bigr).
\]
The prefactor has valuation $1-1/(p-1)+\rho_j>0$ at odd $p$.
Thus every coefficient of this change vanishes in the residue field.
In particular, when $g i=\bar j$, the first nonzero homogeneous
term there is a unit times $Z_i^p$ in the full set of Lie variables.
Only $r=1$ can contribute in degree $p$, and $g^{-1}\bar j=i$ is
unique. This gives the first-exit coefficient on the original axes
before any coordinates are set to zero.

For each selected target $j$ we take its shortest exit from the
chosen starts, of length $r$ and source $i$. We set $X_k=0$ off those
starts. This substitution commutes with the derivatives in $Y$ and preserves
the coefficient at the source degree $U$ below, supported on those starts.
For the small-prime allocation the starts are the heavy marks
which begin near pairs. If $(i,r)$ is the selected pair ending at
$j=cg^ri$, then $2r<\ell_0$ and $i,j$ are heavy. A surviving
monomial $X_{i'}^{p^a}$ of degree at most $p^r$ has $0<a\le r$
and $g^ai'=\bar j$. Thus $(i',a)$ is itself a near pair ending at
$j$. The signed-power sparseness condition forces two near pairs
with the same end to have the same source and exponent. This proves
uniqueness in the restricted series. We give the pair
multiplicity $n_j$ and set $U_i=\sum_{j\text{ from }i}p^r n_j$,
$V_j=n_j$. Successive differentiations of $K$ in the target
variables and division by $\lambda_0^{\sum_j n_j}$ reduce to the
product of the displayed residue polynomials to powers $n_j$.
Indeed, differentiation of an integral factor from an earlier
step carries the extra factor $\lambda_0^{-1}\in\mathfrak m$.
On setting $Y=0$ the undifferentiated $K$ is one. The product of
the unique least-degree terms has coefficient a unit at $X^U$,
even when $p\mid n_j$. Removing the scales and dividing by
$\prod_j n_j!$ therefore gives
\[
 v_p([x^U y^V]P_0)=
   \bigl(1/(p-1)-1\bigr)\sum_j n_j-\sum_j v_p(n_j!)
                     -\sum_i\rho_i(U_i+V_i).
\]

For the mixed test at odd $p$ only three of the five copies
need vary. We choose $a,b\in\mathbb Z_p$ with $a^2+b^2=-1$.
The squares in $\mathbb F_p$ and their translates by $u\mapsto-1-u$
each have $(p+1)/2$ elements, so they meet. At least one
coordinate of the resulting solution is nonzero, and Hensel's lemma
lifts it. We evaluate the five normalized frames at
\[
  z_1=ax-by,\quad z_2=bx+ay,\quad z_3=x+y,\quad z_4=z_5=0 .
\]
For integers $c,e$ the rigidified cube compares $F_0(cx+ey)$ with
$F_0(x)^{c^2}F_0(y)^{e^2}P_0(x,y)^{ce}$ by a unit in smooth
parameters. The comparison extends to $c,e\in\mathbb Z_p$ by
coefficientwise continuity in every finite degree, as in the
character test. In the five-frame product the two pure exponents
are zero and the cross exponent is one. Its quotient by $P_0(x,y)$
is therefore a smooth unit. The first two evaluations have
determinant $-1$, so their inverse recovers $x,y$ by integral
formal group operations. We pull back the reciprocal of that unit
through this inverse in the first two copies. The corrected element
of the five-copy formal section module restricts exactly to $P_0$.
Another five copies give the character test for the unused
marginal. Combining their row factorials introduces precisely
the binomial factors for merging the degrees.

\emph{Step 5: comparison with the local sum.}
It remains to combine the two tests at each prime and to compare the
resulting valuation with the local sum over exits. We treat in turn the
large primes, the primes of intermediate size, the small primes, and the
fixed primes, and then sum the errors.

We write $\mathcal B=\{i:\kappa_i=b\}$, $\theta=1/(p-1)$ and
$\gamma_i=\theta-\rho_i$. The fixed set consists of the rational prime divisors of
$q_0d$. It contains $2$, the primes ramified in $k$ and all prime
divisors of $q_1d$, since $q_1/q_0$ has only the prime factors
$2,3$, already dividing $q_0$. The stage $F(\zeta_{q_1})$ is
unramified outside this set. Handle its primes by the fixed-prime
character estimate below. The level primes $p\mid M$ split
completely in the stage and satisfy $p\ge b^{10}>2b$. At either
one, the indicator calculation above identifies the image after
multiplication by $D_\pi^{12}$ with the integral formal image.
The split Lie lines give an integral tangent basis there, so the
smooth monomial used below has unit coefficient and all the row
factorials are units. This gives zero additional loss at the level.
The other primes are odd, unramified and prime to $M$. They fall
into the three ranges $p>2b$, $k_D<p\le2b$ and $p\le k_D$.

At an odd unramified $p\nmid M$,
$\gamma_i$ is the sum of $p^{-r}$ over exits from $i$. To construct
the monomial in the chosen smooth coordinates $X$, let
$J_{ij}=\partial_j X_i(0)$ in the primitive marked directions.
At an unramified prime the integral CM idempotents split the Lie
lattice into its marked lines. Their primitive generators form a
basis, so $J$ is invertible over the valuation ring. For any
residual multi-index $\beta$ use the integral polynomial
\[
       g_\beta(T)=\prod_i\left(\sum_j(J^{-1})_{ij}T_j\right)^{\beta_i}
\]
on the first copy of the chart. Since $J^{-1}X(z)=z+O(z^2)$,
the homogeneous part of degree $|\beta|$ of $g_\beta(X(z))$ is
exactly $z^\beta$, and all lower parts vanish. After restricting
the five copies of the frame $U$ to the diagonal the coefficient
is $U(0)^5$, a unit.
This works in the original marked variables at each reading. In
particular, for $p>2b$ all the $l_i!$ are units and it gives the
normalized marginal bound with zero loss.

Suppose next that $k_D<p\le2b$. The type is induced and the indices in
$\mathcal B$ lie above one embedding of the primitive CM field.
Thus either all have an exit at the first step or none does.
In the latter case $\gamma_i\le 1/(p(p-1))$ on $\mathcal B$.
The character then costs at most
$f(b+H)/(p(p-1))+f(o+H)/(p-1)$.

In the first case, let $\sigma i=cgi$ be the target of the exit
from $i$, with $c$ denoting complex conjugation. We put
\[
 N=\lceil6b/k_D\rceil,\qquad d_i=(l_i-N)_+,\qquad
 I_i=\lfloor d_i/p\rfloor,\qquad n_i=\min(I_i,l_{\sigma i}).
\]
We allocate $pn_i$ at each source $i\in\mathcal B$ and $n_i$ at its
target. The targets are distinct. An incoming degree is at most
both $l_{\sigma i}$ and $2b/p<N$. A positive outgoing degree
leaves degree at least $N$ for the incoming term. Hence the allocation
fits even when $\sigma i=i$. Each exit has length one and is the
shortest to its target. For a given target the inverse Frobenius
of its conjugate is the unique possible source of degree $p$.
Degree one cannot occur, since the conjugate of a mark is
unmarked; every later exit has degree at least $p^2$. Thus the
first-exit derivative has the required unique least unit monomial
even before restricting the variables to the heavy starts.
Since $p\rho_i+\rho_{\sigma i}=\theta$,
the coefficient formula above gives ordinary valuation
$-\sum_i(n_i+v_p(n_i!))$ on the coupled rows. A smooth monomial
handles the residual degree with ordinary valuation at most zero.
Multiplying the coefficients on disjoint copies and then restoring
the row factorials costs at most $\sum_i v_p(l_i!)-\sum_{i\in\mathcal B} n_i$.

To compare this with $S_w(\kappa)$, we set
$P_i=\prod_{a=1}^{N}(d_i+a)$. For $i\in\mathcal B$, Legendre's
formula gives
\[
 v_p(l_i!)\le I_i+v_p(I_i!)+v_p(P_i)\le I_i+2v_p(P_i).
\]
Indeed, $I_i\le N$ and $N!\mid P_i$. Since $H\le N$, we have
$d_i\le b$ and
$I_i-n_i\le(b/p-\kappa_{\sigma i})_+$, the summand for this exit.
The light factorials cost at most $f(o+H)/(p-1)$. For the fixed
profile $l$ the integers $P_i$ are independent of the prime and
the reading, so $\sum_p v_p(P_i)\log p=\log P_i\le N\log(2b)$.

Now suppose $3\le p\le k_D$ is unramified and prime to $M$. Let
$\ell_0=q_1/(3q_0 2^j)$ as in Lemma~\ref{lem:admissible-choice}.
We take every exit $i\to i'$ of length $r$ between two indices in
$\mathcal B$ with $2r<\ell_0$. These edges form a matching.
At each fixed length $r$ the map $i\mapsto cg^ri$ is injective.
Two edges from one source would give two distinct signed powers
of $p$ relative to its label. Two edges to the same target give
such powers relative to the more distant source. Two consecutive
edges give exponents $r,r+r'<\ell_0$. Traversing a loop twice
gives the same obstruction with a repeated label. Each case
contradicts sparseness, and each selected edge is the shortest
to its target from the selected sources.

On such an edge $i\to i'$ we take $n=\lfloor l_i/p^r\rfloor$, using degrees
$U_i=p^rn$ and $V_{i'}=n$. These fit since $n\le(b+H)/3\le b$.
We take the character in the residual degree $d=l-U-V$. With
$J=\sum_{i'} V_{i'}$, the coefficient formula and its row
factorials give
\[
 \min v_w(\mathcal P_l)\le
       \sum_i\gamma_i l_i-J+\sum_i v_p\binom{l_i}{d_i}.
\]
Indeed, the character contributes $\sum_i\gamma_i d_i-\sum_i v_p(d_i!)$
in ordinary valuation. After multiplication by $\prod_i l_i!$,
the target factorials $V_{i'}!$ cancel, and the source factorials
satisfy $v_p(U_i!)\le\theta U_i$. At a source $d_i<p^r$, so the
binomial has no base-$p$ carry. At a target it costs at most
$1+\log_p(2b)$, and elsewhere it is one.

To bound the excess, subtract $S_w(\kappa)$ from
$\sum_i\gamma_i\kappa_i$. This gives the sum of
$\min(\kappa_i/p^r,\kappa_{i'})$ over exits. On a matched edge this
is less than $n+1$. The tails with $2r\ge\ell_0$ between heavy
indices cost at most $2b/(k_Dp)$ per source, since
$2^{\lceil\ell_0/2\rceil-1}\ge k_D$ for large $x$.
Exits from a light source cost at most $o/(p-1)$ per source.
Exits from a heavy source to light targets cost at most
$\sum_{r\ge1}\min(b/p^r,o)\le o(2+\log_p(b/o))$ per source.
Increasing $\kappa$ to $l$ in the character bound costs at most
$fH/(p-1)$.

At $p\mid q_0d$ we write $\epsilon_r(w)$ for the fraction of the
$r$th Frobenius coset at the given reading which exits the
distinguished bottom mark. All heavy marks restrict to this mark.
Lemma~\ref{lem:ramified-cm-character} and restriction of the induced
type give $\gamma_i=\sum_{r\geq1}\epsilon_r(w)p^{-r}$ on these
marks, with $0\leq\gamma_i\leq1/(p-1)$ on every other mark.
For $p\mid q_0$ each place of $k$ above $p$ splits in $F$.
The heavy bottom embedding and its conjugate therefore induce
distinct primes of $F$. A lift in the local Frobenius coset
preserves the prime, so an exiting heavy mark has a light target.
The arithmetic partner-weight test gives the same result:
the proposed heavy coordinate $-p^r$ times the source coordinate
is a nonunit modulo $p$, whereas every mark has a unit coordinate.
For $p=d$ the cyclotomic modulus is prime to $p$, the heavy
coordinates have the same unit class modulo $q_0$, and
$d^r\not\equiv-1\bmod q_0$. Thus the partner weight in every
heavy summand is $o$. The light summands vanish. Terms with
$p^r>a_D$ also vanish since $a_D\geq b$ and $o\geq1$. Consequently
\[
 S_w(\kappa)=|\mathcal B|\sum_{r\geq1}
                    \epsilon_r(w)(b/p^r-o)_+ .
\]
The character coefficient, after multiplication by the row
factorials, has valuation $\sum_i\gamma_i l_i$. Subtract the last
display and use $0\leq l_i-\kappa_i\leq H$. On each heavy row the
remaining sum at weight $b$ is at most
$\sum_{r\geq1}\min(b/p^r,o)$, which is bounded by
$o(\log_p(b/o)+2)$ by splitting at $\lfloor\log_p(b/o)\rfloor$.
This gives, at this reading,
\[
 \sum_i\gamma_i l_i-S_w(\kappa)
 \ \leq\ \frac{f(H+o)}{p-1}
              +f o\bigl(\log_p(2b)+2\bigr).
\]
The estimate includes dyadic and partially marked ramified rows.

Finally,
$\sum_{p\le y}\log p/(p-1)\ll\log(2y)$ and
$\sum_{p>y}\log p/(p(p-1))\ll\log(2y)/y$. The interval products
and the long exits thus cost $O(f(b/k_D)\log(2b))$. The light
weights, the width $H$ and the carries at $p\le k_D$ contribute
$O_P(fk_D(H+o)\log(2b))$. This proves \eqref{eq:lower-error}.

\emph{Step 6: the scalar, the tables and the budget.}
We choose
\[
 T_l=\prod_{E_p>0}p^{\lceil E_p\rceil},\qquad
 t=T_lD_\pi^{-12},\qquad h_w=S_w(\kappa).
\]
The price of rounding is $O_P(b)$, once per rational prime. By the
size bounds of Section~\ref{sec:reduction}, the right side of
\eqref{eq:lower-error} and the rounding cost are $o(fmb/k_D)$.
In fact, $\log b=x^{o(1)}$, $m\asymp\sqrt x$, $k_D=O(x^5)$,
$f\gg_P x^{11}$ and $o/b=x/x_1$. This error is at most
$U_D/(mk_D\log b)$ for all large $x$. The image assertion now gives
a coefficient with $v_w(C_{\alpha,y}/t)\le h_w$: integral linear
combinations cannot lower the least valuation of the original
coordinates. The finite coefficient field can be enlarged to contain
the finite jets and all Galois data in these exit counts.

Every conjugate of $t$ has log absolute value
$A_\sigma=\log T_l-6f\log M$. To compute the mean of $h_w$, we first
fix $p^r$ and the prime $v$ of $k$ below a reading on the
distinguished row. In the decomposition orbit over $v$, inertia
has orbits of size $e_v$, cyclically permuted by Frobenius in a cycle
of length $f_v$. The fraction of the $r$th Frobenius coset carrying a
chosen embedding of $k$ back to itself is therefore
\[
 b_v(r)={\bf1}_{f_v\mid r}/e_v .
\]
On a different destination embedding the two signs occur equally
often over the conjugate readings. Conjugating by the sign change
at the destination fixes the source and interchanges those two
possibilities, by Lemma~\ref{lem:individual-height}. This pairing
preserves the cyclotomic action since the cyclotomic Galois group
is abelian. On a return the difference between the proportions of
the two signs is $\eta(v)^{r/f_v}$ if $F/k$ is unramified at $v$.
At the ramified prime $(\delta)$ inertia interchanges the two
roots, so the difference is zero. Thus the mean exit
fraction conditional on $v$ is
\[
 \tfrac12\bigl(1-b_v(r)\Re(\eta(v)^{r/f_v})\bigr),
\]
with the subtracted term interpreted as zero unless $f_v\mid r$.

Only large source weights contribute to the clipped difference.
Away from $q_1d$, a return to the large set requires the partner
label to be $-p^r$ times the source label and the real row to
return. At $p\mid q_1$ the extension $F/k$ is split over every
$v\mid p$, so an element of the local Frobenius coset fixing the
bottom embedding also fixes its chosen CM sign. An exit cannot end
on that same real row. At $p=d$ a return to the large set would force
$d^r\equiv-1\bmod q_0$. Thus at the fixed
primes the clipped difference is independent of the destination.
Multiplication by the corresponding clipped difference and
summation with local degrees give
\[
 2\sum_p\langle h\rangle_p\log p
      =\sum_\tau s_{\rm fin}(\kappa_\tau,\tau).
\]
All terms are nonnegative and vanish for $p^r>b/o$. Restriction
to any finite set of primes and the bound on $\log T_l$ prove
\eqref{eq:lower-budget}.
\end{proof}

At an odd unramified prime the coordinates of
Lemma~\ref{lem:unramified-cyclic-log} also give the product
over Frobenius orbits for a residual marginal. For a single orbit
let $r_i$ be the nonnegative exponents of its carry remainder
and take $H_b=\prod_{i\in b}T_i^{r_i}$, using $1$ on an unused
orbit. The product $H=\prod_b H_b$ is integral in any smooth
parameters of the given formal group. Its Lie expansion on each
orbit is the corresponding monomial in the inverse of the displayed
scaled logarithm, with the $t_i$ restored. For a term of degree
$m=p^e$ in $\Delta_i$ the identity $v_p(m!)=(m-1)/(p-1)$ shows
that its weighted divided derivative with weight $p^{1/(p-1)}$
is bounded by $p^{-(p-1)}p^{1/(p-1)}$. This bound is uniform in
$e$ and in the orbit.

Here $p$ is odd. The square residues in $\mathbf F_p$ and
their translates by $t\mapsto-1-t$ each have $(p+1)/2$ elements,
so some pair of squares sums to $-1$. At least one root is nonzero,
and lifting in that coordinate gives $u,v\in\mathbb Z_p$ with
$1+u^2+v^2=0$. In the five-copy construction take the scalars
$(1,u,v,0,0)$. After normalizing $U(0)=1$, the last two factors
are one. In smooth parameters the unit $A_U=U(z)U(uz)U(vz)$
is integral by the rigidified square comparison
and its coefficientwise extension to $\mathbb Z_p$. We multiply the
first frame by the single integral series $H/A_U$ and take the multiplier
on every other copy to be $1$. On the diagonal
$(z,uz,vz)$ the product is exactly $H$. This construction uses
one triple for all the orbits, including those on which the
residual degree vanishes.

\section{From theta determinants to a zero-free half-plane}\label{sec:reduction}

Fix a parameter $P$ as in Section~\ref{sec:inputs}. Throughout this
section we write $Q=q_0$ and $\eta=\eta_{F/k}$, and we put
$\xi_\psi=\psi\circ N_{k/\mathbb Q}$
for a character $\psi$ modulo $Q$. We write $\mathcal L_\xi(s)$ for
the entire pole-removed $L$-function over $k$. Put
\[
 g_Q=[k\cap\mathbb Q(\zeta_Q):\mathbb Q],\qquad
 h_Q=[k(\zeta_Q):k]=\varphi(Q)/g_Q .
\]
There are $g_Q$ characters $\psi$ for which $\xi_\psi$ is principal.
Indeed, by the Frobenius description of the ideal norm, these are
the characters of the cyclotomic Galois group that are trivial on
$\operatorname{Gal}(k(\zeta_Q)/k)$. On the other hand, no
$\xi_\psi\eta$ is principal, because the quadratic character
ramifies at $(\delta)$, which lies above the prime $d$, and $d$ is
coprime to $Q$.

\subsection{Two smoothed prime sums}

We define two weights on prime powers, form for each of them a
smoothed sum from which the main terms have been removed, and show
that both remainders decay like a power of the cutoff.

For a character $\xi$ put
$\Lambda_{k,\xi}(u)=
 \sum_{(N\mathfrak p)^r=u}\xi(\mathfrak p)^r\log N\mathfrak p$
with $r\ge1$, and write $\Lambda_{k,1}$ for the full untwisted sum.
We use $\Lambda$ for the rational von Mangoldt function. Define
\[
 \lambda_Q(u)={\bf1}_{u\equiv1\bmod Q}
  \bigl(\Lambda_{k,1}(u)-\Re\Lambda_{k,\eta}(u)\bigr),
 \qquad
 \lambda_0(u)=\Lambda(u)-n^{-1}\Re\Lambda_{k,\eta}(u).
\]
The second weight compares prime powers over $k$ with rational prime
powers, and its centering differs from that of the first weight.
Writing $\mathcal D_\xi=\mathcal L'_\xi/\mathcal L_\xi$ for the
logarithmic derivative, we put
\begin{align}
 G_Q(s)&=\frac{1}{\varphi(Q)}
   \left(\sum_{\psi\bmod Q}
       \bigl(\mathcal D_{\xi_\psi\eta}(s)-\mathcal D_{\xi_\psi}(s)\bigr)
        -g_Q\right),\label{eq:mean-deriv}\\
 G_0(s)&=\frac{\mathcal D_\eta(s)}n
   -\frac{((s-1)\zeta(s))'}{(s-1)\zeta(s)}-1 .\nonumber
\end{align}
At $1$ the ratios are read by analytic continuation. For $i=Q,0$
let $H_Q=h_Q$ and $H_0=1$, and set
\begin{equation}\label{eq:prime-rem}
 R_i(y)=\sum_{u\le y}\lambda_i(u)\left(\frac1u-\frac1y\right)
             -\frac{\log y}{H_i}-\Re G_i(1),\qquad y\ge1 .
\end{equation}
The strict half-plane of Cureton--Thorner
\cite[Corollary~1.2]{CuretonThorner} gives the following estimate for fixed $P$ and $0<c<1/32$ by Mellin inversion.
\begin{equation}\label{eq:tail}
 |R_Q(y)|,\ |R_0(y)|\le y^{-c}\qquad(y\text{ sufficiently large}).
\end{equation}
Indeed, the Dirichlet series for $\lambda_i$ is
$G_i(s)+s/(H_i(s-1))$ on $\Re s>1$. We multiply it by
$y^{s-1}/(s(s-1))$ and integrate along a vertical line in that
half-plane, with measure $ds/(2\pi i)$. The inverse Mellin kernel
at $u$ is
$(1/u-1/y)_+$. We then move the line to $\Re s=\sigma$ with
$31/32<\sigma<1-c$. The pole at one contributes
$H_i^{-1}\log y+G_i(1)$, which is real by conjugation symmetry.
On the new line the logarithmic derivatives are
$O_{P,\sigma}(\log(2+|\Im s|))$, by the local zero-counting
formula for a fixed Hecke $L$-function and the positive distance
to its zeros. The remaining integral is therefore
$O_{P,\sigma}(y^{\sigma-1})$,
which gives \eqref{eq:tail}. We shall use this estimate at a second
cutoff $x_1$ with $x_1\ge x^{10^6}$.

\subsection{The auxiliary data and their prime sums}

We record the determinant estimates used in the reduction. We first
describe the auxiliary data and their scales, then show that such
data exist, and finally define the prime sums attached to them.

An admissible datum at length $x$ consists, in particular, of a tower
stage $j$, a chain of $m$ theta lifts, a weight $b$, and a set
$\Phi_b\subset\Phi_j$ of places in the distinguished real row with
cyclotomic coordinate $-1$ modulo $Q$. Let $\Phi_a$ be the set of
places in that row with coordinate $1$ modulo $Q$. Write
$A=|\Phi_a|$, $B=|\Phi_b|$,
$f=|\Phi_j|$, $a=xb$ and $L=\log b$. For $\tau\in\Phi_j$ set
$\kappa_\tau=b$ on $\Phi_b$ and $\kappa_\tau=a/x_1$ elsewhere.
The parameters satisfy
\begin{equation}\label{eq:data-scales}
 m\ge\sqrt x,\qquad j\ge\log x,\qquad
 A\le B L,\qquad f=[k:k^{\rm ab}]\,A\,\varphi(Q)=n A h_Q.
\end{equation}
The degree identity is obtained as follows. The conductor of
$k^{\rm ab}$ divides $Q$,
so $k\cap\mathbb Q(\zeta_{q_1})=k^{\rm ab}$. The prime
$(\delta)$ ramifies in $F/k$ and is prime to $q_1$, whence
$F\cap k(\zeta_{q_1})=k$. Above the distinguished real embedding
the cyclotomic coordinates are the automorphisms fixing
$k^{\rm ab}$, with the embedding of $F$ fixed by the CM type.
The fibers at $+1$ and $-1$ modulo $Q$ both have size
$A=\varphi(q_1)/\varphi(Q)=q_1/Q$ before the sparse subset
is selected. Here we use that complex conjugation fixes the real
field $k^{\rm ab}$ and that $q_1,Q$ have the same prime factors.

\begin{lemma}\label{lem:admissible-choice}
For fixed $P$ and $S_P$, every sufficiently large integer $x$ admits
a datum with source profile $S_P$ and the scales in \eqref{eq:data-scales}.
Here $x_1=\lfloor e^W\rfloor$ for
$W=\exp(\sqrt{100Qd+2}\sqrt{\log x\log\log x})$.
The datum includes distinct level primes $p_0,p_1$ with
$10\log b\le\log p_i\le11\log b$, a half-level
$\pi\in\mathcal O_F$ with $\pi\bar\pi=M=p_0p_1$, and a split
terminal prime $N=\pi_N\bar\pi_N$ with $\pi_N\in\mathbb Z[i]$.
The heavy places of the datum may be chosen sparse for all primes up to $5Rk_D$, where $R$ is the
target rank and $k_D=R+1-m$ is the source rank. Moreover
\[
 \log b\le2\exp\!\left(6\sqrt{100Qd+2}\sqrt{\log x\log\log x}\right).
\]
\end{lemma}

\begin{proof}
We first fix the scales and construct the sparse set of heavy
places, and verify its sparseness. We then choose two primes by a
weighted count of split primes in a ray class field, and finally
choose a third split prime.

\emph{Step 1: the scales and the sparse set.}
Let $m$ be the least power of two at least $\sqrt x$, let $R$ be
the least power of three at least $x^5$ (so $R$ is odd), and put
$2^j=m^{22}$, $k_D=R+1-m$. These are the length of the chain,
the target rank, the tower stage and the source rank, respectively.
Write
\[
 W=\exp\!\bigl(\sqrt{100Qd+2}\sqrt{\log x\log\log x}\bigr).
\]
Take $x_1=\lfloor e^W\rfloor$ and let $b$ be the least multiple of
$q_1x_1$ exceeding $\exp(W^6)$. Thus $W^6\le L\le W^6+1$ for
large $x$. Write $\ell_0=q_1/(3Q2^j)$, so $\ell_0\asymp j$.
We need $B\ge A/W^6$ labels in the fiber of $-1$, with no triple
whose ratios to the first are $\pm p^i,\pm p^{i'}$ modulo the
prime-to-$p$ part of $q_1$, where $0<i<i'<\ell_0$ and
$p\le5Rk_D$.

For the sparse set we take labels $-(1+3\ell_0 Q)^e$, with
exponents chosen as follows.
Let $h=\lceil99Qd\log x/\log W\rceil+1$. The definitions give
$W\le 2^j\le W^h$, $(2\ell_0)^h\le W$ and
$3\ell_0 h2^h\le W^3$ for large $x$. The middle inequality holds
because
$h\log(2\ell_0)/\log W\to99Qd/(100Qd+2)<1$.
Choose the largest power of two $D_0$ with $D_0^h\le2^j/W$,
so $D_0\le W$. In $\{0,\ldots,D_0-1\}^h$ some sphere about zero
has at least $D_0^h/(hD_0^2)$ points, as one sees by counting the
possible squared norms. We read the digits of these points in base
$2\ell_0 D_0$ as exponents
$e$. These exponents are below $2^j$ and give distinct labels,
since $1+3\ell_0 Q$ has order $2^j$ modulo $2^{j+v_2(Q)}$.
Their number is at least $A/W^6$, by
$2^j<W(2D_0)^h$ and $A=3\ell_0 2^j$.

\emph{Step 2: sparseness.}
For odd $p$, raising the two putative ratios to the powers $2i'$ and
$2i$ gives
$2i'e_2\equiv2(i'-i)e_1+2i e_3\bmod 2^j$. There are no digit
carries and both sides lie below $2^j$. The middle digit vector
is then a convex combination of the other two on the same sphere,
so all three coincide. This would give $p^{2i}\equiv1\bmod 2^{j+1}$,
which forces $2^j\le2i(p+1)$ by the valuation of $p^{2i}-1$.
But $2\ell_0(5Rk_D+1)<2^j=m^{22}$ for large $x$, which is a
contradiction.
For $p=2$ all labels reduce to $-1\bmod 3\ell_0$. The first ratio
would give $4^i\equiv1\bmod 3\ell_0$, whereas $4$ has order
$\ell_0$ there. This proves the sparseness used in
Proposition~\ref{prop:lower-coefficient}.

\emph{Step 3: the ray class field and its roots of unity.}
To choose $p_0,p_1$, let $B_0$ be the fixed normal closure of $F$,
let $q_2=(Qd)^{j+6}$, and let $H$ be the ray class field of $B_0$ of
modulus
$\mathfrak q=q_2^2\mathcal O_{B_0}$. Put $g_H=|\mu(H)|$ and
$V_0=21L/2$. The ray exact sequence and the conductor--discriminant
formula give
\[
 [H:B_0]\le h_{B_0}N\mathfrak q,\qquad
 \operatorname{rd}(H)\le\operatorname{rd}(B_0)q_2^2 .
\]
The common divisor forced on the two prime predecessors can be
computed on the original field. Let $K$ be the normal closure of
$k$ and let $t_k>0$ generate $\operatorname{Tr}_{K/\mathbb Q}
(\mathcal O_K)$. Then
\[
                  g_H=q_2^2 t_k .
\]
Indeed, at $\ell\mid Q$ every conjugate of $-\delta$ is a square
in each completion of $K$ above $\ell$, by Hensel's lemma and
\eqref{eq:radicand} (at two, $-\delta\equiv1\bmod 8$).
The completions of $B_0$ there are thus the same as those of $K$.
At $d$ the field $K$ is unramified and $B_0/K$ is multiquadratic,
so the ramification is tame. Outside $Qd$ all conjugates of
$F$ are unramified. Since the integral trace is surjective in a
tamely ramified local extension, it follows that
$\operatorname{Tr}_{B_0/\mathbb Q}
(\mathcal O_{B_0})=t_k\mathbb Z$.

For $\ell\mid Qd$ put $a=v_\ell(q_2^2)$. The logarithm identifies
$1+\ell^a\mathcal O_{B_{0,v}}$ with $\ell^a\mathcal O_{B_{0,v}}$
at every $v\mid\ell$, since $a>1/(\ell-1)$, and it carries the norm
to the trace. The product of the local norm images is therefore
$1+\ell^{a+v_\ell(t_k)}\mathbb Z_\ell$. Outside $Qd$ the norms
of the unramified local units give all of $\mathbb Z_\ell^\times$.
By reciprocity these are the cyclotomic images of the ray units.
Each local unit acts trivially on roots of unity of order prime to
its residue characteristic, so these images vary independently.
Consequently $H\cap\mathbb Q^{\rm cyc}=\mathbb Q(\mu_{q_2^2t_k})$,
which gives the asserted order since $4\mid q_2^2$.

\emph{Step 4: weighted counts of split primes.}
Let $S_0$ be the set of primes dividing $Qd$. For a subset of $S_0$,
possibly
augmented by one prime $\ell\le\exp(V_0/1024)$ outside $S_0$, put
$h=g_H$ times the product of its elements and $J=H(\mu_h)$.
Complete splitting in $J$ tests the ray condition and $p\equiv1\bmod h$
on the same prime. We give $p$ the weight
$(1-8|\log p-V_0-1/8|)_+\log p$. The ray-class split-prime estimate on the fixed base
$B_0$\footnote{The relative-error statement with this tent and this
field-size condition is \nolinkurl{SplitPrimeWindows.lean},
lines 3094--3104, in \nolinkurl{grh/src/New/Reduction/Zeros}
at revision \texttt{79dc3cfd5ebb}.} gives the total weight of primes splitting in $J$ as
\[
 \frac{c_{\rm tent}e^{V_0}}{[J:\mathbb Q]}
           \bigl(1+O(e^{-V_0/72})\bigr),\qquad
 c_{\rm tent}=\int_0^{1/4}(1-8|z-1/8|)e^z\,dz .
\]
Indeed, ray-character orthogonality on $B_0$ has main density
$[B_0:\mathbb Q]/[J:\mathbb Q]$, and each split rational prime
gives $[B_0:\mathbb Q]$ degree-one primes. The contour estimate
uses the uniform half-plane for the characters on this fixed base
\cite[Corollary~1.2]{CuretonThorner}. Its conductor and degree
allowance here is
$[J:\mathbb Q](1+V_0+\log(N\mathfrak q\, h))\le e^{V_0/1000}$.
In fact $g_H=q_2^2t_k$ and the ray degree bound give
$\log g_H,\log[H:\mathbb Q]=O_P(\log x)$,
$\log h\le V_0/1024+O_P(\log x)$, and $L/\log x\to\infty$.

For a split prime put $r_p=(p-1)/g_H$. At $\ell\in S_0$, divisibility
of $r_p$ by $\ell$ imposes one further cyclotomic level, of relative
degree $\ell$. Inclusion--exclusion on $S_0$ thus retains the
fraction $\prod_{\ell\mid Qd}(1-1/\ell)=\varphi(Qd)/(Qd)$ of the
main term with $(r_p,Qd)=1$, and hence weight
$\gg_P e^{V_0}/[H:\mathbb Q]$.
Outside $S_0$ the further degree is $\ell-1$.
The same counts with one added prime show that, in the normalized
remaining weight, the probability of $\ell\mid r_p$ is at most
$9/(8(\ell-1))$ up to the exponential cutoff above.

\emph{Step 5: the two primes.}
We draw two primes independently with this weight. The chance of a
common divisor below the cutoff is at most
$\sum_{n\ge5}(9/(8(n-1)))^2<1/2$. For each first prime there are
$O(1)$ divisors that are primes above the cutoff, since
$\log r_p\le V_0+1$. For each such $\ell$, the progression
$p'\equiv1\bmod\ell$ contains $O(e^{V_0}/\ell+1)$ integers in
the window, each of weight $O(V_0)$. Its proportion is $o(1)$
uniformly by the lower bound on remaining weight. The expected sum
$\sum_{\ell\mid p-1}\log\ell/(\ell-1)$ is $O_P(1)$ by the same
probability bounds and the convergence of
$\sum_{\ell}\log\ell/(\ell-1)^2$.
Markov's inequality lets us bound this sum for both primes while
retaining a pair with coprime $r_p$. Since $r_p>1$ throughout,
the two primes are distinct. They have logarithms in $[10L,11L]$
and $\gcd(p_0-1,p_1-1)=g_H$.

\emph{Step 6: the elements above the two primes, and the third prime.}
For either prime take a generator $\beta\equiv1\bmod\mathfrak q$
of a prime above it in $B_0$, using complete splitting in $H$.
Let $\operatorname{Gal}(B_0/F)$ act on
$\operatorname{Gal}(B_0/\mathbb Q)$ by left multiplication.
A lift of CM conjugation on $F$ normalizes this subgroup and
has square in it. It exchanges the resulting orbits in pairs,
since an orbit it fixed would put the lift in the subgroup.
Multiplying the
$\sigma(\beta)$ over one orbit from each pair gives an integral
element of $F$ congruent to one modulo $q_2^2$. Its product with its
conjugate is $N_{B_0/\mathbb Q}\beta=p$. Multiplying the two
elements so obtained, one for each prime, gives $\bar\pi$ with
$p_0p_1=\pi\bar\pi$.

After fixing $M=p_0p_1$ and the weights, set
\[
 Z=m f^{-1}\sum_{\tau}\log\kappa_\tau
        +(m-1)\log\!\left(M\operatorname{rd}(E_j)/(2\pi)\right)
        -\tfrac{15}{2}L .
\]
Here $mL\le Z\le24mL$. The split-prime estimate at this center,
with the imposed congruence $N\equiv1\bmod q_2^2$, supplies a
prime splitting in $B_0$ with $Z\le\log N\le Z+W$. The logarithm
of the modulus is $O_P(\log x)$ and $W\le\sqrt L$. Since $q_1$
divides $q_2^2$, $N$ splits in $E_j$. Also $N\equiv1\bmod4$,
so $N$ is a sum of two squares and hence $N=\pi_N\bar\pi_N$ in
$\mathbb Z[i]\subset\mathcal O_{E_j}$.
The scale, weight and level choices are independent of the marked
derivative scalars. Equipping them with the specified $s_{j,\tau}$
gives the asserted source profile $S_P$.
\end{proof}

We now define the finite-place term of the determinant calculation.
At a
prime $v\mid p$ of $k$, let $e_v,f_v$ denote its ramification index
and residue degree. For $u=p^r$, $r\ge1$, write
\[
 w_v(r)=\tfrac12\left(1-
     {\bf1}_{f_v\mid r}\,\Re(\eta(v)^{r/f_v})/e_v\right),
\]
where the subtracted term is zero if $f_v\nmid r$. In the distinguished
row define $\kappa^*_{v,u}(\tau)=b$ if $f_v\mid r$ and there is a
place in $\Phi_b$ with coordinate $-u$ times the coordinate of $\tau$
modulo $q_1$. In all other cases, including the other rows, set
$\kappa^*_{v,u}(\tau)=a/x_1$. With $z_+=\max(z,0)$ the prime sum is
\[
 s_{\rm fin}(y,\tau)=
   \sum_{p^r\le a}\log p\,
       \left\langle 2w_v(r)
       \left(\frac{y}{p^r}-\kappa^*_{v,p^r}(\tau)\right)_+
       \right\rangle_p ,
\]
where the average uses the places of $k$. Finally, set
\begin{align*}
 s_{\rm main}&=a\left(\log a-\frac1f\sum_{\tau\in\Phi_j}\log\kappa_\tau
                          +\Re G_0(1)\right),\\
 \Delta_D&=\sum_{\tau\in\Phi_a}\bigl(s_{\rm fin}(a,\tau)-s_{\rm main}\bigr).
\end{align*}

\subsection{The two chains and the choice of columns}

The determinant method over $\mathbb Q$ is developed in
\cite{AlpogeGRH}. We describe the construction over $k$ and give in
full the arguments which differ from the rational case; those which
carry over unchanged are quoted from that work. In this subsection
we introduce the two chains of hermitian spaces and the spaces of
forms on their ends, fix the normalization of the Poincar\'e map,
state the Petersson estimates in that normalization, and carry out
the selection argument.

Put $t=5R$. The upper chain runs through the standard definite
spaces $X_i$ of rank $k_D+i(t+1)$. The lower chain runs through
spaces $Y_i$ of rank $R+it$ and of negative index
$\lfloor(m-i)/2\rfloor$ at each real place of $E_j^+$.
In particular, $Y_0$ has negative index $m/2$ and $Y_m$ is definite.
For $i<m$, a Gram matrix for $Y_i$ is the orthogonal sum of
the identity on $X_i$ and an antidiagonal block of size $m-1-i$,
with paired entries one and middle entry $-N$ when its size is odd.
At $i=m$, $Y_m$ is a codimension-one subspace of $X_m$.

Let $V_X$ be the space of forms on the definite source group
$U(X_0)$, in its class and Bessel coordinates, and let
$V_{\rm src}\subset V_X$ be the simultaneous kernel of the trace
operators at the terminal prime. The finite group $\bar G$ of level
changes at $p_0,p_1$ acts unitarily on the principal-level forms on
$U(Y_0)$. Its central orthogonal projector $e_0$ selects the
permitted local types. Write $V_T$ for the image of this projector,
and put
$d_X=\dim V_X$, $u=\dim V_{\rm src}$, $d_T=\dim V_T$.

We specify the normalization of the Poincar\'e map
$\mathcal P\colon V_X\to V_{\rm prin}(Y_0)$. At the finite places
we choose a skew idele $\delta_f$ generating the absolute different
of
$E_j$ locally. For the global skew element $\varpi$, the ratio
$\varpi/\delta_f$ is fixed by CM conjugation. We dilate the finite
Bessel lattice on its simple root coordinates by this ratio. This
allows the additive character on the integral lattice to be read
in the self-dual coordinates for $\delta_f$. At infinity we use the
full Bessel functions at the prescribed discrete-series types.
Write $v$ for the volume of the principal level, $w$ for the volume
of its intersection with the finite Bessel subgroup, and $\nu$ for
the covolume of the rational unipotent lattice in the real one.

In the Poincar\'e series we express the source form at each class
representative after the inverse central translation. For a
principal-level test form $y$, unfolding its Petersson pairing with
the series gives $v$ times a sum of orbital integrals. The Bessel
period at the point and covector of the real Bessel functions gives
$w$ times the same sum. The finite cosets give $v$ and $w$,
respectively, and the real integrals agree by the integral formula
for those functions. The unipotent cutoff has sum one on every
orbit, and the series converges absolutely. Thus multiplying the
covector by $v/w$ identifies the period map with the raw series
$\mathcal P$ on the whole source, by nondegeneracy of the Petersson
pairing. A change of finite frame by an integral $k_f$ normalizing
the principal level pulls back a test function
by $y(g)\mapsto y(k_f g k_f^{-1})$ and carries a residue translate
$s$ to $k_f^{-1}s k_f$. Returning to the original frame gives the
same period for each column. In particular the covector is fixed
before any twist, source form or translate is selected.

Put $P_*=(v\nu)^{-1/2}\mathcal P$. In these coordinates the
Petersson estimates for the datum over $k$ read
\begin{align}
 \|e_0P_*|_Z\|_{\rm HS}^2
     &\ge \dim Z-5d_X/b^4
                         &&(Z\subset V_{\rm src}),\nonumber\\
 \frac{d_T}{|\bar G|}\sum_{s\in\bar G}
        \|P_*^*sP_*\|_{\rm HS}^2
     &\le (1+9/b^4)d_X^2. \label{eq:period-moments}
\end{align}
Here $\|\cdot\|_{\rm HS}$ is the Hilbert--Schmidt norm. These
estimates are obtained as follows. In the
unfolded Gram operator the Bessel subgroup contributes the
identity. Its complement has squared Hilbert--Schmidt norm at most
$d_X/b^{12}$. The two omitted sets of local types have total
Plancherel share at most $b^{-8}$, and their projected mass on the
period is at most $4d_X/b^4$. These bounds give the first estimate
on restriction to $Z$. For the second, the function
$s\mapsto\|P_*^*sP_*\|_{\rm HS}^2$ is of positive type, being the
matrix coefficient of $P_*P_*^*$ under conjugation. Its unfolded
main term, summed over $\bar G$, is $d_X^2$ divided by the product
of the formal degree and the mass. The dimension estimate for $V_T$
bounds $d_T$ by this product times $|\bar G|$. Both calculations
use the unipotent covolume of the dilated lattice. The terminal
trace estimate gives $u\ge(1-b^{-8})d_X$.

We give the selection argument since the integral columns will
come from this particular source subspace. The argument chooses
translates greedily, and bounds the fraction of the target that is
still missing after each choice. Put $A_0=e_0P_*|_{V_{\rm src}}$,
and truncate the eigenvalues of $A_0A_0^*$ at one to form the
positive contraction $J_0$. Write $t_0=\operatorname{tr}J_0$.
Applying the first estimate to the source eigenspaces of $A_0^*A_0$
with eigenvalues below one gives
$u-5d_X/b^4\le t_0\le\min(u,d_T)$. Let $K$ be the average of
$sJ_0s^*$ over $\bar G$. Averaging $J_0\le e_0P_*P_*^*e_0$ bounds
$K$ by the compression to $V_T$ of the average of $sP_*P_*^*s^*$.
The trace of the square increases in positive order, and orthogonal
compression decreases the Hilbert--Schmidt norm. Expanding the
square of the last average and using \eqref{eq:period-moments}
therefore yields
\[
 0\le v_0:=d_T\operatorname{tr}(K^2)/t_0^2-1
         \le (1+9/b^4)d_X^2/t_0^2-1=O(b^{-4}).
\]

If the selected images have orthogonal complement projector $Q'$
of rank $q'd_T$, the next translate can add at least
$\operatorname{tr}(Q'K)$ dimensions. Indeed, the rank of
$Q'sJ_0s^*Q'$ dominates its trace, and its image lies in the
projection of the new columns. Subtracting the scalar parts of
$Q'$ and $K$ and applying the Cauchy--Schwarz inequality gives
$\operatorname{tr}(Q'K)\ge t_0(q'-\sqrt{q'(1-q')v_0})$.
Hence for the missing fraction $q_j$ after $j$ greedy choices,
\[
 \sqrt{q_j}\le \sqrt{v_0}+
        (1-\sqrt{v_0})(1-t_0/(2d_T))^j.
\]
To see the one-step inequality, for $q_j>v_0$ divide the bound for
$q_j-q_{j+1}$ by $\sqrt{q_j}+\sqrt{q_{j+1}}\le2\sqrt{q_j}$.
For $q_j\le v_0$ use monotonicity. Now take
$j=\lfloor(d_T/u)\log(1+2b^2)\rfloor$. Since $t_0/u=1-O(b^{-4})$
and $t_0\le d_T$, the exponential bound for the last power gives
$\sqrt{q_j}\le(\sqrt{\mathrm e/2}+o(1))/b<2/b$.
Removing repeated translates yields a set $\mathcal T$ with
\begin{equation}\label{eq:period-selection}
 |\mathcal T|u\le d_T\log(1+2b^2),\qquad
 \dim\sum_{s\in\mathcal T} e_0s\mathcal P(V_{\rm src})
       \ge(1-4/b^2)d_T .
\end{equation}
The spectral truncation has selected only group elements. Each
image in \eqref{eq:period-selection} is spanned by the images of
the original source lattice basis.

\subsection{The index of the integral source}

This subsection defines the index of one lattice in another at a
finite reading and records a formula for the cost of clearing a list
of columns into a sublattice. The lemma below then bounds the index of
the sublattice of the integral source that is used at an exceptional
reading, and the cost of the terminal integrality condition.

At a finite reading above $p$, let $O$ be its valuation ring,
with the valuation normalized so that $v(p)=1$. For full lattices
$S\subset M$ write
$\ell_p(M/S)=v(\det H)$, where the columns of $H$ are a basis of
$S$ in a basis of $M$. Over a discrete valuation ring this equals
the length of the quotient module divided by the absolute
ramification index. The definition by the determinant also applies
at a nondiscrete reading, and it is invariant under extension of the
valued field. Let $M_0$ be the
integral lattice in $V_X$ and put $M_{\rm src}=M_0\cap V_{\rm src}$.

We record how this index acts on a particular list of columns.
Let $B$ be their coordinate matrix in $M$. We say that an integral
square matrix $C$ clears the list into $S$ if $BC$ has columns in $S$.
Write $I_d(H,B)$ for the ideal of maximal minors of the augmented
matrix $[H\ B]$, with $d=\operatorname{rank}M$. Then
\begin{equation}\label{eq:list-clearing-index}
 \min_C v(\det C)=v(\det H)-v\bigl(I_d(H,B)\bigr)
                  \le \ell_p(M/S).
\end{equation}
To prove this, we diagonalize $H^{-1}B$ by integral invertible row
and column operations, which is possible because at each step an
entry of least valuation divides all the remaining entries. For each
nonzero diagonal entry $s$, the
corresponding coefficient of a column combination must lie in
$O\cap s^{-1}O$. A basis of these allowable combinations attains
the minimum $\sum_s\max(0,-v(s))$, and it does so also for a
dependent list.
On the other hand, the maximal minors of $[1_d\ H^{-1}B]$ generate
the ideal of all
minors of $H^{-1}B$, including the empty minor $1$. The valuation
of this ideal is $\sum_s\min(0,v(s))$. Multiplying by $H$ proves the
formula.

\begin{lemma}\label{lem:source-index}
At an exceptional reading with first return $h$, the sublattice
$S_p=Y^mM_{\rm src}+p^{z_p}M_{\rm src}$ of
Section~\ref{sec:inputs} satisfies
\begin{equation}\label{eq:cycle-colength}
 \ell_p(M_{\rm src}/S_p)
     \le \frac{d_X}{h}\left(\frac{2fa}{p}+\frac1{m^2}\right).
\end{equation}
At $p=N$, imposing the terminal integrality condition costs at most
$d_Xmfb$.
\end{lemma}

\begin{proof}
The proof has three parts. We first prove the colength bound on the
full integral lattice, by applying the split Hecke elementary-divisor
estimate to each Frobenius cycle and then multiplying the operators.
We then pass to the source lattice by means of the terminal scalar
translations. Finally we treat the terminal integrality condition.

For a chosen prime $w$ let $s_w=d_w/h$ and $P_h=p^h$. If $\tau$
is a long row at $w$, the $s_w$ rows at $w,\bar w$ are
$(c g^h)^i\tau$, where $g$ is the arithmetic Frobenius and $c$ is
conjugation.
We compose the odd-indexed embeddings with $c$ on the argument.
The resulting maps of $\mathcal O_{E,w}$ all induce $w$, and each
is the $P_h$th power of its predecessor modulo $p$. This congruence
holds modulo $p$ before extending coefficients because $E_w$ is
unramified. The residue field has size $P_h^{s_w}$. There are $s_w/2$
rows on each side, and the source representation on these rows is
the tensor product of the degree-$a$ symmetric powers in $k_D$
variables, with the dual action on the opposite side.

We now set up the split Hecke elementary-divisor estimate for this
Frobenius cycle. In that estimate,
let $A$ be the map that reconstructs a form from its integral class
and weight
coordinates. Class representatives integral above $p$ identify its
image with $M_0$. In those coordinates the neighbors give the edge
operator $T_{\rm edge}$, including the scaling, so that
$Y_w A=A T_{\rm edge}$.
The cycle length is $s_w$, the step on its residue embeddings is the
$P_h$-power map, and only the level at $w$ must contain the maximal
compact subgroup.
In the normalization $Y_w=p^{a s_w/2}T_w$%
\footnote{The single-cycle length estimate is
\nolinkurl{ElementaryDivisorTheorem.lean}, line 1420, in
\nolinkurl{grh/src/New/UpperBound/ElementaryDivisors}.
The integral Hecke realization and its product are in
\nolinkurl{grh/src/New/UpperBound/Divisibility/HeckeEdges.lean},
lines 841 and 989, at revision \texttt{79dc3cfd5ebb}.} the estimate gives, for
$\theta=(m^2 f)^{-1}$ and $r=r_p$,
\[
 \frac{\ell_p(M_0/(Y_wM_0+p^{z_p}M_0))}{d_X}
 \le (1+\theta/60)s_w a
       \left(\frac1{2 P_h^{2r}}+\frac{r}{k_D P_h}\right)+\theta z_p .
\]
Here the tensor factors off the pair contribute integral invertible
changes of basis.

We check the hypotheses of the estimate. To apply it to the class
coordinates,
one needs a free source level containing the maximal compact
subgroup at $w$.
As to freeness, the two principal reductions have distinct residue
characteristics.
A finite stabilizer in both congruence kernels is a group of prime
power order for each of these characteristics, and hence is trivial.
As to the compact subgroup, the defining congruences are supported
at $p_0,p_1,N$, all larger
than $x_1$, so the level contains the required compact subgroup.
The large-degree inequalities for the estimate hold uniformly:
we have
$2r\le k_D$, $(2s_w^2 k_D a)^2\le p^m$ and
$18s_w^3k_D^3h P_h^{2r}/\theta\le a$ for large $x$.
Indeed, $h\le r$, $r=O(\log m)$ and $\log a=o(m)$.
For $r=1$ one has $P_h^{2r}=p^2\le x_1^2$.
For $r>1$ one has $p<m$ and $p^r<mp$, hence
$\log(P_h^{2r})=O((\log m)^2)$. In both cases $P_h^{2r}\le\sqrt b$
for large $x$, while the remaining factors are polynomial in $x$.

Since $m\le p^r$ and $rm\le k_D$, the term in parentheses is
at most $3/(2mp)$. We next multiply the operators. Suppose that a
list
already lies in $F M_0+p^{z_p}M_0$ for a prefix $F$. Choose
preimages under $F$ modulo $p^{z_p}M_0$. Clearing the list of these
preimages into
$Y_wM_0+p^{z_p}M_0$ clears the given list into
$F Y_w M_0+p^{z_p}M_0$ by the same matrix. The determinant
valuations therefore add over the factors. We apply this to a basis
of $M_0$ and to the product for $Y^m$. With $e_w'=a s_w/2$, the
normalized colength per dimension is at most
\[
 (1+\theta/60)\frac{3}{p}\sum_{w\in\mathscr W} e_w'
              +m|\mathscr W|\theta z_p .
\]
Disjoint prime pairs use at most $2f$ embeddings, so
$\sum_w d_w\le f$ and $h\sum_w e_w'\le af/2$. Moreover, $m\mid d_w$
and $h$ is odd, whence $m\mid s_w$ and $hm|\mathscr W|\le f$.
Using $z_p\le2mfa/p+1$ proves \eqref{eq:cycle-colength} on $M_0$:
the coefficient of $fa/(hp)$ is at most $61/40+2/m\le2$.

For the integral trace conditions, let $C_v$ be the cyclic group of
terminal scalar translations at $v\mid\pi_N$, with generator $z_v$
of order $N-1$ modulo the source level. Since their supports are
disjoint, these groups
give an action of $C=\prod_v C_v$ on the source classes. Removing
the terminal row condition retains the two principal reductions,
so the larger level still has trivial stabilizers. It follows that
$C$ acts freely: a scalar fixing a class would give a rational
stabilizer in the larger level, and hence would already be in the
source level. Taking representatives along each orbit by these
translations identifies the lattice of that orbit with a copy of
$O[C]$ tensored
with the integral weight lattice, where $O$ is the coefficient ring.
On $O[C_v]$ the trace $\sum_i z_v^i$ has kernel the augmentation
ideal $(1-z_v)O[C_v]$. Augmentation is split over $O$, so tensoring
these decompositions gives
\[
 M_{\rm src}=\prod_{v\mid\pi_N}(1-z_v)M_0 .
\]
The product commutes with $Y$ and maps the full-lattice quotient
onto $M_{\rm src}/S_p$. This proves \eqref{eq:cycle-colength},
including when $p\mid N-1$.

It remains to treat the terminal integrality condition.
At $N$ let $L$ and $L^\vee$ denote the modules of source forms
integral on the terminal row lattice and its dual, respectively.
The required sublattice is $S_N=M_{\rm src}\cap(U_N^{m/2})^{-1}L$.
In representatives
adapted to that lattice and its dual, passing from the dual to the
row lattice multiplies each weight coordinate by $N$ to its degree
in the last variable. Permutation of the $k_D$ variables preserves
the sum of these degrees, so for a basis over all classes the sum
in the last variable is $d_X|\Phi_a|a/k_D$. Since $M_0\subset L^\vee$
and $U_N L\subset L^\vee$, we may clear a list from $M_{\rm src}$
into $L$,
apply $U_N$, and clear again after each of the $m/2$ applications.
By linearity the product of these clearing matrices takes the
original list into $S_N$. The determinant of this product costs at
most
$(1+m/2)d_X|\Phi_a|a/k_D\le d_X mfb$, since $a=xb$, $x\le k_D$
and $|\Phi_a|\le f$.
\end{proof}

\subsection{Regular twists and the lower determinant}

This subsection prepares and proves the bound for the lower
determinant. We first fix a convention for the height of a family of
numbers indexed by finite readings. We then select the twists and
bound the denominators that arise in the projections. The subsection
ends with the lemma on the inverse determinant ratio of the lower
chain.

We use $U=faL^3$, $V=faL^4$ and $\beta_D=U/(mk_D)$.
For a family of numbers $z_\iota$ indexed by finite readings, write
$h((z_\iota)_\iota)\le C$ if there are a number field $K\subset\mathbb C$,
a common multiplier $H\in\mathbb C^\times$ and real tables $\alpha,\lambda$ on
the embeddings and finite places of $K$, respectively, such that
\[
 |\sigma H|\le \exp(\alpha_{\sigma|K}),\quad
 |\iota(H z_\iota)|_\ell\le \exp(\lambda_w),\quad
 \langle\alpha\rangle_\infty+\sum_{\ell\in T}\langle\lambda\rangle_\ell\le C .
\]
The bounds are to hold at every prolongation, with $w$ induced by
$\iota$,
and for every finite set $T$ of primes. Here $\lambda_w$ is in logarithmic
units. Height bounds add under multiplication: one takes products of
the multipliers and passes to a compositum. A factor which is an
$\ell$-adic unit at every corresponding reading has cost zero.
These conventions permit a negative upper bound for a varying family.

For each $\ell$-adic reading $\iota$ choose a tame anticyclotomic
twist $\vartheta_\iota$ whose first $m$ powers have the same
ramification set, disjoint from $\ell$. The selection is simultaneous
for all these powers and for the finite list of main eigensummands
at the
original level. The Selmer estimate for the
denominator of the projection onto lifts uses the odd classes
with $0\le e<5R$. Proposition~\ref{prop:odd-length} charges at
most $5R\log X$ for their total contribution. Indeed, the
lengths per prime are divided by the ramification index of $O$
before summing against $\log\ell$. In particular
$q_1d+5R+3\le x^{13}$ on these scales, so $\log X\le x^{O_P(1)}$ for
all sufficiently large $x$. Together with the integral jet bound,
this is
the odd-class allowance in the simultaneous twist estimate.

The remaining denominators arise in projection at the raised level.
At a fixed reading and
on a fixed main summand, the integral Hecke algebra of the raised
level acts on the family of Galois lattices. The first-order
congruences with the summand are measured by cocycles satisfying
the trace relations of that family and vanishing at the selected
tame generators. Imposing the crystalline conditions above $\ell$
gives a submodule bounded in length by the crystalline Selmer
group. The quotient has length bounded by the sum of the local
crystalline defects, by restriction to the local conditions.
These two bounds apply to the full family of systems at the
raised level. At the original level one applies the simultaneous twisting
theorem to the finite list of main summands and character columns.
At each fixed reading it gives one twist whose first $m$ powers satisfy the stated
Selmer and inverse critical-value bounds for that list.%
\footnote{See \nolinkurl{grh/src/New/Congruences/FitTwistsExist.lean},
lines 705--723 and 1085--1095, at revision \texttt{79dc3cfd5ebb},
for the finite-list statement and its regular-family application.} In the projection estimate the
crystalline defect of the main summand and those of its character
columns occur in one sum, divided by the rank of the main summand.

For the size comparison, write $H$ for the polynomially bounded
offset in the local Hodge weights. The local defect estimate in the
projection argument, summed over the coefficient primes with lengths
normalized by their ramification indices, is
\[
 \ll f\,\frac{m}{k_D}
 \left(b\log M+\log((2b)!)+
    H^3\!\!\sum_{b-30H^3<u\le b+30H^3}\!\!\log u\right).
\]
The factorial costs $O(bL)$, and the short interval contributes
$O(H^6 L)=o(b)$. Relative to the allowance $faL^3/(mk_D)$ the
whole expression is $O(m^2/(xL^2))=o(1)$. The other terms,
including $5R\log X$, the class-number term and the logarithm
of the level group order, are polynomial in $x$ and $L$ for
fixed $P$. They too fit in this allowance, since $b$ exceeds every
fixed power of $x$.

Thus, for each $1\le i\le m$, there are
logarithmic denominator bounds $\beta_{i,\ell}$ with
$\sum_{\ell\in T}\beta_{i,\ell}\le\beta_D$ on every finite set of
primes. On a lift range of dimension $d_T$ the clearing operator
has $\ell$-adic log determinant at least $-d_T R\beta_{i,\ell}$.
This operator takes the projections of integral forms orthogonal to
the
extraneous Hecke eigenspaces into the integral lattice. On a
rank-one lift line the pairing of two such projected test forms
has $\ell$-adic log norm at most $\beta_{i,\ell}$. The selected
twist also gives height at most $x_1$ for the inverse ratios of
the ramified critical pairs used below, for either sign of each
of its first $m$ powers.

Set
\[
 s_\infty(h)=\log(h!)+h\log(M/\Omega_j),\qquad
 D_\kappa=\sum_\tau
    \bigl(s_\infty(\kappa_\tau)-s_{\rm fin}(\kappa_\tau,\tau)\bigr),
 \qquad \mathcal A=mk_D D_\kappa .
\]
Write $\Theta_\vartheta$ for the lower chain on $V_T$ and
$Z(\vartheta)=\det(\Theta_\vartheta^*\Theta_\vartheta)$.

The next lemma bounds the height of the inverse determinant ratio
over the family of selected twists. It is the lower bound for the
determinant.

\begin{lemma}\label{lem:chain-height}
On the selected family,
\[
 h\bigl((Z(1)/Z(\vartheta_\iota))_\iota\bigr)
       \le d_T(b+V-\mathcal A).
\]
\end{lemma}

\begin{proof}
We first prove the corresponding bound for each single theta lift.
For this we express the single-lift determinant through a scalar
that is a product of critical ratios, and we bound the height of
the inverse of that scalar pair by pair. The full chain is then
reduced to the single lifts by a triangular exchange.

For $1\le i\le m$ let $T_i(\xi)$ be the single theta lift on the
good forms of the rank-$R$ space $W_i$ to the definite space of rank
$R+t$, at twist $\xi$. Its source has dimension $d_T$. Put
$Z_i(\xi)=\det(T_i(\xi)^*T_i(\xi))$. The comparison operator
$U_i(\xi)$ in the exchange calculation for these CM spaces
is a positive multiple of the gluing map composed with
its adjoint. Expanding in a frame of integral tuples expresses it as
a sum of rank-one operators preserving integrality at the admissible
finite readings. Write
$B_i(\xi)$ for the determinant of its orthogonal compression to
the lift range. The three exchanges give
\[
 T_i(\xi)^*U_i(\xi)T_i(\xi)=r_i(\xi)P_i,\qquad
 Z_i(\xi)B_i(\xi)=r_i(\xi)^{d_T}\det P_i .
\]
Here $P_i$ is positive definite and independent of $\xi$, and
$r_i(1)=1$. The second equality follows by inserting the projection
onto the range between $T_i(\xi)^*$ and $U_i(\xi)$ and using the
isomorphism from the source to that range. The first two exchanges
produce one fixed theta lift from $U(m)$ to $U(2m,m)$. Pairing it
with the remaining kernel accounts for the third critical-value
product in $r_i(\xi)$.

More explicitly, $r_i(\xi)$ is, up to a power of the norm of the
auxiliary modulus, the square of a product of ratios
\[
       \frac{|L^{T_\xi}(z,(\nu\xi^{\,\pm1})^{-1})|}
            {|L^{T_1}(z,\nu^{-1})|}.
\]
The two products omit the chosen level places and their conjugates.
The numerator also omits the auxiliary places and their conjugates.
In the product for the lift character the
integers $7m/2<z\le 7m/2+k_D/2$ give $k_D/2$ main pairs.
The remaining $7m/2$ integers and the two lists ending at $m$ and
$m/2$ give $5m$ further ramified pairs. The inverse ratios of these
ramified pairs
cost at most $x_1$ apiece at $\xi=\vartheta_\iota^i$.

We turn to the main pairs.
For a main pair the rank-one inner product formula expresses the
ratio, up to an auxiliary norm power, as the quotient of squared
norms of character lifts to $U(2z)$. Write $u_\xi$ for this line
generator with the marked scalar at its marginal $l$, and $\Pi_\xi$
for projection to its line. The same scalar occurs at $\xi$ and at
$1$. For test forms $\Xi,\Xi'$ one has
\[
 \langle\Pi_\xi\Xi,\Pi_\xi\Xi'\rangle
   =\frac{\langle\Xi,u_\xi\rangle\langle u_\xi,\Xi'\rangle}
                {\|u_\xi\|^2}.
\]

To bound the numerator from below at $\iota$, decompose the $2z$
coordinates into blocks of sizes $12,4,4,2z-20$. The first block
supplies
the coefficient of Proposition~\ref{prop:lower-coefficient}. A
character-weighted average over the finite classes of $U(1)$ retains
at least its norm at $\iota$, since the sum of the normalized
Fourier coefficients recovers the value at the identity. The
second block supplies the critical ratio at $z=2$ of a character
with zero jet degree. On the last two blocks factor the chosen
Fourier character as $\psi=\psi_3\psi_1$. The product of the two
zero-degree factors, taken over all such factorizations, uses every
character once in each block. Some factorization therefore gives
at least the local norm of their common geometric mean, independent
of $\psi$.

Let $L_2$ be the untwisted integral algebraic part of the
rank-four companion. If there are $h_0$ tame characters, choose
$L_*$ whose $h_0$th power is the product, over these characters,
of the integral algebraic parts for the last two blocks.
At each extended reading the norm of $L_*$ is the geometric mean
just used. Put $c_0=tL_2L_*$,
where $t$ is the scalar of Proposition~\ref{prop:lower-coefficient}
for this marginal. For the chosen reading $\iota$ over $p$ set
$\xi=\vartheta_\iota^i$, and write $\beta(\xi)$ for the companion
ratio, the quotient of the twisted and untwisted absolute
$L$-values. Apply the coefficient bound at $\iota$ and at
$\iota\circ c$ to this same $\xi$. Its modulus is prime to $p$ at
both readings. Each application chooses its own coefficient,
indicator and test vector in the space for $\xi$. With $w,w^c$
the restrictions of the two readings to the averaging field,
Hermitian symmetry and $\overline{\beta(\xi)}=\beta(\xi)$ give
\[
 \big|\iota(\langle\Xi,u_\xi\rangle\langle u_\xi,\Xi'\rangle)\big|_p
 \ \ge\
 \big|\iota(c_0\overline{c_0}\,\beta(\xi)^2)\big|_p
             p^{-h_w-h_{w^c}} .
\]
On the compositum of the averaging field and its conjugate,
conjugation permutes the places above $p$ preserving their local
degrees. The two exponents therefore contribute $2\langle h\rangle_p$
to the mean. The two bounds at infinity for $c_0\overline{c_0}$
add in the same way.

For clarity, we list the terms in the height of the inverse main
ratio:
\begin{align*}
 &x^{33}+8f-\sum_\tau s_\infty(l_\tau)
                    &&\text{from the untwisted squared norm},\\
 &\beta_D+2x_1       &&\text{from the line projection and the two ratios at }2,\\
 &\sum_\tau s_{\rm fin}(\kappa_\tau,\tau)
            +2(\beta_D/L+3x^{34}) &&\text{from the two test pairings}.
\end{align*}
The first estimate compares the untwisted lift with a zero-degree
lift of the same rank. The Fock monomial contributes the row factorials.
In the quotient by the flat norm, the common-target formula of
Section~\ref{sec:inputs} contributes the product of the two absolute
scales. Its mean logarithm at each mark, including the level, is
$\log M-\log\Omega_j$ by \eqref{eq:paired-scales}. The last estimate uses
\eqref{eq:lower-budget}, with the zero-degree class-sum factors
costing at most $3x^{34}$ per test in the CM lift estimate. Since
$l_\tau\ge\kappa_\tau$ and $M>\Omega_j$,
the sum of the three bounds is at most $6\beta_D-D_\kappa$ for
large $x$. Squaring the $k_D/2$ main factors therefore gives
\[
 h\bigl((r_i(\vartheta_\iota^i)^{-1})_\iota\bigr)
       \le k_D(6\beta_D-D_\kappa)+10mx_1 .
\]

It remains to bound the compression determinants.
At the trivial twist the conjugate norm estimate for the gluing
operator bounds the mean log modulus of $B_i(1)$ by
$3d_T fmbL^2$. At a finite reading the operator followed by
the cleared projection preserves the integral lattice on the
lift range. Its determinant is integral there, so that
$\log|\iota B_i(\vartheta_\iota^i)|_\ell\le d_T R\beta_{i,\ell}$.
Dividing the two compression identities and taking $B_i(1)$ as
the multiplier for the family $B_i(\vartheta_\iota^i)/B_i(1)$ gives
\begin{align*}
 h\bigl((Z_i(1)/Z_i(\vartheta_\iota^i))_\iota\bigr)
 &\le d_T\{3fmbL^2+R\beta_D+k_D(6\beta_D-D_\kappa)+10mx_1\}\\
 &\le d_T(V/m-k_DD_\kappa).
\end{align*}
Indeed, $V/m=k_DL\beta_D$, $R/k_D\to1$, $m^2/x\le4$ and
$x_1=\exp(O(L^{1/6}))$.

For the full chain, passing an adjoint across a lift exchanges the
two end blocks of an interval in the triangular array of lifts.
Doing so successively leaves the product of the $m$ single-lift
Rallis operators. Each pair $1\le i<i'\le m$ occurs once and
contributes a scalar $q_{ii'}(\vartheta)$ from the quotient of
the corresponding lift characters, twisted by $\vartheta^{i'-i}$.
Its expression contains $t$ critical ratios. The finite factors
of the single-lift inner products at the auxiliary places are the
same for the first $m$ powers. They cancel on taking determinants
and dividing by the single-lift determinants. Thus, for a fixed
integer $e$ and auxiliary modulus of norm $N_\vartheta$,
\begin{equation}\label{eq:chain-exchange}
 \frac{Z(1)}{Z(\vartheta)}
   =\left(N_\vartheta^{e/2}\prod_{i<i'}q_{ii'}(\vartheta)\right)^{-d_T}
       \prod_{i=1}^m\frac{Z_i(1)}{Z_i(\vartheta^i)} .
\end{equation}
The triangular exchange also gives injectivity of the chain from
injectivity of its first lift in each row.
The norm power has cost zero at $\iota$. The inverse scalar in
parentheses has height at most $m^2t x_1\le b$. Summing the
$m$ single-lift bounds now proves the claim.
\end{proof}

\subsection{The comparison on the selected columns}

The first proposition of this subsection compares the upper and the
lower bound for the determinant of the selected columns. The second
deduces from it a one-sided estimate for the smoothed prime sum.

\begin{proposition}\label{prop:det-comparison}
Let $S_P$ be the profile of primitive marked derivatives fixed in
Section~\ref{sec:inputs}. For every sufficiently large integer $x$
there is a datum $D$ at length $x$ with this profile for which
\begin{equation}\label{eq:star-estimate}
 m\Delta_D\le faL^5,\qquad
 L\le 2\exp\!\left(6\sqrt{100Qd+2}\sqrt{\log x\log\log x}\right).
\end{equation}
\end{proposition}

\begin{proof}
The proof has several stages. We first fix the datum and define the
column maps, which involve a scalar constructed by Minkowski's box
theorem. We then bound the selected columns at the infinite places
and clear them at the finite readings. After completing the columns
to a basis by auxiliary forms, we apply the product formula to the
Gram determinant of the lifts. Finally we bound the finite index and
eliminate it together with the archimedean bound.

\emph{Step 1: the datum and the column maps.}
We take the datum supplied by Lemma~\ref{lem:admissible-choice}.
If the conjugate estimates start at stage $j_0(P)$, we take $x$ large
enough that $\log x\ge j_0(P)$. Then \eqref{eq:data-scales} places
this datum in the range of those estimates, on the same profile $S_P$.

Choose $\mathcal T$ as in \eqref{eq:period-selection}.
For every permitted twist $\vartheta$
and every $\phi\in V_{\rm src}$, the seesaw identity has the form
\[
    \Theta_{\vartheta}^{\rm low}(\mathcal P\phi)
       = H_{\rm ss}\,\Theta_{\vartheta}^{\rm comp}(\Psi_\vartheta,\phi).
\]
Here $\Psi_\vartheta$ is the finite linear combination of translates
in the composite lift, and the scalar $H_{\rm ss}$ is independent of
$\phi,\vartheta$. This scalar is nonzero. Indeed, if it were zero,
then by equivariance the untwisted lower lift would kill every
projected translate. But that lift is injective on $V_T$, whereas
by \eqref{eq:period-selection} the projected translates span a space
of positive dimension. Hence $H_{\rm ss}\ne0$. For
$s\in\mathcal T$ we take the column map
\[
     N_s\phi=c_{\rm loc}\,|\bar G|\, e_0 s\,
                           \mathcal P(H_{\rm ss}^{-1}\phi).
\]
Here $c_{\rm loc}$ is a scalar that converts the divisibility at the
finite places into a bound at the infinite places.

\emph{Step 2: construction of the scalar.}
To construct $c_{\rm loc}$, put
$K_0=(F^{\rm nor})^+$, the maximal real field of the normal closure
of $F$. By the Frobenius-coset calculation in
Section~\ref{sec:inputs}, the predicted gain at a reading descends
to its place $w$ of $K_0$. We write $g_w$ for this gain, with
$v_w(p)=1$. The divisibility estimate gives a single error
$\varepsilon_p$ at $p$, which includes the full loss
\eqref{eq:fixed-column-error} at the fixed nonsplit primes $p\mid q_1$.
For each reading $\iota$ above $w$ it also gives a source sublattice
$S_\iota$ with the colength bound of Lemma~\ref{lem:source-index}
at the exceptional and terminal primes. On $S_\iota$ the bound
$g_w-\varepsilon_p$ holds for every supported chain tensor of
every permitted twist of conductor prime to $p$.

We take $t_w=\lfloor g_w-\varepsilon_p\rfloor$. As support we use
the primes below $x_1$ that do not split completely in $F$, together
with $N$. Outside this support both $g_w$ and $\varepsilon_p$ vanish,
so that $t_w=0$ there. We form the fractional ideal
$\mathfrak a=\prod_{w\mid p}\mathfrak p_w^{-e_w t_w}$,
where the product ranges over this support. In the real embeddings
its covolume is $|\operatorname{disc}K_0|^{1/2}N\mathfrak a$.
Minkowski's box theorem therefore gives
$0\ne c_{\rm loc}\in\mathfrak a$ with
\begin{equation}\label{eq:gain-scalar}
 v_w(c_{\rm loc})\ge-t_w,\qquad
 \log|\sigma c_{\rm loc}|\le
 \tfrac12\log\operatorname{rd}(K_0)
      -\sum_p\langle t_w\rangle_p\log p
 \quad(\sigma:K_0\hookrightarrow\mathbb R).
\end{equation}
For the boundary case we take boxes of radius $(1+\epsilon)$ times
the covolume to the power $1/[K_0:\mathbb Q]$. Minkowski's theorem
gives a nonzero ideal point in such a box for each $\epsilon>0$.
Finiteness in the first closed box gives one that survives as
$\epsilon\downarrow0$.

For a tested entry $z$ on $S_\iota$, the valuation at that
reading restricts to $v_w$ on $K_0$. Thus
$v_\iota(c_{\rm loc}z)\ge g_w-\varepsilon_p-t_w\ge0$,
and this holds also when $g_w-\varepsilon_p<0$. The ideal norm gives
the sum in \eqref{eq:gain-scalar} with the local degrees $e_w f_w$.
Rounding loses at most $\sum_{p<x_1}\log p+\log N\le b$
for large $x$. The same $c_{\rm loc}$ acts on all selected
columns for all permitted translates and twists, including readings
at which the local gain vanishes.

The field in this construction matters already at $p\mid q_1$.
If a scalar lies in the normal closure of $k$, its normalized
valuation is constant above each prime of that field. To belong to
$\mathfrak a$, such a scalar must therefore satisfy the most
restrictive inequality on the fiber. Each such fiber contains a
reading at which the distinguished mark has no exits, as shown after
\eqref{eq:fixed-mean}. There $g_w=0$, since all the clipped terms
involve that mark. The contracted ideal thus imposes
$v_w(c_{\rm loc})\ge-\lfloor-\varepsilon_p\rfloor$ on the whole
fiber. Working in $K_0$, on the other hand, retains the positive
contributions at the other readings in the ideal norm.

We now give an example in which the scalar generates the reading
field. Take \(k=\mathbf Q(\zeta_7)^+\) and fix an admissible parameter.
The prime \(7\) is totally ramified in \(k\) and splits in the
quadratic extension \(F/k\) at the unique place above it.
The four primes of \(K_0\) above \(7\) correspond to the signs of
the three conjugate radicals, modulo simultaneous reversal.
The relative sign group acts regularly on these four primes.
The cyclic group of order three permutes the radical coordinates
and cycles the three nonidentity relative sign changes. Hence
\(\operatorname{Gal}(K_0/\mathbf Q)\) acts on the four primes as
\(A_4\).

At each positive Frobenius step all three base embeddings occur
with weight \(1/3\). Relative to the distinguished mark, the number
of opposite signs is \(0,1,1,2\) at the four primes. Write \(C\)
for the clipped gain per opposite sign and \(A=\#\Phi_a\).
The long rows at the first step alone give
\[
  C\ \ge\ \frac{m A}{3}\left(\frac a7-\frac a{x_1}\right)_+ .
\]
Indeed multiplying a unit cyclotomic coordinate by \(-7\) gives
a nonunit, so the partner test selects the weight \(a/x_1\).
The four rounded
exponents are \(t_0,t_1,t_1,t_2\), where
\(t_j=\lfloor jC-\varepsilon_7\rfloor\). Consecutive levels differ
by at least \(\lfloor C\rfloor\).

For a subfield \(B\subsetneq K_0\), its fixing subgroup moves
at least one of the two extreme primes, since the only even
permutation of four letters fixing both is the identity.
Contraction replaces each exponent by the minimum on its orbit.
The four primes have equal local degree. Thus contraction increases
the logarithm of the absolute ideal norm divided by the field
degree by at least \(\lfloor C\rfloor\log(7)/4\) at this prime
alone. At every other prime it can only increase this quantity.
For any nonzero scalar in the contracted ideal, the logarithm
of its largest archimedean absolute value is at least that
normalized logarithmic norm, by the product formula. The Minkowski box bound
over \(K_0\) exceeds the original normalized logarithmic norm by
only a constant depending on \(K_0\). Since \(C\) tends to infinity
along the selected data, every scalar in that box satisfying the
prescribed finite inequalities generates \(K_0\) for all
sufficiently large \(x\).

\emph{Step 3: the selected columns at the infinite and finite places.}
For an $m$-fold twist $\vartheta$, let $\widetilde t_\vartheta$ denote
the first-block lift of $t\in\bar G$ at the terminal group, and $\rho$
right translation on its algebraic forms. Expanding the projector
and commuting translation through the lower chain gives, on $V_{\rm src}$,
\[
 \Theta_\vartheta(N_s\phi)
 =c_{\rm loc}|\bar G|\sum_{t\in\bar G}e_0(t)\,
   \rho(\widetilde t_\vartheta)\rho(\widetilde s_\vartheta)
   \Theta^{\rm comp}_\vartheta(\Psi_\vartheta,\phi).
\]
Here $H_{\rm ss}$ cancels against the inverse in $N_s$. Right
translation preserves the integral gauge, and $|\bar G|e_0(t)$ is
an algebraic integer by the character formula for the projector.
Since the scalar factors are nonzero, the range of $N_s$ is
$e_0s\mathcal P(V_{\rm src})$.

The conjugate vacuum and jet estimates
give a spanning set of globally integral source forms $\phi$, a number
field $K$, and real numbers $A_\tau$ indexed by its complex embeddings.
For every such $\phi$, every $s\in\mathcal T$, and every automorphism
$\sigma$ of $\mathbb C$, the untwisted lifted column satisfies
\[
 \|\Theta_1(N_s\phi)\|_\sigma^2\le \exp(A_{\sigma|K}),\qquad
 [K:\mathbb Q]^{-1}\sum_{\tau:K\hookrightarrow\mathbb C} A_\tau
          \le \mathcal A-m\Delta_D+V .
\]
From these images we choose a basis of the sum of the ranges.

We now clear this basis at the finite places. Fix a
finite reading $\iota$ above $p$ and group the chosen columns by their
translate $s$. The translation formula sends $S_\iota$ into the target
lattice of vectors integral under every lift of conductor prime to $p$.
In each nonempty group \eqref{eq:list-clearing-index} gives an integral
matrix taking its list of preimages into $S_\iota$, with determinant
of valuation at most the source bound. Applying $N_s$ to the row
combinations clears the columns of that group. The block diagonal
matrix therefore clears the selected basis at a cost of at most
$|\mathcal T|$ times the source bound. The same matrix serves for
every permitted twist at $\iota$.

One can also read the exact infimum of the common clearing cost
from the lifted columns. Write $h$ for their number. We form a set
$\mathcal R$ of rows of length $h$ by taking the identity rows
and, for each permitted twist, the coordinates of its $h$ lifted
columns at class representatives integral above $p$, one row per
class and Weyl coordinate. At these representatives the gauge is
the coordinate maximum, and rational equivariance and the unit-valued
level character recover the gauge at every point. Thus a matrix
$C$ clears all the columns precisely when $rC$ is integral for
every $r\in\mathcal R$; the identity rows impose the integrality of
$C$ itself. If $H$ ranges over nonsingular matrices of $h$ such
rows, then
\[
 \inf_C v(\det C)=\sup_H\bigl(-v(\det H)\bigr)=:\gamma .
\]
Indeed $HC$ is integral, and the block matrix above gives a finite
upper bound for $\gamma$. For any positive $\epsilon$ in the
value group, choose $H$ with $v(\det H)<-\gamma+\epsilon$.
Cramer's rule then gives $v((rH^{-1})_j)>-\epsilon$ for every
nonzero entry, since each numerator is another row determinant.
If $v(t)=\epsilon$, the matrix $tH^{-1}$ therefore clears every row
at cost at most $\gamma+h\epsilon$. The reading admits arbitrarily
small positive valuations. Consequently any budget strictly
below $\gamma$ already fails on at most $h$ twists. If
$-v(\det H)=\gamma$, the matrix $H^{-1}$ attains the infimum.

\emph{Step 4: the upper bound at the infinite places.}
Write $r'$ for the number of columns selected. The common main term
$\mathcal A$ is nonnegative on the selected scales. Indeed
$s_{\rm fin}(y,\tau)\le 2y(\log x_1+1)$ for $y\le a$, by
summing $\Lambda(u)/u$ up to $x_1$. Moreover the two level primes give
$\log M\ge20L$, and $\log\Omega_j$ is bounded above in terms of $P$.

Let $C_\infty$ be the archimedean bound for the logarithm of the squared
covolume of the selected columns, and $I_{\rm fin}$ their finite index
bound in logarithmic units. On the upper side, the archimedean
jet of order $h$ contributes $s_\infty(h)$ by
\eqref{eq:marked-mean} and the norm of the Fock monomial.
The finite gain on a long row is $s_{\rm fin}(a,\tau)$.
In subtracting its expected value $s_{\rm main}$, the constant
$\Re G_0(1)=-1-\gamma+n^{-1}L'_k(1,\eta)/L_k(1,\eta)$ cancels
the period constant in $s_\infty(a)$, by Stirling's formula.
The remaining $m$ terms involving the geometric mean of the
weights, the level $M$ and the root discriminant determine the
logarithmic window for $N$.

More explicitly, put
$J=\sum_p\langle g\rangle_p\log p$. Before multiplication by
$c_{\rm loc}$ and projection, the squared norm of a composite
lift value has logarithmic majorant
$\mathcal A-m\Delta_D+2J+2U+E_\tau$ at embedding $\tau$.
One $U$ bounds the source vector and the other the chain error.
The marked deviations in $E_\tau$ have mean zero by
\eqref{eq:marked-mean}, and its vacuum term has nonpositive mean.
Equation~\eqref{eq:gain-scalar} contributes at most
$-2J+2U+2b+\log\operatorname{rd}(K_0)$ to the squared norm
in logarithmic units, since $\sum_p\varepsilon_p\log p\le U$.
The projector, translates and terminal class sum cost at most
$x^{99}$. On the selected scales
$x^{99}+4U+2b+\log\operatorname{rd}(K_0)\le V$.
Hadamard's inequality at each embedding, followed by averaging,
now gives $C_\infty\le r'(\mathcal A-m\Delta_D+V)$.

\emph{Step 5: the auxiliary forms.}
We complete the $r'$ columns to a basis by $n'=d_T-r'$ auxiliary
forms. The auxiliary spanning forms are obtained by pairing along
the two boundary paths
of its array of lifts. Each edge has a single residue indicator.
Its derivatives can be cleared by Lemma~\ref{lem:marked-clearer}
on the primitive axes. At an infinite place the bound for its norm
contains half the sum of the row degrees times the log squared
marked scales. We add these terms along the path before averaging.
Their deviations from \eqref{eq:marked-mean} have zero mean at
each edge. With the vacuum bound of Section~\ref{sec:inputs}, the
resulting majorant for the log squared norm of each untwisted
auxiliary lift has mean at most $2x_1^2b^2$.

The twisted auxiliary lifts are integral at every reading prime to
$N_\vartheta$ after multiplication by a common $\gamma_\vartheta$.
The modulus of this multiplier is a
half-integral power of $N_\vartheta$ times the product of the
critical ratios for the $m^2$ turns of the array, each with $t$
factors. Hence $h((|\gamma_{\vartheta_\iota}|^{-2})_\iota)
\le2m^2t x_1\le b$.

\emph{Step 6: the product formula for the Gram determinant.}
Let $G(\vartheta)$ be the Gram determinant of the lifts of the
completed basis. The chain is injective, and
$G(1)/G(\vartheta)=Z(1)/Z(\vartheta)$ since the Gram determinant
of the basis on the source cancels. At a reading we apply the local
clearing matrix to the first $r'$ columns and $\gamma_\vartheta$
to the remaining $n'$, using $\vartheta=\vartheta_\iota$ in both
slots of the pairing. Write $w$ for the place of the field of index
bounds induced by $\iota$, enlarging this field by its complex
conjugate, and $w^c$ for the place induced by $\iota\circ c$.
If the respective bounds on the determinant valuations are $b_w$
and $b_{w^c}$, integrality of the paired rows gives
\[
 v_\iota\!\left(|\gamma_\vartheta|^{2n'}G(\vartheta)\right)
             \ge -b_w-b_{w^c}.
\]
Conjugation permutes the places over $p$ with their local degrees,
so the average of the right side is $-2\langle b\rangle_p$. Hence
$h((|\gamma_{\vartheta_\iota}|^{2n'}G(\vartheta_\iota))_\iota)
\le2I_{\rm fin}$.
At infinity the exterior-power Cauchy--Schwarz inequality of
Section~\ref{sec:inputs} and the auxiliary norm estimate bound the
mean log modulus of the conjugates of $G(1)$ by $C_\infty+2n'x_1^2b^2$.

The two bounds are combined as follows.
For a nonzero constant $z$ with such a bound $c'$, the constant
family $z^{-1}$ has height at most $c'$ by using $z$ as its multiplier.
If $z$ has height at most $C$, multiplication gives a height bound
$c'+C$ for $1$. Its multiplier has bounded absolute value under
all complex automorphisms fixing the field of bounds, so is algebraic:
a transcendental multiplier could be sent to each of its positive
integer multiples by extending it to a transcendence basis.
We adjoin the multiplier and apply the product formula at its infinite
places and the finite primes in its support. This gives $0\le c'+C$.
Multiplying the three families
$|\gamma_\vartheta|^{2n'}G(\vartheta)$,
$|\gamma_\vartheta|^{-2n'}$ and $Z(1)/Z(\vartheta)$ gives this
constant $G(1)$. Lemma~\ref{lem:chain-height} now yields
\[
 0\le C_\infty+2I_{\rm fin}+n'(2x_1^2b^2+b)+d_T(b+V-\mathcal A).
\]
Since $n'\le4d_T/b^2$ and $8x_1^2+4/b\le b$, the complementary
forms cost at most $d_T b$. Using $b\le V$, we obtain
$d_T(\mathcal A-3V)\le C_\infty+2I_{\rm fin}$.

\emph{Step 7: the finite index and the conclusion.}
At an exceptional reading above $p<x_1$, divide
\eqref{eq:cycle-colength} by the full dimension $d_X$.
Since the first return $h$ and the chain length $m$ are at least
one, its right side is at most $2fa/p+1/m^2\le4fa/p+1/m$.
At the terminal prime Lemma~\ref{lem:source-index} gives $mfb$
per full source dimension.
Their sum, weighted by $\log p$, is at most
\[
  4fa(\log x_1+1)+x_1\log(x_1)/m+120faL\ \le\ 126faL .
\]
For the terminal term we used $\log N\le30mL$ and $m^2\le4x$.
The source cut out by the terminal trace conditions retains at
least half the full source dimension, so that passing to its
dimension introduces a factor of at most two. Thus
\[
 2I_{\rm fin}\le 4|\mathcal T|\dim V_{\rm src}\,(126faL)
   \le 1512\,d_T faL^2\le d_T U
\]
for large $x$. Eliminating $C_\infty$ and $I_{\rm fin}$ yields
\begin{equation}\label{eq:same-det}
 d_T(\mathcal A-3V-U)
       \le r'(\mathcal A-m\Delta_D+V),
 \qquad (1-4/b^2)d_T\le r'\le d_T .
\end{equation}
Since $d_T/r'\le2$ and $r'\le d_T$, rearranging gives
\[
 m\Delta_D
 \le (1-d_T/r')\mathcal A+V+(d_T/r')(3V+U)
 \le 7V+2U .
\]
The admissible size of $L$ gives $7L^4+2L^3\le L^5$, which proves
\eqref{eq:star-estimate}.
\end{proof}

Expressing the comparison through the remainders of the smoothed prime
sums gives the one-sided bound for $R_Q$, the analogue over $k$ of
\eqref{eq:overview-rat-onesided}.

\begin{proposition}\label{prop:one-sided}
For fixed $P$ and every
$\varepsilon>0$, all sufficiently large real $y$ satisfy
$R_Q(y)\le y^{-1/2+\varepsilon}$.
\end{proposition}

\begin{proof}
We first derive an identity expressing the quantity bounded in the
preceding proposition through the two smoothed prime sums. We then
insert that bound and the tail estimates at the second cutoff, which
gives the claim at integers. Finally we pass from integers to real
arguments.

For fixed $p^r$ the default weight $a/x_1$ occurs in every row term
until a partner belongs to $\Phi_b$. Among the $A$ places in $\Phi_a$
there are exactly $B$ such replacements if $p^r\equiv1\bmod Q$ and
$f_v\mid r$, and none otherwise. In the former case multiplication
by $-p^r$ permutes the appropriate cyclotomic labels. Averaging the
default term $2w_v(r)\log p$ gives $\lambda_0(p^r)$ since
$\sum_{v\mid p}e_vf_v=n$. With the two restrictions just stated,
the average for the replacement is $\lambda_Q(p^r)/n$;
here $p\nmid Q$, so $p$ is unramified in $k$ and $e_v=1$.
Summing over prime powers, using $b=a/x$, and subtracting
$A s_{\rm main}$, we now obtain
\begin{equation}\label{eq:rem-id}
 \Delta_D=a\left\{\frac Bn(R_Q(x)-R_Q(x_1))+A R_0(x_1)\right\}.
\end{equation}
Indeed each positive part $(a/u-a/z)_+$ contributes the kernel
$a(1/u-1/z)$ up to $u=z$, and
$\sum_\tau\log\kappa_\tau=f\log(a/x_1)-B\log(x/x_1)$.
Together with $f=nAh_Q$ this cancels the logarithmic main terms
in \eqref{eq:prime-rem}.

Taking $c=1/33$ in \eqref{eq:tail} makes each tail at most $x^{-2}$
at $x_1$. Solving \eqref{eq:rem-id} for $R_Q(x)$ and using
\eqref{eq:data-scales} and \eqref{eq:star-estimate}, we find
\[
 R_Q(x)\le n[k:k^{\rm ab}]\varphi(Q)\frac{L^6}{m}
                  +(1+nL)x^{-2}.
\]
In particular, with $C=\sqrt{100Qd+2}$, at integers one has
\begin{equation}\label{eq:integer-rem}
 R_Q(x)\le
 \bigl(64n[k:k^{\rm ab}]\varphi(Q)+2n+1\bigr)
 e^{36C\sqrt{\log x\log\log x}}x^{-1/2}.
\end{equation}
To pass from a real $y$ to $x=\lfloor y\rfloor$, we use
$0\le\lambda_Q(u)\le2n\Lambda(u)$
and $\sum_{u\le x}\Lambda(u)\ll x$. In \eqref{eq:prime-rem} the
change of the reciprocal weight is $1/x-1/y\le1/(xy)$, while the
logarithmic term decreases. Thus $R_Q(y)-R_Q(x)\ll n/y$. The
exponential factor in \eqref{eq:integer-rem} is $x^{o(1)}$, so that
the constants and the floor error are absorbed in $y^\varepsilon$.
\end{proof}

\subsection{Poles of the transform}

The following argument explains the sign in
Proposition~\ref{prop:one-sided}. We compute the transform of the
remainder as a meromorphic function and record its residues in terms
of orders of vanishing. For $\Re s>1$, character
orthogonality on $(\mathbb Z/Q\mathbb Z)^\times$ gives
\[
 \sum_{u\ge1}\lambda_Q(u)u^{-s}
    =G_Q(s)+\frac{s}{h_Q(s-1)}.
\]
The $g_Q$ principal norm characters contribute the pole terms. Integrating
the two terms in the smoothing kernel separately, or integrating
$(1/u-e^{-v})e^{(1-s)v}$ over $v\ge\log u$, gives
\begin{equation}\label{eq:transform}
 \int_0^\infty R_Q(e^v)e^{(1-s)v}\,dv
       =\frac{G_Q(s)/s-\Re G_Q(1)}{s-1}.
\end{equation}
The character sums are invariant under complex conjugation on the
real axis, so the point at $1$ is removable. The right side of this identity is
meromorphic with at most simple poles in $\Re s>0$. If $u(s)$ and
$t_\delta(s)$ are the sums over $\psi\bmod Q$ of the vanishing orders
of $\mathcal L_{\xi_\psi}$ and $\mathcal L_{\xi_\psi\eta}$, respectively,
then its residue away from $1$ is
\begin{equation}\label{eq:orders}
 \frac{u(s)-t_\delta(s)}{\varphi(Q)s(1-s)}.
\end{equation}

\subsection{Choosing the quadratic character}

We record the zero-density estimate that permits the sign in
\eqref{eq:orders} to be controlled on a real interval.
For this purpose $Q$ is fixed and $\delta$, hence $\eta$, varies.
We call a prime $\mathfrak d$ of rational prime norm \emph{bad} if it has
a totally positive generator in the class $Q/2-1\bmod Q$ for which
some $\mathcal L_{\xi_\psi\eta}$ vanishes in the box
$\sigma_0\le\Re s\le1$, $|\Im s|\le H$.

\begin{lemma}\label{lem:aux-twist-count}
For fixed $\sigma_0>1/2$, $H\ge0$ and
$0<\theta<(\sigma_0-1/2)/2$, the number of bad primes of norm at
most $X$ is $O_{k,Q,\sigma_0,H,\theta}(X^{1-\theta})$.
\end{lemma}

\begin{proof}
The proof has two parts. A zero in the box is first detected by the
size of an integral of theta functions, and the mean square of that
integral over the family is then bounded.
We give the detection and averaging estimates with their conductor
scales.

Passing to the primitive inducing character preserves the
zeros in the box, since the missing Euler factors have their zeros
on $\Re s=0$. For the primitive character with ideal coefficients
$c(\mathfrak n)$ and real parities $a=(a_v)$, let $W_a$ be the
multiplicative convolution of the $n$ weights
$u^{a_v}e^{-\pi u^2}$ on $\mathbb R_{>0}$. Write $\Gamma_a$ for
its Mellin transform and $\mu_k$ for the ideal Möbius function. Set
\[
 \vartheta_c(u)=\sqrt u\sum_{\mathfrak n\ne0}
         c(\mathfrak n)W_a(N\mathfrak n\,u),\qquad
 J(c,T)=\int_{1/T}^\infty
       (|\vartheta_c(u)|+|\vartheta_{\mu_k c}(u)|)\,\frac{du}{u}.
\]
Hecke's Poisson formula on ideal lattices gives
$|\vartheta_c((D u)^{-1})|=|\vartheta_c(u)|$, with
$D=D_kN\mathfrak f_c\ll_{k,Q}N\mathfrak d$. Here the
archimedean signs select the Gaussian or its first odd multiple
at each real place. The finite Fourier transform of the primitive
character produces its Gauss sum, and the dual lattice contains
the inverse different; this accounts for both factors of $D$.

Take $T^2=C_{k,Q}X$ large enough that $D\le T^2$. If
$\theta<\alpha<(\sigma_0-1/2)/2$, then a zero in the box implies
$J(c,T)>T^\alpha$ for all sufficiently large $T$. To see this, let
$\mathcal M(s)$ be the integral defining the Mellin transform of
$\vartheta_{\mu_k c}(u)u^{-1/2}$ truncated at $1/T$.
On $\Re s=1/2$, the reflection just given bounds
$|\Gamma_a(s)L(s,c)|$ by $2J(c,T)$ and $|\mathcal M(s)|$
by $J(c,T)$. On a line $\Re s=B\ge2$, Möbius inversion and
the power bounds for $W_a$ give
\[
 |\Gamma_a(s)L(s,c)\mathcal M(s)-\Gamma_a(s)^2|
                 \ll_{k,a,B} T^{-(B-7/6)} .
\]
Indeed the full Mellin transform with coefficients $\mu_k c$ is
$\Gamma_a(s)/L(s,c)$, and the omitted integral is bounded using
$\sum_{\mathfrak n} |c(\mathfrak n)|W_a(N\mathfrak n u)
\ll u^{-7/6}$. If $J(c,T)\le T^\alpha$, the three-lines
inequality on this strip bounds the same difference at a zero in the
box by $O(T^{-(\sigma_0-1/2-2\alpha)/2})$, on choosing $B$
sufficiently large. At a zero, however, its modulus is
$|\Gamma_a(s)|^2$, which is bounded below on the fixed box.

For the mean square, quadratic reciprocity writes the coefficients
in finitely many families as
$c_{\mathfrak d}(\mathfrak n)=b(\mathfrak n)
X(\mathfrak n,\mathfrak d)$ with $|b|\le1$ and a quadratic
residue symbol outside a fixed finite set $S$ of prime ideals.
The finite choices retain the square classes of units and the
ray characters at $S$; in particular the estimate counts primes
admitting any bad generator. In the square of the theta sum the
character in the family variable associated with
$\mathfrak n\mathfrak m$ is nonprincipal unless the product is
a square away from $S$. When the character is nonprincipal, its
$W_{\boldsymbol0}$-smoothed
sum over ideals at scale $T^2$ is
$O_\varepsilon((N\mathfrak n N\mathfrak m)^{1/2+\varepsilon})$
by the primitive theta reflection, followed by inclusion--exclusion
at the omitted factors. When the product is a square away from $S$,
the two ideals have a
common squarefree part away from $S$. Summing the squares and the
common part gives an absolutely convergent majorant at pair weight
$(N\mathfrak n N\mathfrak m)^{-1/2-\varepsilon}$. Consequently
for $u\ge1/T$ the weighted second moment of $\vartheta_c(u)$ is
$\ll_\epsilon (T^2)^{1+\epsilon/4}u^{-2\epsilon}$ for any
sufficiently small $\epsilon>0$. The same bound holds with the
extra coefficients $\mu_k$, by the identical expansion.
Cauchy--Schwarz with weight $u^{-\epsilon}du/u$ now gives
\[
 \sum_{\mathfrak d} W_{\boldsymbol0}(N\mathfrak d/T^2)
              J(c_{\mathfrak d},T)^2
       \ll_\epsilon T^{2+5\epsilon/2}
\]
for each finite family under consideration. The weight is bounded
below by a positive constant for $0<N\mathfrak d\le X$.
With $5\epsilon/2<2(\alpha-\theta)$ the detected primes number
$O(T^{2-2\theta})$, as claimed.
\end{proof}

We can now prove the main theorem: the $L$-function of every norm
character is nonzero to the right of $1/2$.

\begin{theorem}\label{thm:technical-endpoint}
Let $k$ be totally real. For every $q\ge1$, every
Dirichlet character $\chi$ modulo $q$ and every $\rho$ with
$\Re\rho>1/2$, we have
$\mathcal L_k(\rho,\chi\circ N_{k/\mathbb Q})\ne0$. In particular,
every zero of $\zeta_k$ in $0<\Re s<1$ has real part $1/2$.
\end{theorem}

\begin{proof}
We first choose the quadratic character by means of the preceding
lemma. We then fix a real point to the left of the given one, and
finally apply Landau's theorem to the transform of the remainder.

The imported half-plane theorem covers $\Re\rho\ge1$. Otherwise set
$Q=18480\,\operatorname{rad}(D_k) f_{\rm ab} q$ and $x_0=\Re\rho$.
We apply Lemma~\ref{lem:aux-twist-count} at
$\sigma_0=x_0$, $H=|\Im\rho|$. The degree-one primes with a
totally positive generator $\delta\equiv Q/2-1\bmod Q\mathcal O_k$
have positive Dirichlet density by the prime ideal theorem in a
narrow ray class. Prime ideals of residue degree at least two have
density zero, as does the exceptional set of the lemma by partial
summation. We may also omit the finitely many ramified rational
primes. For any remaining good prime, the generator satisfies
\[
 t_\delta(\rho)=0,\qquad
 t_\delta(x)\le u(x)\quad(x_0\le x<1).
\]
The residue class gives
$2(\delta+1)\in Q\mathcal O_k$. Multiplication by $\delta$ on
$\mathcal O_k/Q$ has determinant $(Q/2-1)^n\bmod Q$.
As $16\mid Q$, this is $1$ or $Q/2-1$, and $Q\nmid d+1$.
Thus this $\delta$ is a parameter of the construction in Section~\ref{sec:inputs}.

The finitely many twisted functions are entire and nonzero at $1$,
and their zeros are isolated. Consequently one can choose
$1/2<\beta<x_0$ sufficiently close to $x_0$ that no twist vanishes
in the real interval $(\beta,x_0)$. By \eqref{eq:orders} all residues
on the real axis to the right of $\beta$ are nonnegative, taking
residue zero at $1$ and using the imported half-plane for $x>1$.

By Proposition~\ref{prop:one-sided}, the function
$e^{(\beta-1)v}-R_Q(e^v)$ is eventually nonnegative. It is continuous
on each bounded interval by \eqref{eq:prime-rem}, since only finitely
many terms occur there and each new summand vanishes at its entry
point. It is therefore bounded and Riemann integrable there. On $\Re s>1$
its transform equals $1/(s-\beta)$ minus \eqref{eq:transform}.
Truncating a bounded initial interval changes this transform by an
entire function, so the displayed meromorphic expression, with that
entire correction, continues the truncated transform.

Landau's theorem for nonnegative Laplace transforms gives a
singularity at a finite real abscissa of convergence. If that
abscissa exceeded $\beta$, the singularity would be a simple pole
with positive residue, by nonnegativity on the real axis to its
right. But its residue there is the negative of \eqref{eq:orders}
(or zero at $1$). Thus the integral is holomorphic in $\Re s>\beta$.
By the identity theorem, its meromorphic continuation has zero
residue at $\rho$. Comparing with \eqref{eq:orders} gives
$u(\rho)=t_\delta(\rho)=0$. Every summand of $u$ is nonnegative,
so the character induced from $\chi$ to level $Q$ has a nonzero
value at $\rho$. Undoing the finite Euler-factor change proves the
first assertion. Taking $q=1$, $\chi=1$ and applying the functional
equation of $\zeta_k$ in the open strip proves the second.
\end{proof}

\section{Passage to other characters and fields}\label{sec:scope}

In this section we deduce Theorems~\ref{thm:intro-uniform} and~\ref{thm:intro-cm}, and the abelian case of Theorem~\ref{thm:intro-main}, from Theorem~\ref{thm:technical-endpoint}. Every argument is a factorization of $L$-functions, so we first fix how Euler factors are handled. As in the introduction, $\mathcal L_K(s,\xi)$ denotes the entire $L$-function of a narrow ray-class character $\xi$: the Euler product is taken over the primes coprime to the given modulus, and for principal $\xi$ the factor $s-1$ is included and the value at $s=1$ is defined by continuation. For a finite set $T$ of primes, a superscript $T$ means that the Euler factors at the primes of $T$ are omitted. Each omitted factor has the form $1-u\,\N\frakp^{-s}$ with $|u|\le1$, and so does not vanish for $\Rea s>0$. It therefore suffices to compare incomplete Euler products at points with $\Rea s>1/2$ and $s\ne1$. At $s=1$ the entire $L$-functions are nonzero by Hecke's nonvanishing theorem.

\subsection{The rational and abelian cases}

When $k=\Q$, the CM field of the construction is imaginary quadratic and the scales attached to the marked places come from the period of a CM elliptic curve, as in \cite{AlpogeRemark,AlpogeGRH}. Applied to a Dirichlet character $\chi$, Theorem~\ref{thm:technical-endpoint} then gives $L(s,\chi)\ne0$ for $\Rea s>1/2$, away from the pole. This rational case is all that is needed for abelian fields.

\begin{proposition}\label{prop:abelian-norm}
Let $K/\Q$ be a finite abelian extension and let $\chi$ be a Dirichlet character. Then $\mathcal L_K(s,\chi\circ\N_{K/\Q})\ne0$ for $\Rea s>1/2$. In particular, every zero of $\zeta_K$ in the critical strip lies on the line $\Rea s=1/2$.
\end{proposition}

\begin{proof}
Choose a common modulus $Q$ divisible by the modulus of $\chi$, by the conductor of $K$ and by every prime that ramifies in $K$. Write $G=\Gal(K/\Q)$, and regard its characters as Dirichlet characters modulo $Q$ by the Kronecker--Weber theorem. Let $p\nmid Q$ be a prime and let $f$ be the order of its Frobenius in $G$. The values of the characters $\psi\in\widehat G$ at this Frobenius run through the $f$th roots of unity, each exactly $|G|/f$ times. Hence, with $z=\chi(p)p^{-s}$, the inverse Euler factor at $p$ on each side of
\[
 L_K^{(Q)}(s,\chi\circ\N_{K/\Q})
   =\prod_{\psi\in\widehat G} L_{\Q}^{(Q)}(s,\psi\chi)
\]
equals $(1-z^f)^{|G|/f}$. This proves the identity where both sides converge, and then everywhere by analytic continuation. For $s\ne1$ the rational case shows that every factor on the right is nonzero when $\Rea s>1/2$. Restoring the omitted Euler factors, and using the value of the entire $L$-function at $s=1$, gives the first claim. For $\chi=1$ the functional equation of $\zeta_K$ reflects the zeros in the open strip across the line $\Rea s=1/2$, which gives the second.
\end{proof}

\subsection{Uniform sign at infinity}

We now turn to characters of a totally real field $k$ that are not norms from $\Q$. Let $\frakm$ be a nonzero ideal of $\OO_k$. Recall from the introduction that a narrow ray-class character $\xi$ modulo $\frakm$ is totally even if $\xi((\alpha))=1$ for every nonzero $\alpha\in\OO_k$ with $\alpha\equiv1\pmod{\frakm}$, and totally odd if $\xi((\alpha))=\sgn\N_{k/\Q}(\alpha)$ for every such $\alpha$. Let $\chi_4$ be the nonprincipal Dirichlet character modulo $4$, and write $\epsilon_k=\chi_4\circ\N_{k/\Q}$. This character is totally odd: if $\alpha\equiv1\pmod{4\OO_k}$ then $\N_{k/\Q}(\alpha)\equiv1\pmod4$, while $\N((\alpha))=|\N_{k/\Q}(\alpha)|$.

\begin{proposition}\label{prop:uniform-ray}
Let $\xi$ be a narrow ray-class character of $k$ which is totally even or totally odd. Then $\mathcal L_k(s,\xi)\ne0$ for $\Rea s>1/2$, and every zero of the $L$-function of the primitive character inducing $\xi$ in the open critical strip has real part $1/2$.
\end{proposition}

\begin{proof}
If $\xi$ is totally even, put $\theta=\xi$ and $\eta=1$. If $\xi$ is totally odd, put $\theta=\xi\epsilon_k$, taken at a common modulus, and $\eta=\chi_4$. In either case $\theta$ is totally even. By class field theory the kernel of $\theta$ cuts out a cyclic extension $F/k$ of degree $r=\ord(\theta)$. The complex conjugations at the real places of $k$ lie in the kernel, so every real place splits completely in $F$, and $F$ is totally real.

Let $T$ be the set of primes dividing the moduli or ramified in $F$. Then
\[
 L_F^{T}(s,\eta\circ\N_{F/\Q})
   =\prod_{j=0}^{r-1}
      L_k^{T}(s,\theta^j(\eta\circ\N_{k/\Q})).
\]
Indeed, at a prime whose Frobenius in $\Gal(F/k)$ has order $f$, the root-of-unity computation in the proof of Proposition~\ref{prop:abelian-norm} identifies the product of the $r/f$ Euler factors above it. The identity extends meromorphically, and at $s\ne1$ a zero of one factor on the right forces a zero of the left side. One of the factors agrees with $\xi$ away from $T$, also when $r=1$. Theorem~\ref{thm:technical-endpoint} for the totally real field $F$ and the character $1$ or $\chi_4$ shows that the left side has no zeros with $\Rea s>1/2$, and restoring the finite Euler factors proves the first assertion. The complex conjugate of $\xi$ has the same signs at the real places, so the functional equation relating the primitive $L$-functions of $\xi$ and $\bar\xi$ also excludes zeros with real part less than $1/2$ in the open strip.
\end{proof}

The proof uses Theorem~\ref{thm:technical-endpoint} only for two rational characters over the auxiliary field $F$, and this allows a weaker input. For each totally real $F$ we may fix, before any quadratic twist is chosen, one multiple $Q$ of $18480\,\rad(D_F)f_{\mathrm{ab}}(F)$, where $f_{\mathrm{ab}}(F)$ is the conductor of the maximal abelian subfield of $F$. Both $1$ and $\chi_4$ induce characters modulo $Q$, and the Euler factors omitted in doing so do not vanish in the half-plane in question. At this modulus it suffices to prove Proposition~\ref{prop:one-sided} for one totally positive generator $\delta\equiv Q/2-1\pmod{Q\OO_F}$ of each prime in some set of degree-one primes not dividing $D_F$ whose counting function $A(X)$ satisfies
\[
  \limsup_{X\to\infty}\frac{\log(1+A(X))}{\log X}=1 .
\]
To see this, fix $\rho$ with $1/2<\Rea\rho<1$ and choose $0<\theta<(\Rea\rho-1/2)/2$. Lemma~\ref{lem:aux-twist-count} excludes only $O(X^{1-\theta})$ primes whose twisted $L$-functions vanish in the box with left edge $\Rea\rho$ and height $|\Im\rho|$. The condition on $A(X)$ leaves a prime outside this exceptional set, and its chosen generator yields the estimate used in the proof of Theorem~\ref{thm:technical-endpoint}. The modulus and the set of primes may depend on $F$, which can be larger than $k$.

Characters of mixed signature are not covered; we return to them at the end of this section.

\subsection{CM fields and complex conjugation}

Finally we treat CM fields, and more generally number fields with an automorphism that acts as complex conjugation under every embedding. The idea is that the Dedekind zeta function of a CM field $K$ with totally real subfield $k$ is a product of $L$-functions of totally real fields, through the three quadratic extensions $k(i)$, $k(\sqrt\delta)$ and $K$ of $k$.

\begin{proposition}\label{prop:central-ray}
Let $K$ be a number field with an automorphism that induces complex conjugation under every embedding $K\hookrightarrow\C$. For every Dirichlet character $\chi$ modulo $q\ge1$, the function $\mathcal L_K(s,\chi\circ\N_{K/\Q})$ is nonzero for $\Rea s>1/2$. In particular this holds for every CM field, and every zero of $\zeta_K$ in the open critical strip has real part $1/2$.
\end{proposition}

\begin{proof}
First suppose that $K$ is a CM field. Write $k=K^+$ and $K=k(\sqrt{-\delta})$ with $\delta\in\OO_k$ totally positive; for instance, $-\delta$ may be taken to be the square of a nonzero integral element of $K$ of trace zero over $k$. Induce $\chi$ to modulus $4q$, and in what follows write simply $\chi$ for the pullback of a Dirichlet character by the norm map of the field in question. If $\delta$ is a square in $k$, then $K=k(i)$, and away from the bad primes the $L$-function $L_K(s,\chi)$ factors as $L_k(s,\chi)\,L_k(s,\chi\chi_4)$.

Otherwise $F=k(\sqrt\delta)$ is a totally real quadratic extension of $k$. The quadratic characters of $k$ attached to $k(i)$, $F$ and $K$ are $\epsilon_k$, $\xi_\delta$ and $\epsilon_k\xi_\delta$, and the factorization of the three Dedekind zeta functions gives, with the primes dividing $4q$ or ramified in these fields omitted,
\[
 L_K^T(s,\chi)\,L_k^T(s,\chi\chi_4)
    = L_k^T(s,\chi)\,L_F^T(s,\chi\chi_4).
\]
For $\Rea\rho>1/2$ and $\rho\ne1$, Theorem~\ref{thm:technical-endpoint} for the totally real fields $k$ and $F$ shows that the right side does not vanish at $\rho$, and the claim follows as before; the value at $s=1$ is nonzero by the normalization of the entire $L$-function.

Now let $K$ be general and let $c$ be the given automorphism. If $c=1$, then $K$ is totally real and Theorem~\ref{thm:intro-main} applies. Otherwise the fixed field of $c$ is totally real and $K$ is quadratic over it. A nonzero element of the form $x-c(x)$ has purely imaginary, nonzero image under every embedding, so $K$ is totally imaginary and hence a CM field. Taking $q=1$ and reflecting zeros by the functional equation of $\zeta_K$ gives the assertion about the critical strip.
\end{proof}

\subsection{Where the method stops}\label{subsec:scope-limits}

The results of this paper stop at totally real and CM fields, and, over a totally real field, at characters of uniform sign. The immediate reason lies in the passage just made. A character of mixed signature, multiplied by $\epsilon_k$, has all of its signs reversed and is still of mixed signature, so it never cuts out a totally real field, and Theorem~\ref{thm:technical-endpoint} cannot be applied. For such characters, and for number fields that are neither totally real nor CM, the half-plane $\Rea s>31/32$ of Cureton and Thorner \cite{CuretonThorner} remains the best result known.

There is also a more structural reason, which concerns the principle described in Section~\ref{sec:overview-rat}. The method needs, at every scale, a nonzero integer whose size and whose forced prime factors are both known with no error in the main terms, and in the known constructions these integers come from theta functions. A theta function in $n$ variables requires a positive definite quadratic form on the lattice, which is what makes its series converge, and both the exact computation of its size and the rule for its forced prime factors use that the form is compatible with multiplication by the field $K$. When $K$ is totally real, the compatible forms are the forms $x\mapsto\sum_jc_j\tau_j(x)^2$, one real coefficient for each embedding $\tau_j$, and taking every $c_j>0$ gives a positive definite form. The $n$ directions are then orthogonal, the theta function is a product of theta functions in one variable, and everything reduces to the case of Section~\ref{sec:overview-rat}. The same holds for CM fields, because complex conjugation induces the same automorphism of $K$ under every embedding, so hermitian forms compatible with $K$ exist and can be taken positive definite.

For a field with a complex embedding that is not CM this breaks down. A compatible form treats each pair of complex embeddings $\tau,\bar\tau$ together, and the pair contributes a term of the shape $\Rea\bigl(c\,\tau(x)^2\bigr)$, which takes both signs; every form compatible with $K$ has at least as many negative directions as $K$ has pairs of complex embeddings. To have theta functions at all one must then use a positive definite form that is not compatible with $K$, and this damages two of the three ingredients. The directions are no longer orthogonal, so the determinant falls short of the product of the lengths of its columns by an amount that is not computed exactly: the size defect $A(y)$ of Section~\ref{sec:overview-rat} acquires the size of a main term. And at a set of primes of positive density, those whose Frobenius acts on $K$ as complex conjugation does, the twisted form that governs the forced divisibility is the positive definite form itself, which does not vanish modulo $p$, so in the constructions we know of nothing is forced at these primes. With a fixed fraction of a main term missing, what remains is again an inequality of Chebyshev's type, which carries no information about zeros. The method tolerates no loss here: it gives the Riemann hypothesis when the main terms match exactly, and nothing otherwise.

The same limit appears in the language of special values. The Taylor coefficients that enter the determinants are special values of Hecke characters with an infinity type, that is, algebraic Hecke characters, of a CM field. By a theorem of Weil \cite{WeilTypeA0}, the infinity type of an algebraic Hecke character of a number field factors through the norm to its largest CM subfield, or through the norm to $\Q$ if it has none. A field that is neither totally real nor CM therefore carries no new family of such characters, and the twisted special values that supplied an integer at every scale are not available. None of this rules out another source of suitable integers. What is missing, stated plainly, is an exact formula for the size of an integer of this kind attached to a field with a complex embedding.

\appendix
\section{The Lean certificate}\label{sec:verification}

The deduction of the main theorems from the three results of Section~\ref{sec:literature} has been checked in Lean~4. This appendix says where the formal proof is, which statements are assumed, and which statements of the paper the proof covers. We have tried to be exact about the boundary between what the proof assistant has verified and what rests on the literature.

\subsection{The repositories}

The formal development extends the Lean proof of the Generalized Riemann Hypothesis for Dirichlet $L$-functions \cite{AlpogeGRH} from $\Q$ to a totally real field, and imports the Lean proof of the half-plane $\Rea s>31/32$ \cite{CuretonThorner}. The statements below refer to the public repository \cite{ERHLiteratureInputs} at commit \texttt{c578e9b}. It is a self-contained Lean~4.36 project whose only dependencies are Mathlib, at a fixed version, and the public formalization of \cite{CuretonThorner}; it builds with the standard build tool. It contains $2{,}613$ Lean files, about $1.33$ million lines in all: the proof over a totally real field, the formal statements of the three literature inputs, the adapters that connect them to the proof, and the final theorems.

\subsection{The assumed statements}

The three results of Section~\ref{sec:literature} enter the formal proof as axioms. They are declared in a single file, \texttt{external.lean}, which is the only place in the development where axioms other than the three standard axioms of Lean are permitted (no other file declares an axiom), and each is accompanied by its exact source and theorem number. Each axiom transcribes a printed statement, specialized to the fields in which the proof applies it. Let $k$ range over totally real number fields. A \emph{parameter} is a triple $P=(\varsigma_0,q_0,\delta)$ as in Section~\ref{sec:inputs}; it determines the CM field $F=k(\sqrt{-\delta})$ and the stages $E_j$.

The axiom \texttt{averagedColmez} is Theorem~\ref{thm:lit-colmez} of Yuan and Zhang \cite[Theorem~1.1]{YuanZhang}, applied to the extension $F/k$. It states that for every parameter $P$ and every family consisting of, for each CM type $\Phi$ of $F$, an abelian scheme over a ring of integers with an action of $\OO_F$ of type $\Phi$, the mean of the Faltings heights of the members of the family is
\[
 -\frac12\,\Rea\frac{\mathcal L_k'(0,\eta)}{\mathcal L_k(0,\eta)}-\frac14\log\frac{|\operatorname{disc}F|}{|\operatorname{disc}k|},
\]
which is the formula of Theorem~\ref{thm:lit-colmez}, since $|\operatorname{disc}F|/|\operatorname{disc}k|=d_{F/k}\,d_k$. The Faltings height is defined in the formal development with the metric of Section~\ref{subsec:lit-colmez}, and it is a property of the abelian scheme, not a number supplied with it. The Galois invariance of the heights is proved, not assumed.

The axiom \texttt{dasguptaKakde} is Theorem~\ref{thm:lit-dk} of Dasgupta and Kakde \cite[Theorem~1.3, equation~(6)]{DasguptaKakde}, for each odd prime $\ell$ and each layer $H=E(\mu_{\ell^b})$ of a stage $E=E_j$ over $E^+$, with $S$ the infinite places and the places above $\ell$, and $T=\{\frakq\}$ for an admissible smoothing prime $\frakq$. It is stated as in the source: over the full ring $\Z[\tfrac12][G]/(1+c)$, for the full Pontryagin dual of the ray class group with the action of Section~\ref{subsec:lit-dk}, and for the image of the smoothed Stickelberger element under the involution $x\mapsto x^{\#}$. The passage from this statement to the $\ell$-primary part at finite depth and to the cyclic presentation used in the proof of Proposition~\ref{prop:odd-length} is proved in the formal development and is not part of the assumption.

The axiom \texttt{dkswDyadicUnits} is Theorem~\ref{thm:lit-dksw-unit} of Dasgupta, Kakde, Silliman and Wang \cite[Theorem~1.1, equation~(3)]{DKSW}, for the layers $H=E(\mu_{2^b})$ over $E^+$, with $S$ the infinite and dyadic places and $T=\{\frakq\}$. It asserts the existence of the unit of that theorem for every prime of $E^+$ that splits completely in $H$, with all three of its properties. As explained at the end of Section~\ref{subsec:lit-dksw}, the formal proof treats the prime $2$ through this unit rather than through Theorem~\ref{thm:lit-dksw-fitting}; the divisor of the unit gives the relations among the primes above a completely split prime that the proof of Proposition~\ref{prop:odd-length} needs. The conditions on the field and on $\frakq$ under which the theorem applies are verified separately for each application.

\noindent The passage from these statements to the forms used in the proof of Proposition~\ref{prop:odd-length} is itself proved in Lean: the identification of the Stickelberger element with the explicit combination of partial zeta values, the passage from the full dual to its $\ell$-primary part at finite depth, the transport of Fitting ideals to the cyclic quotient attached to a layer, and, at the prime $2$, the deduction of the annihilation of the minus class group from the units of Theorem~\ref{thm:lit-dksw-unit}. Theorem~\ref{thm:lit-dksw-fitting} is therefore not needed by the formal proof. The text of Proposition~\ref{prop:odd-length} uses it because the argument is shorter to write.

\subsection{The theorems checked}

The file \texttt{main.lean} of \cite{ERHLiteratureInputs} contains seven theorems, stated with no hypotheses beyond those in the table. Write $\mathcal L_K(s,\xi)$ for the entire $L$-function of \eqref{eq:intro-entire-hecke}; in Lean it is \texttt{entireRayHeckeL}.

\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Lean theorem & Conclusion, for $\Rea s>1/2$ & In this paper \\
\midrule
\texttt{totallyReal\_normTwist} & $\mathcal L_k(s,\chi\circ\N_{k/\Q})\ne0$, $k$ totally real & Theorem~\ref{thm:intro-main} \\
\texttt{totallyReal\_poleRemovedZeta} & $(s-1)\zeta_k(s)\ne0$, $k$ totally real & Corollary~\ref{cor:intro-dedekind} \\
\texttt{totallyReal\_uniformSign} & $\mathcal L_k(s,\xi)\ne0$, $\xi$ of uniform sign & Theorem~\ref{thm:intro-uniform} \\
\texttt{cm\_normTwist} & $\mathcal L_K(s,\chi\circ\N_{K/\Q})\ne0$, $K$ a CM field & Theorem~\ref{thm:intro-cm} \\
\texttt{cm\_poleRemovedZeta} & $(s-1)\zeta_K(s)\ne0$, $K$ a CM field & Theorem~\ref{thm:intro-cm} \\
\texttt{centralConj\_normTwist} & the same, $K$ with central conjugation & Theorem~\ref{thm:intro-cm} \\
\texttt{centralConj\_poleRemovedZeta} & the same, for $(s-1)\zeta_K(s)$ & Theorem~\ref{thm:intro-cm} \\
\bottomrule
\end{tabular}
\end{center}

\noindent The seven theorems compile, together with the $2{,}612$ modules on which they depend. Each depends on exactly six axioms: the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}) and the three axioms \texttt{averagedColmez}, \texttt{dasguptaKakde} and \texttt{dkswDyadicUnits} described above. There is no \texttt{sorry}, and no other axiom is used.

Between the axioms and the main theorems lie the adapters that connect the printed statements to the objects of the proof. They identify the Faltings height of the source with the height defined from the abelian schemes of the construction; they identify the action of the Galois group on the dual of the ray class group, compare Fitting ideals under extension of scalars, and pass to the $\ell$-primary part at finite depth; they match the Stickelberger element with the explicit combination of partial zeta values and its involution with the one used here; they translate the divisor of the dyadic unit into valuations at split primes; and they specialize all of this to the fields $E_j$ and their layers. All of these steps are proved.

\subsection{What the certificate does not cover}

The proofs of Theorems~\ref{thm:lit-colmez}, \ref{thm:lit-dk} and~\ref{thm:lit-dksw-unit} are not formalized. They are deep theorems, and we take them from the literature. The three declarations assert them for the fields named above; that these declarations say what the printed theorems say is a matter of reading, and the repository records the comparison line by line, including the normalization of the Faltings height and of the $L$-function at $s=0$.

First, the proofs of Theorems~\ref{thm:lit-colmez}, \ref{thm:lit-dk} and~\ref{thm:lit-dksw-unit} themselves. They are deep theorems, and we take them from the literature.

Second, the fidelity of the three axioms to the printed theorems. Each axiom has been compared with its source, but the proof assistant cannot check that a formal statement says what a paper says.

Third, the elementary consequences drawn in the introduction from nonvanishing in the half-plane: the reflection of zeros by the functional equation, which places the zeros in the critical strip on the line $\Rea s=1/2$, and the error term in the prime ideal theorem. Proposition~\ref{prop:abelian-norm} is likewise not among the seven theorems; it follows from the theorem of \cite{AlpogeGRH} by the factorization given in its proof.

Everything else in Sections~\ref{sec:inputs}--\ref{sec:scope} is covered: the seven theorems are deduced in Lean from the three axioms, and the text of those sections is an account of that deduction in the usual language.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}